\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=22.5mm,vmargin=31mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,59,98}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfsubject={Version 6}, pdfauthor={Ruitong Ma and Shengyong Pan},pdftitle={Perfect and pretty good state transfer under matching perturbations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\tr}{tr}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[1]

\title[State transfer under matching perturbations]{Perfect and pretty good state transfer under matching perturbations}
\author{Ruitong Ma and Shengyong Pan}
\address{School of Mathematics and Statistics, Beijing Jiaotong University,
Beijing 100044, China}
\email{shypan@bjtu.edu.cn}
\date{}

\begin{document}

\begin{abstract}
Let $M$ be a matching in the complement of a complete multipartite
graph $Y$. We study perfect and pretty good state transfer in $Y+M$.
For complete bipartite graphs we classify all transfer pairs and
determine the least number of edges needed for simultaneous transfer
between prescribed pairs. For arbitrary part orders we give a
criterion over $\mathbb F_2$ for simultaneous pretty good state
transfer. We obtain a formula for the minimum cost and prove that
the corresponding budget problem is NP-complete even when the cost
is finite. For perfect state transfer, if the empty matching fails,
there is at most one possible coverage profile. Finally, for a fixed
graph admitting simultaneous pretty good state transfer, we show
that the first arrival time and the longest waiting gap have the
same logarithmic growth exponent $(d-1)/2$, where $d$ is the
rational rank of the eigenvalue differences within the respective supports.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}
Let $Y$ be a graph and let $\mathcal P$ be a family of pairs of
distinct vertices of $Y$. How many edges of a matching in the
complement of $Y$ have to be added so that all the prescribed
pairs admit state transfer at the same time?

Let $M$ be a matching in $\overline Y$ and put $X=Y+M$. We say that the pairs
in $\mathcal P$ admit simultaneous \emph{pretty good state transfer}
(PGST) in $X$ if there is a sequence of positive real numbers $t_j$
such that
\[
 e^{it_j A(X)}e_x\longrightarrow\gamma_{xy}e_y
 \qquad(\{x,y\}\in\mathcal P),\qquad |\gamma_{xy}|=1,
\]
where $A(X)$ is the adjacency matrix of $X$. If one can take $t_j=t>0$
for all $j$, we have simultaneous \emph{perfect state transfer}
(PST). We call PGST proper if PST does not occur. Write $\mu(\mathcal P)$ and
$\mu_{\rm PST}(\mathcal P)$ for the minimum sizes of such matchings
for simultaneous PGST and PST, respectively. We put
$\min\varnothing=\infty$.

Consider $Y=K_{4,4}$. Prescribe two disjoint pairs in each part.
The two rows in each of the following diagrams are the parts of
$Y$. The solid segments are the added edges and the dotted segments
are the remaining prescribed pairs. We omit the edges of $Y$.
\[
\begin{tikzpicture}[x=1cm,y=1cm,baseline=-.45ex]
\foreach \a/\m in {0/1,4.4/2,8.8/4}{
 \begin{scope}[xshift=\a cm]
 \foreach \x/\y/\p in {0/.54/1,0/0/2,1.45/.54/3,1.45/0/4}{
   \ifnum\p>\m\relax
     \draw[thick,densely dotted] (\x,\y)--++(.85,0);
   \else
     \draw[very thick] (\x,\y)--++(.85,0);
   \fi
   \fill (\x,\y) circle (2pt) (\x+.85,\y) circle (2pt);
 }
 \node at (1.15,-.44) {$M_{\m}$};
 \end{scope}
}
\foreach \x in {2.7,7.1}
  \draw[->] (\x,.27)--++(1.3,0);
\end{tikzpicture}
\]
For $M_1$ the two pairs in the first part admit PGST separately.
They have no common sequence of transfer times. For $M_2$ all four
pairs admit simultaneous proper PGST with phase $-1$. For $M_4$
they have PST at $\pi/2$. In fact,
\[
             \mu(\mathcal P)=2,\qquad \mu_{\rm PST}(\mathcal P)=4 .
\]
These three matchings illustrate the questions considered in this
paper. In Theorem~\ref{main:bipartite} we classify the transfer
pairs for a given matching in the complete bipartite case.
Theorem~\ref{main:multipartite} gives a criterion for simultaneous
transfer and a formula for the minimum cost for arbitrary complete
multipartite graphs. Once the matching is fixed, how long must
one wait for the prescribed transfers? In Theorem~\ref{main:time}
we determine the exponent governing this waiting time. We return
to $M_2$ in Example~\ref{ex:arrival44}.

\par\pagebreak[3]
\noindent\textbf{Matchings in blow-ups.}
Monterde, Pal and Kirkland \cite[Section~11]{MPK2025}
asked when adding a matching to a blow-up $G^{(n)}$ gives adjacency
PST for $4\mid n$. Here each vertex of $G$ is replaced by $n$
independent vertices and each edge by a complete bipartite graph.
For blow-ups see \cite{BMP2024} and for graph products, edge
perturbations and joins see \cite{CDMTW2026,GGPT2011,Godsil2012,GGKLM2020,KM2026}.

Let $n$ be even. Adding a perfect matching in each fibre gives
$\mathcal M_n(G)=G[(n/2)K_2]$. Denote by $\Sigma_v^A(G)$ the
adjacency eigenvalue support of $v$ in $G$ and put
\[
 \mathcal R_v(G)=
 \left(\sum_{\lambda\in\Sigma_v^A(G)}\Z\lambda\right)\cap\Z .
\]

\begin{maintheorem}\label{main:matching}
Let $n\ge4$ be even, and let $x,y$ be matching partners above $v$ in
$\mathcal M_n(G)$.
\begin{enumerate}
\item PST occurs if and only if $\Sigma_v^A(G)\subseteq\mathbb Z$
and $n\lambda\in4\mathbb Z$ for every supported eigenvalue $\lambda$.
Its minimum time is $\pi/2$.
\item PGST occurs if and only if $n\mathcal R_v(G)\subseteq4\mathbb Z$.
\end{enumerate}
If $4\mid n$, every base graph has one common sequence of times with
\[
e^{it_jA(\mathcal M_n(G))}\longrightarrow iB,
\]
where $B$ exchanges the endpoints of every added matching edge.
Thus all matching pairs have simultaneous PGST. PST above $v$ occurs
exactly when $\Sigma_v^A(G)\subseteq\mathbb Z$.
\end{maintheorem}

For $4\mid n$, trureturing \cite[Theorem~1.3]{Trure} proves that
integral adjacency support at $v$ implies PST at $\pi/2$ between
matching partners above $v$. The matching is the same in every
fibre, which amounts to a relabelling within each fibre. See also
\cite[Lemma~5]{GGPT2011}. Theorem~\ref{main:matching} gives the
converse in this case and determines the least transfer time and the
PGST criterion for every even $n\ge4$. If $4\mid n$, simultaneous
PGST requires no integrality assumption.

Can one omit some matching edges and still have PST?

\begin{maintheorem}\label{main:coverage}
Let $G$ be connected with at least two vertices, let
$\rho(A(G))\in\mathbb Z$, and let $n\ge4$ be even. Suppose that
every edge of a matching $M$ lies inside an original fibre of
$G^{(n)}$. If $G^{(n)}+M$ has PST, then $M$ covers every vertex.
For $4\mid n$, PST occurs precisely when $M$ is perfect in every
fibre and some base vertex has integral adjacency support.
\end{maintheorem}

\medskip\noindent
\textbf{Complete bipartite graphs.}
We pass from $K_2^{(n)}$ to $K_{a,b}$.
A part is \emph{empty}, \emph{full} or \emph{partial} according as
the matching covers none, all or some but not all of its vertices.

\begin{maintheorem}\label{main:bipartite}
Let $a,b\ge4$ be even and let $M$ be any matching in the complement
of $K_{a,b}$.
\begin{enumerate}
\item PST occurs exactly when both parts are full and
$\sqrt{ab}\in4\mathbb Z$. Its pairs are the matching partners,
with minimum time $\pi/2$.
\item If neither part is partial, PGST occurs exactly when both are
full and either $\sqrt{ab}$ is irrational or $\sqrt{ab}\in4\mathbb Z$.
The pairs are the matching partners.
\item Suppose the part of order $a$ is empty or full, and the part of
order $b$ is partial, with $r$ matched and $s=b-r$ unmatched vertices.
All PGST pairs are described by the following table.
\[
\begin{array}{c|c|c}
 &\text{Unique matching edge }(r=2)
 &\text{Two unmatched vertices }(s=2)\\ \hline
 \text{First part empty}&b\ne4a+4&\text{always}\\
 \text{First part full}&\text{always}&b\ne4a+4
\end{array}
\]
The symmetric statement holds after interchanging the parts.
\item If both parts are partial, PGST occurs precisely between
the two vertices of any matched or unmatched class of size $2$.
All these pairs share a sequence of times with transfer phase $-1$.
\end{enumerate}
Every transfer in (3) and (4) is proper.
\end{maintheorem}

The exceptional equality in (3) can already be seen in $K_{4,20}$.
An edge added in the part of order four gives PGST between its ends.
An edge added in the other part gives no PGST pair. The same equation
\eqref{eq:commonroot} determines the exceptional integral roots of
the cubic and excludes rational roots of the relevant quartics.
We use the arithmetic of the supports of twins and the traces of
roots of irreducible polynomials
\cite{KMP2023,EKL2019,vB2020}.

For arbitrary positive $a,b$ the classification is given in
Theorem~\ref{thm:all-orders-classification}. In particular, a pair
in different parts admits PGST if and only if $a=b$ is odd and
precisely these two vertices are uncovered. Such a pair must
transfer alone and has cost $a-1$. For families of within-part pairs we
determine both minimum costs in
Theorem~\ref{thm:simultaneous-prescribed-cost}.
Taking $K_{r,s}^{(n)}=K_{nr,ns}$ in
Corollary~\ref{cor:answers-adjacency} shows why the choice of the
graph matrix matters. The graph $P_3$ is Laplacian integral, but
no matching in the complement of $P_3^{(4)}=K_{4,8}$ gives PST.

\medskip\noindent
\textbf{Prescribed pairs.}
For an arbitrary base graph, a matching inside the fibres gives
an equitable partition with at most two classes in each fibre.
This permits us to distinguish the following two problems.

\begin{maintheorem}\label{main:complexity}
Let $G$ be a finite graph, $n\ge4$ even and $\mathcal P$ a list of
pairs of distinct vertices of $G^{(n)}$. The graph and the pairs are
given explicitly, and integers are written in binary.
\begin{enumerate}
\item Given the edges of a matching $M$ inside the fibres, one can
decide in polynomial time whether $\mathcal P$ admits simultaneous
PGST in $G^{(n)}+M$.
\item Given a budget $b$, deciding whether such an $M$ exists with
$|M|\le b$ is NP-complete, even for $n=4$ and connected $G$.
\end{enumerate}
\end{maintheorem}

For (1) we use normalized traces to test integer relations on the
quotient. For (2) we use a reduction from exact cover by triples.

\medskip\noindent
\textbf{Transfer times.}
Suppose that a matching has been chosen and that simultaneous
PGST occurs. Given an error $\varepsilon$, how long does one have
to wait for all pairs to attain the required accuracy? We prove
the following result for an arbitrary finite graph.

\begin{maintheorem}\label{main:time}
Suppose a nonempty family admits simultaneous PGST. Let
$\tau_\varepsilon$ be the first time at which every transfer probability
is at least $1-\varepsilon$, and $G_\varepsilon$ the supremum of the
lengths of intervals without such a time. If $d$ is the rational rank
of the union of the eigenvalue differences within the respective
supports, then for the fixed graph and family
\[
 \lim_{\varepsilon\downarrow0}
 \frac{\log\tau_\varepsilon}{\log(1/\varepsilon)}
 =\lim_{\varepsilon\downarrow0}
 \frac{\log G_\varepsilon}{\log(1/\varepsilon)}
 =\frac{d-1}{2}.
\]
\end{maintheorem}

For $K_{4,4}+M_2$ the eigenvalues of the symmetric quotient are
\[
 \frac{5\pm\sqrt{17}}2,\quad\frac{-3\pm\sqrt{17}}2 .
\]
The differences span $\Q+\Q\sqrt{17}$ over $\Q$. Thus $d=2$.
Since the field has degree two, Theorem~\ref{thm:effective-pgst-time}
gives $\tau_\varepsilon\asymp G_\varepsilon\asymp\varepsilon^{-1/2}$.

\medskip\noindent
\textbf{Complete multipartite graphs.}
In $K_{3,3,4}$ one pair
between the two parts of order three and two pairs in the part
of order four can transfer simultaneously
(Example~\ref{ex:mp-cross-cost}). To treat different orders and
different partial parts together, we record the number $m_{N,r}$
of parts of order $N$ with $r$ covered vertices. We call
$(m_{N,r})$ the \emph{coverage profile} of $M$. Thus
\[
                    |M|=\frac12\sum_{N,r}r\,m_{N,r}.
\]
By permuting parts of equal order and relabelling the matching
edges and the uncovered vertices in each part, we see that the
profile determines $Y+M$ up to isomorphism. Such a permutation
need not preserve $\mathcal P$. Which profiles can be realized by
a matching for which the prescribed pairs transfer simultaneously?

\par\pagebreak[3]
\begin{maintheorem}\label{main:multipartite}
Let $Y=K_{N_1,\ldots,N_k}$ have $v$ vertices, $k\ge2$, and prescribe
a nonempty set of disjoint pairs.
\begin{enumerate}
\item For a fixed matching in $\overline Y$, simultaneous PGST is
characterized by the five rows of \eqref{eq:mp-signs} with disjoint signed supports and the binary
equalities \eqref{eq:mp-binary}.
\item If the empty matching does not give simultaneous PST, at most
one profile can do so. For even $v$ it fills precisely the even parts.
For odd $v$ it requires a common order $L\ge5$ for the odd parts
and fills precisely the parts of order $L+1$.
\item The minimum PGST cost is given by \eqref{eq:mp-cost}. It can
be computed in $\exp(O(v^{2/3}))$ time, and in polynomial time for
bounded $k$ or bounded part orders. Polynomial time also suffices
if the remaining parts of order at least five can accommodate only
$O(\log v)$ further disjoint pairs after the cross pairs are reserved.
\item For explicit input, deciding whether the PGST cost is at most
a given budget is NP-complete. Computing the minimum cost, with $\lfloor v/2\rfloor+1$
representing infeasibility, is
$\mathrm{FP}^{\mathrm{NP}[\log]}$-complete under metric reductions.
Both hardness assertions hold for within-part pairs of finite
simultaneous cost with all part orders congruent to three modulo four.
\end{enumerate}
\end{maintheorem}

For (1), the support of each sum $e_x+e_y$ contains the roots of
the same polynomial $h$ (Proposition~\ref{prop:mp-support}).
The signs on the union of the supports are tested by Theorem~\ref{thm:mp-general}. For (3) we first reserve
the parts containing the prescribed cross pairs. For each remaining
order we compare the numbers of prescribed pairs with the capacities
of the parts, both arranged in decreasing order. In the proof
of (4), two repeated partial types may require opposite signs
on odd multiples of the same square root. Lemma~\ref{lem:mp-phases}
allows us to use this obstruction to recover the minimum vertex
cover size from a single value of $\mu$.

\medskip
The paper is organized as follows. In Section~\ref{sec:preliminaries}
we recall some facts on state transfer. In Section~\ref{sec:fibre-matchings}
we prove Theorems~\ref{main:matching} and~\ref{main:coverage}.
Sections~\ref{sec:complete-bipartite} and~\ref{sec:matching-cost}
are devoted to Theorem~\ref{main:bipartite} and the two minimum
costs for complete bipartite graphs. In
Section~\ref{sec:general-partial-fibres} we prove
Theorems~\ref{main:complexity} and~\ref{main:multipartite}.
In Section~\ref{sec:effective-times} we prove Theorem~\ref{main:time}
and compute the ranks for $K_{a,b}+M$. In Section~\ref{sec:arrival}
we isolate the first arrival time at an algebraic level. Only
the proof of Theorem~\ref{thm:first-arrival} for $d\ge3$ uses
Schanuel's theorem \cite{Schanuel}. In Appendices~\ref{sec:pa-paths}, \ref{sec:ds-double-stars}
and~\ref{sec:whd} we study Laplacian state transfer in blow-ups of
paths, double stars and weakly Hadamard diagonalizable graphs,
respectively.

\section{Preliminaries}
\label{sec:preliminaries}

All graphs in this paper are finite, simple, undirected and unweighted.
We do not impose connectedness unless it is stated. For a graph $G$, write
$A(G)$, $D(G)$ and $L(G)=D(G)-A(G)$ for its adjacency, degree and Laplacian
matrices. The column $e_v$ denotes the standard basis vector corresponding
to $v$. Matrices $I$ and $J$ denote the identity and all-ones matrices,
with their orders specified when necessary.
For a nonzero integer $r$ let $\nu_2(r)$ denote the exponent of $2$ in $|r|$.

For a real symmetric matrix $B$, write
\[
 B=\sum_{\theta\in\Spec(B)}\theta E_\theta,
 \qquad
 \Sigma_u(B)=\{\theta\in\Spec(B):E_\theta e_u\ne0\}.
\]
Two vertices $x,y$ are strongly cospectral for $B$ if $E_\theta e_y=\pm E_\theta e_x$ for each $\theta$, with the sign allowed to depend on $\theta$. We abbreviate $\Sigma_u(A(G))$ and $\Sigma_u(L(G))$ by
$\Sigma_u^A(G)$ and $\Sigma_u^L(G)$. The walk generated by $B$ is
$U_B(t)=\exp(itB)$. Perfect state transfer from $x$ to a distinct vertex
$y$ at time $t>0$ means
\[
 U_B(t)e_x=\gamma e_y\qquad(|\gamma|=1).
\]
Pretty good state transfer means that
$U_B(t_j)e_x\longrightarrow\gamma e_y$ along a sequence of positive
times. The prefixes adjacency and Laplacian specify $B=A(G)$ and
$B=L(G)$, respectively. We use PST and PGST for the adjacency walk,
and LPST and LPGST for the Laplacian walk. We call LPGST proper if LPST
does not occur. A graph is Laplacian integral if all its Laplacian
eigenvalues are integers. The phase convention is
$e^{itB}$ throughout. Replacing it by $e^{-itB}$ conjugates the phases
and does not change the existence or minimum time of transfer.

If $f$ is a real $\theta$-eigenvector, then perfect state transfer implies
\begin{equation}\label{eq:eigenvector-phase}
 e^{it\theta}f(x)=\gamma f(y).
\end{equation}
In particular, equal nonzero coordinates require phase $\gamma$, whereas
opposite nonzero coordinates require phase $-\gamma$. We repeatedly use
the elementary fact that a rational eigenvalue of an integer matrix is
an integer.

\begin{lemma}\label{lem:automorphism-periodicity}
For adjacency PST or PGST from $x$ to $y$, every graph automorphism
fixing $x$ fixes $y$. If PST occurs at time $t$, then $x$ and $y$
are periodic at time $2t$.
\end{lemma}

\begin{proof}
An automorphism matrix $S$ commutes with $U_A(t)$. If $Se_x=e_x$, then
\[
 \gamma Se_y=SU_A(t)e_x=U_A(t)Se_x=\gamma e_y.
\]
For PGST, the same calculation holds after taking a transfer limit.
For the periodicity assertion, the matrix $U_A(t)$ is symmetric and unitary. Since its $(y,x)$-entry has
modulus one, its $(x,y)$-entry is the same number and all other entries
in column $y$ vanish. Thus $U_A(t)e_y=\gamma e_x$ and
$U_A(2t)e_x=\gamma^2e_x$, with the analogous identity at $y$.
\end{proof}

For an equitable vertex partition with classes $C_1,\ldots,C_d$, let $S$
have columns $|C_j|^{-1/2}\one_{C_j}$. Then $S^{\mathsf T}S=I$ and
$A(G)S=SQ$ for the symmetric quotient $Q=S^{\mathsf T}A(G)S$.
Every eigenvector $f$ of $Q$ lifts to $Sf$, an eigenvector of $A(G)$
constant on each class. If $f$ has no zero coordinates, its eigenvalue
belongs to the support of every vertex of $G$.

The vertices of $G^{(n)}$ are $(v,j)$ with $v\in V(G)$ and $1\le j\le n$.
The fibre $T_v$ is the independent set of all copies of $v$. Copies of
$u$ and $v$ are adjacent precisely when $uv$ is an edge of $G$. In the
order with the original vertex first,
\[
 A(G^{(n)})=A(G)\otimes J_n,
 \qquad L(G^{(n)})=nD(G)\otimes I_n-A(G)\otimes J_n.
\]
For the standard decomposition see \cite[Section~2]{MPK2025}.

\begin{proposition}\label{prop:blowup-decomposition}
Put $R_n=J_n/n$ and $Q_n=I_n-R_n$. Then
\begin{align}
 e^{itA(G^{(n)})}
  &=e^{intA(G)}\otimes R_n+I\otimes Q_n,
  \label{eq:adjacency-decomposition}\\
 e^{itL(G^{(n)})}
  &=e^{intL(G)}\otimes R_n+e^{intD(G)}\otimes Q_n.
  \label{eq:laplacian-decomposition}
\end{align}
If $n\ge3$, then $G^{(n)}$ has neither adjacency nor Laplacian PGST
between distinct vertices.
\end{proposition}

\begin{proof}
The orthogonal projections $R_n,Q_n$ split the two matrices as
\[
 A(G^{(n)})=nA(G)\otimes R_n,
 \quad L(G^{(n)})=nL(G)\otimes R_n+nD(G)\otimes Q_n.
\]
Taking exponentials on the two invariant subspaces gives the formulas.
For distinct copies of $v$, the Laplacian transition entry is
\[
 \frac1n\bigl((e^{intL(G)})_{v,v}-e^{intd_v}\bigr),
\]
whose absolute value is at most $2/n$. For copies of different base
vertices the entry is $(e^{intL(G)})_{u,v}/n$, of absolute value at most
$1/n$. The adjacency formulas have the same bounds, with $e^{intd_v}$
replaced by $1$. Both bounds are strictly below one when $n\ge3$.
\end{proof}

\subsection{The twin-pair phase criterion}

We use the following form of the integer-relation criterion for twins
\cite[Theorem~13]{KMP2023}. It applies to both graph matrices used here.

\begin{proposition}\label{prop:twin-parity}
Let $B$ be real symmetric, let $x\ne y$, and suppose
$B(e_x-e_y)=c(e_x-e_y)$. Let $\Lambda$ be the eigenvalue support of
$e_x+e_y$. Then PGST from $x$ to $y$ occurs if and only if
\begin{equation}\label{eq:cubic-twin-parity}
\sum_{\theta\in\Lambda}k_\theta(\theta-c)=0,
\quad k_\theta\in\mathbb Z
\quad\Longrightarrow\quad
\sum_{\theta\in\Lambda}k_\theta\in2\mathbb Z.
\end{equation}
In particular, this condition implies $c\notin\Lambda$.
\end{proposition}

\begin{proof}
Write $d_\pm=e_x\pm e_y$. By symmetry and unitarity, transfer from
$x$ to $y$ gives the same limit from $y$ to $x$. Thus the limits on
$d_+$ and $d_-$ have opposite phases. Projecting onto the respective
eigenspaces gives
$e^{it_j(\theta-c)}\to-1$ for every $\theta\in\Lambda$.
Conversely, these limits and a subsequence with $e^{it_jc}\to\eta$
give $e^{it_jB}d_+\to-\eta d_+$ and
$e^{it_jB}d_-\to\eta d_-$, hence
$e^{it_jB}e_x\to-\eta e_y$.
Kronecker's theorem says precisely that every integer relation among
the frequencies must annihilate these target phases. This is
\eqref{eq:cubic-twin-parity}. If $c\in\Lambda$, the relation with
$k_c=1$ violates the condition.
\end{proof}

The next consequence is the case $P_-=x-c$ of the irreducible-polynomial
criterion of Eisenberg, Kempton and Lippner
\cite[Theorem~2.11]{EKL2019}.

\begin{corollary}\label{cor:irreducible-positive-support}
Under the hypotheses of Proposition~\ref{prop:twin-parity}, suppose
$c\in\mathbb Q$ and $\Lambda$ consists of all roots of an irreducible
polynomial $p\in\mathbb Q[x]$ of degree $d$. If the sum $T$ of its
roots satisfies $T\ne dc$, then PGST occurs.
\end{corollary}

\begin{proof}
Let $F$ be the splitting field of $p$. Each root has field trace
$[F:\mathbb Q]T/d$. Taking field traces of an integer relation in
\eqref{eq:cubic-twin-parity} gives
\[
[F:\mathbb Q](T/d-c)\sum_\theta k_\theta=0.
\]
Thus the coefficient sum is zero and, in particular, even.
\end{proof}

\section{Perfect matchings in the fibres}\label{sec:fibre-matchings}
Let $P$ be the permutation matrix of a perfect matching on $n$ vertices,
$n\ge4$ even. Independent permutations in the fibres give
\[
 \mathcal M_n(G)=G[(n/2)K_2],\qquad
 W=A(G)\otimes J_n,\qquad B=I\otimes P.
\]
Since $B^2=I$ and $BW=WB=W$, Proposition~\ref{prop:blowup-decomposition} gives
\begin{equation}\label{eq:matching-exponential}
 U(t)=(\cos t\,I+i\sin t\,B)
       \bigl(e^{intA(G)}\otimes R_n+I\otimes Q_n\bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main:matching}]
Choose two matching edges $xy,x'y'$ above $v$. Consider the restrictions
of $W+B$ to the following invariant subspaces.
\[
\begin{array}{c|c|c}
\text{vector or subspace}& W+B & \text{required phase}\\ \hline
 e_x-e_y&-1&-\gamma\\
 e_x+e_y-e_{x'}-e_{y'}&1&\gamma\\
 \R^{V(G)}\otimes\one_n& nA(G)+I&\gamma\ \text{on the support of }v
\end{array}
\]
The first two rows follow from \eqref{eq:eigenvector-phase}.
The constant projections of $e_x,e_y$ coincide. Thus, with
$\Sigma=\Sigma_v^A(G)$,
\begin{equation}\label{eq:matchphases}
 U(t_j)e_x\longrightarrow\gamma e_y
 \quad\Longleftrightarrow\quad
 e^{it_j}\longrightarrow\gamma\in\{i,-i\},\qquad
 e^{int_j\lambda}\longrightarrow1\quad(\lambda\in\Sigma).
\end{equation}
The reverse implication follows from \eqref{eq:matching-exponential}.

For PST we obtain $t=(2k+1)\pi/2$ and
$n(2k+1)\lambda\in4\Z$. Each $\lambda$ is a rational algebraic
integer. Thus $\lambda\in\Z$ and $4\mid n\lambda$.
Conversely, these conditions give transfer at $\pi/2$.

For PGST apply Kronecker's theorem to $1$ and the $n\lambda$.
An integral relation satisfies
\[
 h+n\sum_{\lambda\in\Sigma}c_\lambda\lambda=0
 \quad\Longrightarrow\quad
 -h/n=\sum_{\lambda\in\Sigma}c_\lambda\lambda\in\Z
\]
by the same integrality argument. Thus the possible first coefficients
form $n\mathcal R_v(G)$. Either choice of $\gamma$ in
\eqref{eq:matchphases} works precisely when all these coefficients
are divisible by four. For $4\mid n$ the same calculation applies to
the entire spectrum. Taking $\gamma=i$ in \eqref{eq:matching-exponential}
gives the asserted limit in operator norm.
\end{proof}

\begin{corollary}\label{cor:four-divides}
For $4\mid n$ the PST criterion is $\Sigma_v^A(G)\subseteq\Z$.
For $n\equiv2\pmod4$ it is $\Sigma_v^A(G)\subseteq2\Z$.
A nonempty set of fibres has simultaneous PGST along
all its edges if and only if $n\mathcal R\subseteq4\Z$, where
$\mathcal R$ is defined using the union of the local supports.
\end{corollary}
\begin{proof}
Apply \eqref{eq:matchphases} to the union. The first limit fixes the
phase in every selected fibre.
\end{proof}

\begin{example}\label{ex:pgst-relation-group}
At each vertex of $P_3$ the nonzero support is $\{\sqrt2,-\sqrt2\}$.
At each vertex of $C_5$ it is $\{2,(-1\pm\sqrt5)/2\}$. Hence
\[
 \mathcal R_v(P_3)=0,\qquad \mathcal R_v(C_5)=\Z.
\]
For $n\equiv2\pmod4$, $n\ge6$, the first graph gives proper PGST
along every added edge and the second gives none. The only integral
eigenvalue of $C_5$ is even.
\end{example}

\subsection{The coverage obstruction}\label{sec:matching-coverage}
\begin{lemma}\label{lem:periodic-perron-integrality}
Let $X$ be connected and nonbipartite. If $u$ is periodic and
$c\in\Sigma_u^A(X)\cap\Z$ with $c\le0$, then $\Sigma_u^A(X)\subseteq\Z$.
\end{lemma}
\begin{proof}
Put $\alpha=\rho(A(X))$. Positivity of the Perron vector gives
$\alpha\in\Sigma_u^A(X)$. At a period $T$ we have
\[
 T(\lambda-c)\in2\pi\Z,\qquad
 \frac{\lambda-c}{\alpha-c}\in\Q\qquad(\lambda\in\Sigma_u^A(X)).
\]
The support is the root set of the rational minimal polynomial of
$A(X)$ at $e_u$. Thus $\sigma(\alpha-c)=q_\sigma(\alpha-c)$ for each
Galois automorphism, with $q_\sigma\in\Q$. Finite order gives
$q_\sigma=\pm1$. The negative sign would give the eigenvalue
$2c-\alpha\le-\alpha$, contrary to Perron--Frobenius. Hence $\alpha$
and then every supported eigenvalue are rational algebraic integers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:coverage}]
Write $X=G^{(n)}+M$. By Proposition~\ref{prop:blowup-decomposition},
$M\ne\varnothing$. Hence $X$ contains a triangle.
Swaps of matching partners and permutations of the uncovered vertices
in a fibre fix every vertex outside the respective class. Since each
number of uncovered vertices is even, Lemma~\ref{lem:automorphism-periodicity}
leaves only
\[
 xy\in M,\quad c=-1,\qquad\text{or}\qquad
 \{x,y\}=\{\text{uncovered vertices in one fibre}\},\quad c=0.
\]
In either case $A(X)(e_x-e_y)=c(e_x-e_y)$. Periodicity at $x$ and
Lemma~\ref{lem:periodic-perron-integrality} give $\rho(A(X))\in\Z$.

Let $z,p$ be positive Perron vectors of $G,X$, respectively. Put
$w=z\otimes\one_n$ and let $B_M$ denote the matching matrix. Then
\[
 \rho(A(X))-n\rho(A(G))
 =\frac{p^{\mathsf T}B_Mw}{p^{\mathsf T}w}
 =\frac{\sum_{u\text{ covered}}p_uw_u}{\sum_u p_uw_u}.
\]
This positive integer is at most one. Equality forces full coverage.
Now apply Theorem~\ref{main:matching}.
\end{proof}

In particular, a matching confined to one fibre cannot give PST over
a connected regular graph of positive degree.

\section{Matching perturbations of complete bipartite graphs}
\label{sec:complete-bipartite}
Let $H=K_{a,b}+M$, where $a,b\ge1$ and $M$ is a matching in the complement. In each part we distinguish the covered and uncovered vertices. We call a part pure if it is empty or full with respect to the matching. The nonempty classes form an equitable partition.

Write $(r_A,s_A),(r_B,s_B)$ for the numbers of covered and uncovered
vertices. A vertex in Figure~\ref{fig:quot} represents a class.
Its label gives its size and, in parentheses, its diagonal entry.
A line between classes of orders $d_i,d_j$ has weight $\sqrt{d_id_j}$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\y/\n in {0/0/a,1.8/0/b,4/0/c,5.8/.6/d,5.8/-.6/e,8.4/.6/f,8.4/-.6/g,10.2/.6/h,10.2/-.6/i}
 \coordinate (\n) at (\x,\y);
\draw[thick] (a)--(b) (d)--(c)--(e) (f)--(h)--(g)--(i)--(f);
\foreach \n in {a,b,c,d,e,f,g,h,i} \node[circle,draw,fill=white,inner sep=2pt] at (\n) {};
\node[above=3pt] at (a) {$a\,(\delta_A)$};
\node[above=3pt] at (b) {$b\,(\delta_B)$};
\node[above=3pt] at (c) {$a\,(\delta)$};
\node[right=3pt] at (d) {$r\,(1)$};
\node[right=3pt] at (e) {$s\,(0)$};
\node[left=3pt] at (f) {$r_A\,(1)$};
\node[left=3pt] at (g) {$s_A\,(0)$};
\node[right=3pt] at (h) {$r_B\,(1)$};
\node[right=3pt] at (i) {$s_B\,(0)$};
\foreach \x/\n in {.9/{Two pure parts},4.95/{One partial part},9.3/{Two partial parts}}
 \node at (\x,-1.17) {\n};
\end{tikzpicture}
\caption{The symmetric quotients of $K_{a,b}+M$.}\label{fig:quot}
\end{figure}

\begin{lemma}\label{lem:partial-quotient}
The quotient $Q$ has simple spectrum and every eigenvalue occurs
at every vertex. With a partial part there is a root in $(0,1)$
and none in $\{-1,0,1\}$.
\end{lemma}
\begin{proof}
For $j=A,B$ put $u_j=(\sqrt{r_j},\sqrt{s_j})^{\mathsf T}$,
$D_j=\operatorname{diag}(1,0)$, deleting empty classes.
The off-diagonal block is $u_Au_B^{\mathsf T}$. By the Schur complement
and $u_A^{\mathsf T}(xI-D_A)^{-1}u_A=(ax-s_A)/(x(x-1))$, we have
\begin{equation}\label{eq:four-cell-polynomial}
 x^2(x-1)^2-(ax-s_A)(bx-s_B)
 =\det(xI-Q)\prod_{\text{missing classes }j}(x-\delta_j).
\end{equation}
Here $\delta_j$ is $1$ for a missing matched class and $0$ otherwise.
For two partial parts the left side is negative at $-1,0,1$ and
positive at $s_A/a$. For $A$ pure of diagonal $\delta$ and $B$ partial,
\[
 f(x)=\det(xI-Q)=(x-\delta)x(x-1)-a(bx-s_B)
\]
has values $a(b+s_B)-2(1+\delta)>0$, $as_B>0$, $-ar_B<0$ at
$-1,0,1$. In either case, an eigenvector satisfies
\[
 (\lambda I-D_A)v_A=u_A(u_B^{\mathsf T}v_B),\qquad
 (\lambda I-D_B)v_B=u_B(u_A^{\mathsf T}v_A).
\]
A zero coordinate forces both blocks to vanish. This proves simplicity
and full support. The two-class case follows from the nonzero off-diagonal entry.
\end{proof}

\begin{lemma}\label{lem:bigcell}
If at least one part is partial, every same-part transfer pair forms
an entire class of size two. All such transfers are proper.
\end{lemma}
\begin{proof}
Transpositions of uncovered vertices and swaps of partners leave us to exclude a matching
edge in a class of order at least four. As in \eqref{eq:matchphases},
the local modes $\pm1$ give $e^{it_j}\to\gamma=\pm i$.
Every quotient phase tends to $\gamma$. Hence, writing $d$ for the order of $Q$,
\[
  \gamma^{\tr Q}=\gamma^d,\qquad
  d-\tr Q=\#\{\text{nonempty unmatched classes}\}\in\{1,2\},
\]
a contradiction. Every candidate has $-1$ or $0$ in its support.
Since the graph contains a triangle, Lemmas~\ref{lem:periodic-perron-integrality}
and~\ref{lem:partial-quotient} exclude PST.
\end{proof}

\subsection{Pairs in different parts}

\begin{theorem}\label{thm:cross-part-pgst-all-sizes}
Let $x\in A$ and $y\in B$. Then $K_{a,b}+M$ admits PGST between
$x$ and $y$ if and
only if $a=b$ is odd and $x,y$ are the only vertices not covered by
$M$.
If $a=b=1$, this is PST on $K_2$, with minimum time $\pi/2$.
For every odd $a=b\ge3$, the transfer is proper PGST.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:automorphism-periodicity}, swapping the ends of a
matching edge or two unmatched vertices forces $x,y$ to be the unique
unmatched vertices of their parts. Commutation with the walk gives
\[
 b=\|A(H)e_x\|^2=\|A(H)e_y\|^2=a .
\]
Thus $a=b=2r+1$. For $r=0$ we have $K_2$.

Conversely assume $r\ge1$ and let $f_A,f_B$ be the normalized
indicators of the covered classes. On the respective bases
$2^{-1/2}(f_A\pm f_B,e_x\pm e_y)$ the two restrictions are
\[
 Q_+=\begin{pmatrix}2r+1&\sqrt{2r}\\ \sqrt{2r}&1\end{pmatrix},
 \qquad
 Q_-=\begin{pmatrix}1-2r&-\sqrt{2r}\\ -\sqrt{2r}&-1\end{pmatrix}.
\]
Each second coordinate is cyclic, with signed support polynomials
\begin{equation}\label{eq:cross-part-signed-polynomials}
 P_+(z)=z^2-(2r+2)z+1,\qquad P_-(z)=z^2+2rz-1 .
\end{equation}
They are distinct and irreducible since $r(r+2)$ and $r^2+1$ lie
strictly between $r^2$ and $(r+1)^2$. In an integral relation on
the four roots with coefficient sum zero, let $S_\pm$ denote the
two partial sums of coefficients. Normalized trace gives
\[
 S_++S_-=0,\qquad (r+1)S_+-rS_-=0
 \quad\Longrightarrow\quad S_+=S_-=0 .
\]
Taking a positive-block root as reference, Kronecker's theorem gives
relative phases $1,-1$ on the two blocks, respectively
\cite[Theorem~2.11]{EKL2019}. For PST the products of the two phases
in each block agree, and the two positive-block phases agree. Hence
\[
 (2r+1)t/\pi\in\Z,\qquad \sqrt{r(r+2)}\,t/\pi\in\Z,
\]
which is impossible for $t>0$.
\end{proof}

\subsection{Two pure parts}
\label{sec:general-pure-parts}

\begin{theorem}\label{thm:general-pure-parts-same-part}
Suppose that both parts of $K_{a,b}$ are pure under the added
matching, allowing arbitrary positive part orders subject to a full
part having positive even order.  The same-part transfer pairs are
classified as follows.
\begin{enumerate}
\item If both parts are empty, the only same-part PGST pairs are the
two vertices of a part of order $2$.  Each has PST with minimum time
$\pi/\sqrt{ab}$ and phase $-1$.
\item If the part of order $a$ is full and the part of order $b$ is
empty, the only possible same-part PGST pairs are the unique matching
edge when $a=2$, and the two unmatched vertices when $b=2$.
Each such pair has PGST if and only if $1+4ab$ is not a square.
Every such occurrence is proper.
\item If both parts are full, so $a,b\ge2$ are even, the only
same-part PGST pairs are matching partners.  They have PGST if and
only if
\[
 \sqrt{ab}\notin\mathbb Z\quad\text{or}\quad
 \sqrt{ab}\in4\mathbb Z.
\]
PST occurs exactly in the second case, with minimum time $\pi/2$.
The irrational case gives proper PGST. In both affirmative cases
all matching partners share a PGST sequence with phase $i$.
\end{enumerate}
The assertion in (2) also applies with the roles of the parts reversed.
\end{theorem}

\begin{proof}
The automorphisms in each class leave only matching partners and
whole unmatched classes of size two. The quotient is
$Q=\left(\begin{smallmatrix}\delta_A&\sqrt{ab}\\
\sqrt{ab}&\delta_B\end{smallmatrix}\right)$.
A candidate pair has antisymmetric eigenvalue $c=-1$ for partners,
$c=0$ for a class of two uncovered vertices. Its symmetric support is
$\Spec(Q)$ with the additional value $1$ precisely for a matched
class of size at least four.

If both parts are empty we need $e^{\pm it\sqrt{ab}}=-1$ for PST.
This proves (1). For one full and one empty part, a local $+1$ mode
would give $\gamma=\pm i$ and $\gamma^{\tr Q}=\gamma^2$, impossible
since $\tr Q=1$. The two shifted frequencies for a surviving pair are
\[
 \frac{1-2c+\sqrt{1+4ab}}2,\qquad
 \frac{1-2c-\sqrt{1+4ab}}2 .
\]
They are rationally independent for a nonsquare discriminant. For a
square discriminant they are integers of opposite parity and have a
relation of odd coefficient sum. Proposition~\ref{prop:twin-parity}
and Lemma~\ref{lem:periodic-perron-integrality} prove (2).

For two full parts put $q=\sqrt{ab}$. Every edge requires the two
frequencies $2\pm q$ to have limiting phase $-1$. If $q$ is integral,
it is even. At $q=2$ one frequency vanishes. For integral $q>2$ the primitive
relation has even sum exactly when
\[
 \nu_2(2+q)=\nu_2(2-q)\quad\Longleftrightarrow\quad4\mid q.
\]
In this case $\gcd(2+q,2-q)=2$, giving minimum time $\pi/2$.
For irrational $q$, the nonintegral Perron root $1+q$ excludes PST.
Finally, when $q$ is irrational or $4\mid q$, we can take
$e^{it_j}\to i$, $e^{it_jq}\to1$, by Kronecker's theorem or by taking
$t_j=\pi/2$, respectively. Then, with $B_M$ the matching matrix,
\[
 e^{it_jA(H)}=e^{it_jB_M}e^{it_jA(K_{a,b})}\longrightarrow iB_M
\]
since $B_MA(K_{a,b})=A(K_{a,b})B_M=A(K_{a,b})$.
\end{proof}

\subsection{Integer roots of the quotient}
We treat the cubic and the quartic together. The discarded factors in
\eqref{eq:four-cell-polynomial} make it possible to keep the same
equation when a class is empty.

\begin{lemma}\label{lem:all-boundary-cubic-factors}\label{lem:general-quartic-no-rational-root}
Suppose $A$ is partial and $r_A=2$ or $s_A=2$.
The quotient has an integer eigenvalue $m$ precisely in the following cases.
\[
\begin{array}{c|c|c|c}
 A & B &\text{orders}&m\\ \hline
 r_A=2 &\text{empty}& a=4b+4 &2b+1\\
 s_A=2 &\text{full}& a=4b+4 &-2b\\
 r_A=2 &\text{empty}& (a,b)=(5,2)&-3
\end{array}
\]
In particular, there is no rational root when both parts are partial
and one of the four classes has size two.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:partial-quotient} it suffices to solve
\begin{equation}\label{eq:commonroot}
 (am-s_A)(bm-s_B)=m^2(m-1)^2,\qquad m\in\Z\setminus\{-1,0,1\}.
\end{equation}
The substitution $m\mapsto1-m$ exchanges $r_j$ and $s_j$ in both
parts.

\smallskip\noindent
\emph{Case 1.} Let $a=2u$ with $u\ge2$. Take $m\ge2$, allowing
$0\le s_B\le b$ with no parity restriction.
If $s_A=2$, then $um-1\mid(m-1)^2$ by coprimality with $m$.
The complementary divisor is $-1$ modulo $m$, and hence at least
$m-1$. This contradicts $um-1>m-1$.

If $r_A=2$, then $D=u(m-1)+1$ divides $m^2$.
Now $0<m^2/D<m$ and $m^2/D\equiv1\pmod{m-1}$, so $D=m^2$.
It follows that
\[
 u=m+1,\qquad bm-s_B=(m-1)^2/2,\qquad
 \frac{(m-1)^2}{2m}\le b\le\frac{m-1}{2}.
\]
Here $m$ is odd. The interval has length less than $1/2$, so
$b=(m-1)/2$ and $s_B=b$. Reflection gives the second row.

\smallskip\noindent
\emph{Case 2.} Let $a$ be odd. Then $r_A=2$.
For $m\ge2$ even, $D=a(m-1)+2$ is coprime to $m-1$, so
$E=m^2/D$ is an integer. But $0<2E<m$ and $2E\equiv1\pmod{m-1}$,
which is impossible. For $m=2h+1\ge3$ we have
\[
 (ah+1)\frac{bm-s_B}{2}=h^2(2h+1)^2,\qquad bm-s_B=2bh+r_B.
\]
Thus $E=(2h+1)^2/(ah+1)$ is integral, $0<E<2h+1$ and
$E\equiv1\pmod h$. The choice $E=1$ gives $a=4h+4$.
The choice $E=h+1$ gives $h+1\mid1$. Both are impossible.

For $m\le-2$ put $t=1-m\ge3$. Then
\[
 (at-2)(bt-r_B)=t^2(t-1)^2.
\]
If $t$ is odd, $E=(t-1)^2/(at-2)$ is integral, with
$0<2E<t-1$ and $2E\equiv-1\pmod t$.
If $t=2h$, then $bt-r_B$ is even and
\[
 E=\frac{(2h-1)^2}{ah-1}\in\Z,\qquad 0<E<2h-1,\qquad
 E\equiv-1\pmod h.
\]
Hence $E=h-1$, so $a=4+1/(h-1)$, $h=2$ and $a=5$.
Now $3b+s_B=8$ forces $b=s_B=2$. This gives the last row.
Conversely, each row satisfies \eqref{eq:commonroot}.
\end{proof}

\subsection{One pure part and one partial part}
\label{sec:general-one-pure}

Let $A$ have order $a\ge1$ and be pure under the added matching.
Put $\delta=0$ if $A$ is empty and $\delta=1$ if it is full. The latter
case requires $a$ to be positive and even.  Let the other part have
$r\ge2$ matched vertices and $s\ge1$ unmatched vertices, where $r$ is
even, and put $b=r+s$. By Lemma~\ref{lem:partial-quotient} we have
\[
 f(x)=(x-\delta)x(x-1)-a(bx-s),\qquad \tr Q=1+\delta.
\]

\begin{lemma}\label{lem:general-cubic-parity}
Let a candidate pair have antisymmetric eigenvalue $c\in\{-1,0\}$
and symmetric support equal to the three roots of $f$.
If $f$ is irreducible over $\mathbb Q$, the pair has PGST.
Otherwise $f$ has exactly one integer root $m$ and an irreducible
quadratic factor, and the pair has PGST if and only if
\begin{equation}\label{eq:general-cubic-valuation}
 \nu_2(m-c)=\nu_2(1+\delta-3c).
\end{equation}
Equivalently, the conditions on the integer root are
\[
 \begin{array}{c|cc}
 &c=-1&c=0\\ \hline
 \delta=0&m\equiv3\pmod8&m\text{ odd}\\
 \delta=1&m\text{ even}&m\equiv2\pmod4.
 \end{array}
\]
Every possible integer root divides $as$.
\end{lemma}

\begin{proof}
Write $T=1+\delta$.  In the irreducible case, taking the field trace
of $\sum_j k_j(\lambda_j-c)=0$ gives
$(T/3-c)\sum_jk_j=0$.  As $T>0$ and $c\le0$, every such relation
has coefficient sum zero.  The twin-pair Kronecker criterion gives
PGST.

A reducible monic integer cubic has an integer root.  It cannot have
two integer roots, since then all three would be integers, contrary
to the root in $(0,1)$.  Let its roots be $m,\alpha,\beta$, where
$\alpha,\beta$ are conjugate quadratic irrationals with sum $T-m$.
Every integer relation on the shifted roots has the form
\[
 k(m-c)+h(\alpha-c)+h(\beta-c)=0,
 \quad\text{or}\quad ku+hv=0,
\]
where $u=m-c\ne0$ and $v=T-m-2c$.
Its coefficient sum has the parity of $k$.
With $g=\gcd(|u|,|v|)$, all such $k$ are integer multiples of
$v/g$.  They are all even exactly when
$\nu_2(v)>\nu_2(u)$, taking $\nu_2(0)=\infty$ in this intermediate
calculation.  Since $u+v=T-3c>0$, that condition is equivalent to
\eqref{eq:general-cubic-valuation}.  Substituting the two possibilities
for $T$ and $c$ gives the table.  The assertion about signed divisors
is the rational-root theorem.
\end{proof}

\begin{theorem}\label{thm:general-one-pure-same-part}
With the notation of this subsection, all same-part PGST
pairs are as follows.
\begin{enumerate}
\item If $r=2$, the unique matching edge in the partial part has PGST
when $\delta=1$.  When $\delta=0$, it has PGST except in either of
the following cases.
\[
 (a,b)=(2,5),\qquad
 b=4a+4\ \text{and}\ a\not\equiv1\pmod4.
\]
\item If $s=2$, the two unmatched vertices of the partial part have
PGST when $\delta=0$.  When $\delta=1$, they have PGST if and only if
$b\ne4a+4$.
\item If $a=2$, the two vertices of the pure part have PGST, with the
following exceptions.  For $\delta=0$, PGST fails precisely when
\begin{equation}\label{eq:empty-two-vertex-exceptions}
 \begin{aligned}
 b&=2h^2+2\varepsilon j,\\
 r&=2j(2h+\varepsilon),\qquad
 s=2h(h-2j),
 \end{aligned}
 \qquad
 \begin{gathered}
 h\ge3,\quad 1\le j<h/2,\\
 \varepsilon\in\{1,-1\}.
 \end{gathered}
\end{equation}
For $\delta=1$, PGST fails precisely when
\begin{equation}\label{eq:full-two-vertex-exceptions}
 \begin{aligned}
 b&=2h^2+\varepsilon j,\\
 r&=2h(h-j),\qquad
 s=j(2h+\varepsilon),
 \end{aligned}
 \qquad
 \begin{gathered}
 h\ge2,\quad1\le j<h,\\
 \varepsilon\in\{1,-1\}.
 \end{gathered}
\end{equation}
All parameters $h,j$ in these formulas are integers.  In both exception
families $h<\sqrt b$, so these are finite arithmetic tests for a
prescribed graph.
\end{enumerate}
There are no other same-part PGST pairs.  Every PGST occurrence in
this theorem is proper.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:partial-quotient} and~\ref{lem:bigcell}, we need
only consider classes of size two. Their symmetric support consists
of all three roots of $f$. Interchanging $A,B$ in
Lemma~\ref{lem:all-boundary-cubic-factors} gives
\[
\begin{array}{c|c|c|c}
\text{Pair in }B&\delta&\text{condition for reducibility}&m\\ \hline
 r=2&0&b=4a+4&2a+1\\
 r=2&0&(a,b)=(2,5)&-3\\
 s=2&1&b=4a+4&-2a
\end{array}
\]
In the first row $2a+1\equiv3\pmod8$ precisely when
$a\equiv1\pmod4$. In the second row $-3\equiv5\pmod8$. In the third
row $a$ is even and $4\mid m$. Thus Lemma~\ref{lem:general-cubic-parity}
proves (1) and (2).

For (3), set $a=2$.  If $\delta=0$, the pure-part pair has
antisymmetric eigenvalue $0$, and
Lemma~\ref{lem:general-cubic-parity} excludes PGST exactly when the
cubic has an even integer root $m$.  The root equation gives
\[
 s=bm-\frac{m^2(m-1)}2,\qquad r=b-s.
\]
Substitute $m=-2\varepsilon h$, with $h\ge1$.  Positivity of $r,s$
places $b$ strictly between $2h^2$ and $2h^2+\varepsilon h$, in the
appropriate order. Writing $b=2h^2+\varepsilon k$ gives
\[
 r=(2h+\varepsilon)k,\qquad s=2h(h-k),\qquad0<k<h.
\]
Since $r$ is even and $2h+\varepsilon$ is odd, $k=2j$.
The nonempty parameter range is exactly
\eqref{eq:empty-two-vertex-exceptions}.

If $\delta=1$, the pure-part pair has antisymmetric eigenvalue $-1$,
and PGST fails exactly when the integer root $m$ is odd.  Now
\[
 s=bm-\frac{m(m-1)^2}2,\qquad r=b-s.
\]
Writing $m=1+2\varepsilon h$, positivity gives
$b=2h^2+\varepsilon j$, with $0<j<h$, and then
\[
 r=2h(h-j),\qquad s=j(2h+\varepsilon).
\]
The nonempty range has $h\ge2$, giving
\eqref{eq:full-two-vertex-exceptions}.  Conversely, substitution
shows that every parameter choice in the two displayed families
does produce the stated integer root, so each exception is necessary
and sufficient.
\end{proof}

\begin{example}
Let $a=2$, $b=5$, and add just one edge in the second part. The cubic on the three nonempty classes is
\[
 x^3-x^2-10x+6=(x+3)(x^2-4x+2).
\]
For the added edge, $c=-1$, and $\nu_2(-3-c)=1$ whereas $\nu_2(1-3c)=2$. For the two vertices in the first part, $c=0$, and both valuations are zero. Thus the same quotient excludes PGST at the inserted edge and gives proper PGST between the two vertices in the opposite part.
\end{example}

\subsection{Two partial parts}
\label{sec:general-partial-quartic}\label{sec:both-partial-pgst}

Suppose that both parts of $K_{a,b}$ are partially covered by the
added matching. We now allow arbitrary integers $a,b\ge3$.
Write $r_A,r_B$ for the numbers of matched vertices and $s_A,s_B$ for
the numbers of unmatched vertices. Thus
\begin{equation}\label{eq:general-partial-counts}
 a=r_A+s_A,\qquad b=r_B+s_B,\qquad
 r_A,r_B\in2\mathbb Z_{>0},\quad s_A,s_B\in\mathbb Z_{>0}.
\end{equation}
The normalized quotient on the four classes has characteristic
polynomial
\begin{equation}\label{eq:general-partial-polynomial}
 p(x)=x^2(x-1)^2-(ax-s_A)(bx-s_B).
\end{equation}
Moreover,
\[
 p(0)<0,\qquad p(1)<0,\qquad p(s_A/a)>0,\qquad
 p(-1)=4-(a+s_A)(b+s_B)<0.
\]
Consequently two roots lie in $(0,1)$, one lies below $-1$, and one
lies above $1$.

\begin{lemma}\label{lem:general-quartic-parity}\label{lem:quartic-pair-parity}
Assume \eqref{eq:general-partial-counts} and suppose that at least
one of the four classes has size two. Let
$\lambda_1,\ldots,\lambda_4$ be the roots of $p$.
For $c\in\{-1,0\}$, every integer relation
\[
 \sum_{j=1}^4m_j(\lambda_j-c)=0
\]
has even coefficient sum. More strongly, every relation
\begin{equation}\label{eq:general-quartic-integer-relation}
 q+\sum_{j=1}^4m_j\lambda_j=0,
 \qquad q,m_1,\ldots,m_4\in\mathbb Z,
\end{equation}
has $\sum_jm_j$ even.
\end{lemma}

\begin{proof}
The first assertion follows from the stronger one by setting
$q=-c\sum_jm_j$. Since $p$ is a monic quartic with no rational roots,
it is either irreducible or a product of two monic irreducible
quadratics in $\mathbb Z[x]$.

If $p$ is irreducible, its root sum is $2$. Taking the field trace in
its splitting field of \eqref{eq:general-quartic-integer-relation}
gives
\[
 q+\frac12\sum_jm_j=0,
\]
so the coefficient sum is even.

Suppose $p$ factors into two irreducible quadratics. A monic integer
quadratic cannot have both roots in $(0,1)$, since their product
would be an integer strictly between $0$ and $1$. Consequently each
factor contains one root in $(0,1)$. Their traces sum to $2$, so they
can be written
\[
 q_-(x)=x^2+(h-1)x-d,\qquad
 q_+(x)=x^2-(h+1)x+v,
\]
where $h\ge2$ and $d,v$ are positive integers. Evaluating at $1$
gives $d<h$ and $v<h$. Their positive nonsquare discriminants satisfy
\[
 \Delta_-=(h-1)^2+4d,\qquad
 \Delta_+=(h+1)^2-4v,
 \qquad h-1<\sqrt{\Delta_-},\sqrt{\Delta_+}<h+1.
\]
If the quadratic fields are distinct, the independence over
$\mathbb Q$ of $1,\sqrt{\Delta_-},\sqrt{\Delta_+}$ forces equal
coefficients on the two roots of each factor in
\eqref{eq:general-quartic-integer-relation}. Their total is even.

If the fields coincide, write $\Delta_-=Du^2$ and $\Delta_+=Dw^2$,
with $D>1$ squarefree and $u,w$ positive integers. The discriminants
have the same residue modulo $4$, namely $(h-1)^2$. Thus $u,w$ have
the same parity. If $u\ne w$, $\sqrt{\Delta_-}$ and $\sqrt{\Delta_+}$ differ by at least
$2\sqrt D>2$, contradicting their common open interval of length $2$.
Hence $\Delta_- = \Delta_+$. The irrational part of
\eqref{eq:general-quartic-integer-relation} now yields
$\sum_j\varepsilon_jm_j=0$ for signs $\varepsilon_j\in\{1,-1\}$.
Reduction modulo $2$ proves that $\sum_jm_j$ is even.
\end{proof}

\begin{theorem}\label{thm:general-both-partial-pgst}\label{thm:both-partial-pgst}
Let $a,b\ge3$ be arbitrary integers and let $M$ be a matching in the
complement of $K_{a,b}$ that partially covers both parts.
Use the matched and unmatched counts in
\eqref{eq:general-partial-counts}. Adjacency PGST between distinct
vertices occurs precisely for the following pairs.
\begin{enumerate}
\item the endpoints of the unique matching edge in either part with
$r_A=2$ or $r_B=2$,
\item the two unmatched vertices in either part with $s_A=2$ or
$s_B=2$,
\item the two vertices in different parts left unmatched when
$a=b$ and $s_A=s_B=1$.
\end{enumerate}
All these transfers are proper PGST. In particular, the graph admits
PGST if and only if some class has size $2$, or
$a=b$ and $s_A=s_B=1$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:bigcell} leaves only classes of size two in the same
part and excludes PST there.
For a pair in (1) or (2), its class has size $2$, so $e_x+e_y$ lies
entirely in the quotient subspace and has all four quotient roots in
its support. The antisymmetric eigenvalue is $c=-1$ in (1) and
$c=0$ in (2). Neither is a quotient root, since $p(-1),p(0)<0$.
Lemma~\ref{lem:general-quartic-parity} and the twin-pair criterion
of Proposition~\ref{prop:twin-parity} now give PGST.

Finally, Theorem~\ref{thm:cross-part-pgst-all-sizes} shows that the
cross-part pairs are exactly those in (3), and that their PGST is
proper because both parts have order at least three.
\end{proof}

\begin{corollary}\label{cor:general-partial-simultaneous}\label{cor:both-partial-simultaneous}
Under the hypotheses of Theorem~\ref{thm:general-both-partial-pgst},
suppose at least one of the four classes has size $2$. All the
within-part PGST pairs in (1) and (2) have a common sequence with
phase $-1$. More precisely, if the columns of $S$ are the normalized
characteristic vectors of the four classes, then some positive times
$t_j$ satisfy
\[
 e^{it_jA(K_{a,b}+M)}\longrightarrow I-2SS^{\mathsf T}
 \quad\text{in operator norm}.
\]
A cross-part PGST pair coexists with a within-part PGST pair only
when $a=b=3$ and one edge is added in each part. In this case the two
within-part matching pairs transfer simultaneously, but the
cross-part pair cannot share an approximating sequence with either
of them.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:general-quartic-parity} and Kronecker's theorem give
$e^{it_j}\to1$ and $e^{it_j\lambda_h}\to-1$ for all four quotient
roots. The quotient complement has spectrum contained in
$\{-1,0,1\}$, proving the stated operator limit. On a class of size
$2$, its block is $I_2-J_2$, the negative transposition matrix.

A cross-part PGST pair requires $s_A=s_B=1$ and $a=b$ odd.
A within-part PGST pair then requires $r_A=r_B=2$, so $a=b=3$.
For either within-part matching pair, all four quotient roots must
have the same limiting phase. For the cross-part pair, the roots of
$P_+$ and $P_-$ from \eqref{eq:cross-part-signed-polynomials} must
have opposite limiting phases. Both supports are nonempty, so no
sequence can satisfy these two requirements simultaneously.
\end{proof}

\begin{corollary}\label{cor:balanced-partial-pgst}
Let $a\ge4$ be even and let $M$ have $r/2$ edges in each part of
$K_{a,a}$, where $r$ and $s=a-r$ are positive even integers.
Then $K_{a,a}+M$ has adjacency PGST if and only if $r=2$ or $s=2$.
For $r=2$, every inserted edge is a proper PGST pair. For $s=2$,
the two unmatched vertices in each part form a proper PGST pair.
These are all the transfer pairs.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:both-partial-pgst}.
In this symmetric subfamily the quotient factorization is
\[
 p(x)=\bigl(x^2-(a+1)x+s\bigr)
       \bigl(x^2+(a-1)x-s\bigr).
\]
\end{proof}

\begin{example}\label{ex:both-partial-pgst}
Adding one edge to each part of $K_{6,6}$ gives proper PGST along
both inserted edges, while its four unmatched vertices in each part
cannot participate in PGST.  Adding two edges to each part instead
leaves exactly two unmatched vertices in each part. Those two pairs
have proper PGST, and none of the inserted edges does.
For $K_{4,4}$ with one edge in each part, all four natural pairs---the
two matching edges and the two unmatched pairs---admit proper PGST.
\end{example}

\subsection{The classification}
\begin{theorem}\label{thm:all-orders-classification}
For any positive part orders the PGST classification of $K_{a,b}+M$
is given by the following table.
\[
\begin{array}{ll}
\text{Position of the pair} & \text{Criterion}\\ \hline
 \text{Different parts} & a=b\ \text{odd, only the pair uncovered}\\
 \text{Same part, both parts pure} &\text{Theorem~\ref{thm:general-pure-parts-same-part}}\\
 \text{Same part, one partial part} &\text{Theorem~\ref{thm:general-one-pure-same-part}}\\
 \text{Same part, two partial parts} &\text{A whole class of size two}
\end{array}
\]
All PST pairs and their minimum times are as follows.
\[
\begin{array}{lll}
\text{Condition}&\text{Pair}&\text{Time}\\ \hline
 a=b=1 &\text{ends of }K_2&\pi/2\\
 M=\varnothing,\ 2\in\{a,b\}&\text{a part of order two}&\pi/\sqrt{ab}\\
 \text{Both full},\ \sqrt{ab}\in4\Z&\text{matching partners}&\pi/2
\end{array}
\]
\end{theorem}
\begin{proof}
Combine Theorems~\ref{thm:cross-part-pgst-all-sizes},
\ref{thm:general-pure-parts-same-part},
\ref{thm:general-one-pure-same-part} and~\ref{thm:general-both-partial-pgst}.
For even $a,b\ge4$ the first row of the PGST table disappears.
In the cubic case neither $a\equiv1\pmod4$ nor $(a,b)=(2,5)$ can
occur. This also proves Theorem~\ref{main:bipartite}.
\end{proof}

\begin{corollary}\label{cor:answers-adjacency}
Let $4\mid n$. A perfect matching in every fibre gives PST above each
vertex with integral adjacency support and simultaneous PGST along
all its edges. A matching in just one fibre need not give PST, even
for an adjacency integral base. For $G=K_{r,s}$, a matching anywhere
in the complement of $G^{(n)}$ giving PST exists if and only if
$rs$ is a square.
\end{corollary}
\begin{proof}
The first two assertions follow from Theorems~\ref{main:matching}
and~\ref{main:coverage}, taking $G=K_2$ for the second. For the last,
\[
 K_{r,s}^{(n)}=K_{nr,ns},\qquad
 n\sqrt{rs}\in4\Z\quad\Longleftrightarrow\quad\sqrt{rs}\in\Z .
\]
Apply Theorem~\ref{main:bipartite}.
\end{proof}

Each $K_{r,s}$ is Laplacian integral, since its Laplacian polynomial is
$x(x-r-s)(x-r)^{s-1}(x-s)^{r-1}$. Thus the hypothesis of integral
Laplacian support alone does not suffice for the adjacency question
in \cite[Section~11]{MPK2025}. Already $P_3^{(4)}=K_{4,8}$ gives a
counterexample for every matching in its complement.

\section{Simultaneous transfer and minimum matching size}
\label{sec:matching-cost}\label{sec:simultaneous-prescribed-cost}

Let $A,B$ be the parts of $K_{a,b}$. For a set $\mathcal P$ of unordered
pairs of distinct vertices, put
\[
 \mu(\mathcal P)=\min\bigl\{|M|:\ e^{it_j A(K_{a,b}+M)}e_x
    \longrightarrow\gamma_{xy}e_y\quad(\{x,y\}\in\mathcal P)\bigr\},
\]
where $M$ runs over matchings in $\overline{K_{a,b}}$, the sequence
$(t_j)$ is common to all pairs and $|\gamma_{xy}|=1$. Write
$\mu_{\rm PST}$ for the corresponding minimum with a common exact time.
An empty minimum is $\infty$. Both costs vanish for the empty family.
By symmetry and unitarity, distinct pairs meeting at a vertex have
infinite cost. Henceforth the pairs are disjoint.

\begin{proposition}\label{prop:fixed-matching-simultaneous}
Fix $M$ and a nonempty family of PGST pairs.
A cross-part pair cannot transfer simultaneously with any other pair.
For pairs within the parts, simultaneous transfer holds except when
exactly one part is partial and the family contains both a matching
edge and an unmatched pair. In every affirmative case the phases can
be chosen equal.
\end{proposition}

\begin{proof}
The Perron vector has positive entries. Its projection shows that
every limiting transfer phase equals the limit of the Perron phase.
The assertion for a cross-part pair follows from
Theorem~\ref{thm:cross-part-pgst-all-sizes} and
Corollary~\ref{cor:general-partial-simultaneous}. The latter also
settles two partial parts.

For one partial part, every candidate in
Theorem~\ref{thm:general-one-pure-same-part} has the same three
symmetric eigenvalues $\lambda_1,\lambda_2,\lambda_3$ and
antisymmetric eigenvalue $c=-1$ or $0$. For fixed $c$ the phase
conditions coincide. If both values occur, then
\[
 \gamma=-1,\qquad e^{it_j}\longrightarrow1,\qquad
 e^{it_j(1+\delta)}
   =\prod_{h=1}^3 e^{it_j\lambda_h}\longrightarrow-1,
\]
a contradiction.

For two pure parts use Theorem~\ref{thm:general-pure-parts-same-part}.
Only the case of one full and one empty part needs comment.
Two pairs require $a=b=2$. The roots
$\lambda_\pm=(1\pm\sqrt{17})/2$ sum to $1$. Taking $t_j=2\pi n_j$
with $e^{it_j\lambda_+}\to-1$ gives $e^{it_j\lambda_-}\to-1$ as well.
\end{proof}

\begin{corollary}\label{cor:cross-part-matching-cost-all-sizes}
A family containing a cross-part pair has finite PGST cost exactly
when it consists of that pair alone and $a=b$ is odd. The cost is
$a-1$. Its PST cost is finite only for $a=b=1$, when it is zero.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:cross-part-pgst-all-sizes} requires and permits a
perfect matching on the remaining vertices of each part.
\end{proof}

For a disjoint family within the parts let $k,\ell$ count the pairs in $A,B$,
respectively. Write $[P]=1$ if $P$ holds and $[P]=0$ otherwise. Set
\[
 C_{\rm PST}=\begin{cases}
 (a+b)/2,& a,b\text{ even and }\sqrt{ab}\in4\Z,\\
 \infty,&\text{otherwise},
 \end{cases}
 \qquad
 C=\begin{cases}
 (a+b)/2,&a,b\text{ even and }\sqrt{ab}\notin\Z\setminus4\Z,\\
 \infty,&\text{otherwise}.
 \end{cases}
\]
These are the respective costs when both parts are required to be full.

\begin{theorem}\label{thm:simultaneous-prescribed-cost}
Consider a nonempty disjoint family within the parts. If each prescribed pair lies in a part of order two, then
$\mu=\mu_{\rm PST}=0$. In all other cases $\mu_{\rm PST}=C_{\rm PST}$
and $\mu$ is given as follows.
\begin{enumerate}
\item Suppose $a,b\ge3$ and put $\kappa(m)=1+[m=4]$. For one pair in
$B$,
\begin{equation}\label{eq:prescribed-pair-pgst-cost}
 \mu=1+[\,b=4a+4\ \text{and}\ a\not\equiv1\pmod4\,].
\end{equation}
Interchange the parts for one pair in $A$. For $k+\ell\ge2$,
\[
 \mu=\begin{cases}
  2,& k\le\kappa(a),\quad \ell\le\kappa(b),\\
  C,&\text{otherwise}.
 \end{cases}
\]
\item Suppose, up to interchanging the parts, $a\le2$, $b\ge3$
and $\ell\ge1$. Then
\[
\begin{array}{c|cc}
 &\ell=1&\ell\ge2\\ \hline
 a=1 &1&\infty\\
 a=2,\ k=0 &1+[b\in\{5,12\}]&C\\
 a=2,\ k=1 &2-[b=4]&C
\end{array}
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The empty matching realizes every pair in a part of order two at time
$\pi/\sqrt{ab}$. Otherwise Theorem~\ref{thm:all-orders-classification}
forces both parts to be full for PST. In even parts every prescribed
family extends to perfect matchings. This gives the PST assertion and
the two costs under full coverage.

Suppose $a,b\ge3$. A single edge in $B$ serves its endpoints except
in the case indicated in~\eqref{eq:prescribed-pair-pgst-cost}, by
Theorem~\ref{thm:general-one-pure-same-part}. In that case $b>4$,
so no single edge can leave just two vertices of $B$ uncovered.
An edge in $A$ alone cannot serve a pair in $B$ either.

With exactly one partial part at most one pair transfers simultaneously,
by Proposition~\ref{prop:fixed-matching-simultaneous}. With two partial
parts the number in a part of order $m=r+s$ is at most
\[
 [r=2]+[s=2]\le\kappa(m).
\]
One edge in each part attains both bounds $\kappa(a),\kappa(b)$
simultaneously. Use a prescribed pair as the edge whenever possible.
A second prescribed pair in that part is then the uncovered pair.
Corollary~\ref{cor:general-partial-simultaneous} gives phase $-1$.
This also handles the exceptional singleton. Beyond these bounds
only two full parts can work.

Now $a\le2$. Two simultaneous pairs in $B$ require both parts to
be full. For one pair in $B$ alone, the single-edge test gives precisely
the two exceptions $(a,b)=(2,5),(2,12)$. Neither permits an uncovered
pair in $B$ at cost one. For $a=2$ add the edge in $A$ and the
prescribed edge in $B$. Their common cubic $x(x-1)^2-2(bx-b+2)$ is
irreducible by Lemma~\ref{lem:all-boundary-cubic-factors}, and both
have $c=-1$. Thus two edges suffice even when $k=1$. In this last
case one edge would have to lie in $B$, leaving the pair in $A$
unmatched. The pair in $B$ must then also be unmatched, so $b=4$.
Conversely the cubic $x^2(x-1)-2(4x-2)$ is irreducible, giving simultaneous transfer
for the two unmatched pairs.
\end{proof}

\begin{corollary}\label{cor:single-edge-rectangular}
An edge added to $K_{m,m}$, $m\ge3$, gives proper PGST at its endpoints.
For even $a,b\ge4$ an edge in $B$ gives proper PGST at its endpoints
exactly when $b\ne4a+4$. At equality there is no PGST pair.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:general-one-pure-same-part} with $r=2$ and
$\delta=0$. At equality $b-2>2$.
\end{proof}

\begin{corollary}\label{cor:maximum-simultaneous-pairs}
Let $a,b\ge4$ be even. The minimum costs for the existence of a
PGST pair and of a PST pair are $1$ and $C_{\rm PST}$, respectively.
The maximum number of simultaneous PGST pairs is
\[
 \begin{cases}
 (a+b)/2,&C<\infty,\\
 2,&C=\infty.
 \end{cases}
\]
\end{corollary}
\begin{proof}
One edge in a smaller part suffices for PGST.
If $C=\infty$, then $\sqrt{ab}=2q$ with $q$ odd.
Thus $a\equiv b\equiv2\pmod4$ and $\kappa(a)=\kappa(b)=1$.
Now apply Theorem~\ref{thm:simultaneous-prescribed-cost}.
\end{proof}

\begin{example}\label{ex:simultaneous-prescribed-cost}
Two prescribed disjoint pairs in the first part of $K_{4,4}$,
$K_{6,6}$ and $K_{6,8}$ have respective costs $2,\infty,7$.
In $K_{4,4}$ the same two edges can serve four pairs.
Transfer need not persist upon adding edges. In $K_{8,8}$ one edge
in $B$ gives PGST, two edges in $B$ give none, and completing the
matching in both parts gives PST.
\end{example}

\section{Matchings inside fibres and the cost of transfer}\label{sec:general-partial-fibres}

Let $G$ be any finite simple graph of order $m$, let $n\ge4$ be even,
and let $M$ be a matching all of whose edges lie inside the original
fibres of $G^{(n)}$. Put $X=G^{(n)}+M$. In the fibre above $v$, write
$r_v$ for the number of matched vertices and $s_v=n-r_v$ for the
number of unmatched vertices. Both numbers are even. Retain every
nonempty matched or unmatched class and denote its size by $d_\alpha$.
A class $\alpha=(v,\delta)$ has $\delta=1$ if it is matched and
$\delta=0$ if it is unmatched.

\subsection{A compact exact quotient and all candidate pairs}

Let $K$ be the integer equitable quotient on these classes.
\begin{equation}\label{eq:general-fibre-integer-quotient}
 K_{\alpha\beta}=
 \begin{cases}
 \delta,&\alpha=\beta=(v,\delta),\\
 d_\beta,&\alpha=(v,\delta),\ \beta=(w,\varepsilon),\ vw\in E(G),\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
If $D_0=\operatorname{diag}(d_\alpha)$, its symmetric form is
\[
 Q=D_0^{1/2}KD_0^{-1/2}.
\]
Thus $Q$ has diagonal entries $\delta$ and off-diagonal entries
$\sqrt{d_\alpha d_\beta}$ exactly when the corresponding base
vertices are adjacent. Both matrices have order at most $2m$.

For each class $\alpha$, let $p_\alpha\in\mathbb Q[z]$ be the monic
polynomial of least degree such that
\[
 p_\alpha(K)e_\alpha=0.
\]
It is computed by exact rational linear algebra on
$e_\alpha,Ke_\alpha,K^2e_\alpha,\ldots$.

\begin{lemma}\label{lem:general-fibre-support}
Every $p_\alpha$ is a squarefree polynomial in $\mathbb Z[z]$.
Its roots are precisely the eigenvalue support of $e_\alpha$ in $Q$.
Every pair of distinct vertices of $X$ that can admit PGST is either
\begin{enumerate}
\item a pair of matching partners in one fibre, or
\item the two unmatched vertices of a fibre with $s_v=2$.
\end{enumerate}
For such a pair $x,y$, define $c$ and a monic polynomial $q$ by
\[
\begin{array}{c|c|c}
\text{Pair}&c&q(z)\\ \hline
xy\in M,\ r_v=2&-1&p_{(v,1)}(z)\\
xy\in M,\ r_v\ge4&-1&\operatorname{lcm}(p_{(v,1)}(z),z-1)\\
s_v=2,\ x,y\text{ unmatched}&0&p_{(v,0)}(z).
\end{array}
\]
Then $e_x-e_y$ is a $c$-eigenvector, and the eigenvalue support of
$e_x+e_y$ consists exactly of the roots of $q$.
In particular, $x,y$ are strongly cospectral if and only if $q(c)\ne0$.
\end{lemma}

\begin{proof}
Let $T$ have the characteristic vectors of the nonempty classes
$\alpha\in\mathcal C$ as columns. We have
\[
\begin{tikzpicture}[baseline=-.5ex,inner sep=2pt]
\node (a) at (0,.53) {$\R^{\mathcal C}$};
\node (b) at (2,.53) {$\R^{V(X)}$};
\node (c) at (0,-.53) {$\R^{\mathcal C}$};
\node (d) at (2,-.53) {$\R^{V(X)}$};
\draw[->] (a)--node[above] {$T$} (b);
\draw[->] (c)--node[below] {$T$} (d);
\draw[->] (a)--node[left] {$K$} (c);
\draw[->] (b)--node[right] {$A(X)$} (d);
\end{tikzpicture}
\qquad
\begin{gathered}
 T^{\mathsf T}T=D_0,\qquad Q=D_0^{1/2}KD_0^{-1/2},\\
 f(A(X))\one_\alpha=T f(K)e_\alpha .
\end{gathered}
\]
Thus $e_\alpha$ for $K$ and $Q$, and $\one_\alpha$ for $A(X)$, have
the same cyclic minimal polynomial. It is squarefree by symmetry of
$Q$ and integral by Gauss's lemma.

We may interchange the ends of each matching edge and permute the
uncovered vertices in each fibre. Since every class has even order,
Lemma~\ref{lem:automorphism-periodicity} leaves only (1) and (2).

For either pair in the class $\alpha$ we have
\[
 A(X)(e_x-e_y)=c(e_x-e_y),\qquad
 e_x+e_y=\frac{2}{d_\alpha}\one_\alpha+u,\quad T^{\mathsf T}u=0 .
\]
Here $u=0$ if $d_\alpha=2$. Otherwise $xy\in M$ and $u\ne0$ is
constant on each matching edge and has sum zero in its fibre.
Hence $A(X)u=u$. The two orthogonal invariant summands give precisely
the roots of $q$. Strong cospectrality is equivalent to disjointness
of the supports of $e_x+e_y$ and $e_x-e_y$, that is, $q(c)\ne0$.
\end{proof}

\subsection{A test by rational matrices}
For the arithmetic criterion see \cite{CBGSW2023}, and for rational
relations among polynomial roots see \cite{Combot}. Here all roots
are real.

Given $M$, count the matched vertices in each fibre. By Lemma~\ref{lem:general-fibre-support} we label $xy$ by
\[
 \alpha(xy)=
 \begin{cases}
 (v,1)&\text{if }xy\in M\text{ above }v,\\
 (v,0)&\text{if }x,y\text{ are the two uncovered vertices above }v .
 \end{cases}
\]
Reject any other pair. The quotient alone does not record partners.
Keep the class sizes $d_\alpha$ and one copy of each requested label.
For each such label take the frequencies $\lambda-c$ over the roots
of $q$ in Lemma~\ref{lem:general-fibre-support}. We require
\[
 e^{it_j\omega_\ell}\longrightarrow(-1)^{a_\ell},
 \qquad a_\ell=1\quad(1\le\ell\le s),
\]
where $\omega$ is the concatenated list. The times are common to
all pairs. If the phases must also agree and both values of $c$
occur, append $(\omega_{s+1},a_{s+1})=(1,0)$ and increase $s$ by one.
Indeed the phases are $-1$ and $-\lim_j e^{-it_j}$ after passage
to a subsequence.

For a real algebraic number $\xi$ write
$\mathrm{av}(\xi)$ for the sum of its distinct conjugates divided by
their number. For an integer matrix $Y$ let $\Delta_j(Y)$ denote the
nonnegative gcd of its minors of order $j$, with $\Delta_0=1$ and
$\Delta_j=0$ above the rank.

\begin{theorem}\label{thm:general-fibre-finite-test}
Form the rational matrix
\[
 H=(\mathrm{av}(\omega_i\omega_j))_{i,j=1}^s,\qquad d=\operatorname{rank}H.
\]
Clear denominators in $d$ independent rows to obtain $C$. Append the
row $a^{\mathsf T}$ to obtain $C_a$. The prescribed pairs admit
simultaneous PGST if and only if
\begin{equation}\label{eq:general-fibre-smith-parity}
 \frac{\Delta_{d+1}(C_a)}
      {\Delta_d(C)}\in2\Z .
\end{equation}
The test takes deterministic polynomial time in the bit length of
$K$, the class sizes and the verified labels. It requires no splitting
field or basis of integral relations.
\end{theorem}

\begin{proof}
Let $F$ be a splitting field of the support polynomials. It is totally
real. For $z\in\Q^s$,
\[
 z^{\mathsf T}Hz=\frac{1}{[F:\Q]}\sum_{\sigma:F\hookrightarrow\R}
      \left(\sum_i z_i\sigma(\omega_i)\right)^2,
 \qquad
 Cz=0\ \Longleftrightarrow\ \sum_i z_i\omega_i=0 .
\]
Kronecker's theorem and Proposition~\ref{prop:twin-parity} therefore
require exactly $a^{\mathsf T}\ker_{\Z}C\subseteq2\Z$. A zero
frequency with target $-1$ fails this test automatically.

To see that \eqref{eq:general-fibre-smith-parity} tests the full
integer kernel, choose a unimodular $V$ with
\[
 CV=(C_0\ \ 0),\qquad a^{\mathsf T}V=(u\ \ v),\qquad \det C_0\ne0.
\]
The determinantal divisors are invariant under unimodular operations.
Expansion in the last row gives
\[
 \Delta_d(C)=|\det C_0|,\qquad
 \Delta_{d+1}(C_a)
   =|\det C_0|\gcd(v_1,\ldots,v_{s-d}).
\]
The gcd is zero for an empty row. Since the last columns of $V$
span $\ker_{\Z}C$ over $\Z$, this proves the assertion.

It remains to check the bit bound. The labels are obtained in
polynomial time from $M$ and the prescribed pairs. Each cyclic
polynomial is obtained from at most $2m+1$ Krylov vectors. The
determinant bound gives polynomial bit length. For two frequencies
take companion matrices $B_i,B_j$ of the corresponding polynomials
$q(z+c)$ and factor
\[
 P_{ij}(z)=\det(zI-B_i\otimes B_j)
\]
over $\Q$. For the additional frequency $1$ use $z-1$. Put
$J=(2m+1)^2$ and $R=2+\max_\alpha\sum_\beta |K_{\alpha\beta}|$.
Then $\deg P_{ij}\le J$ and its roots have modulus at most $R^2$.
By the discriminant of its squarefree part, distinct products are
separated by at least $(2R^2)^{-J(J-1)/2}$. Thus polynomially many
bits suffice to identify the factor containing $\omega_i\omega_j$,
even for repeated products. If this factor is $z^l+bz^{l-1}+\cdots$,
then $H_{ij}=-b/l$. Its coefficients are bounded by $(1+R^2)^J$,
and $J!$ clears all denominators. Rational factorization, real root
isolation and Smith reduction have polynomial bit complexity
\cite{LLL,Sagraloff,KB}. The determinantal divisors are products
of Smith invariants.

\end{proof}

\begin{corollary}\label{cor:general-fibre-trace-certificate}
Let $F$ be a splitting field as above. The test
\eqref{eq:general-fibre-smith-parity} holds if and only if there is
a $\beta\in F$ such that
$\operatorname{Tr}_{F/\Q}(\beta\omega_i)\in a_i+2\Z$ for all $i$.
\end{corollary}
\begin{proof}
Such a functional gives the parity condition. Conversely, if $v$
is even then $(u\ \ 0)V^{-1}$ is congruent to $a^{\mathsf T}$ modulo
two and annihilates all rational relations. It defines a rational
linear functional on the span of the frequencies. Extend to $F$ and
use the nondegenerate trace pairing.
\end{proof}

\begin{remark}\label{rem:arbitrary-test}
The same decision bound holds for any symmetric integer matrix.
For each pair compute the cyclic polynomials at $e_x+e_y$ and
$e_x-e_y$. They are coprime precisely for strongly cospectral pairs,
since their roots give the respective supports. A transfer limit
forces this property by projection at each eigenvalue. Choose one
supported root $\lambda_0$ for the pair and use the differences
$\lambda-\lambda_0$, with $a=0$ for equal signs and $a=1$ otherwise.
The limits determine transfer by taking a common subsequence on
which all reference phases converge. Difference polynomials are obtained
from $B_i\otimes I-I\otimes B_j$. Their degrees, and those of the
subsequent product polynomials, are still polynomial in the matrix
order. For equal phases compare also the reference roots of the pairs
with one fixed reference root, using the same sign rule.
\end{remark}

\subsection{Minimization}
Discard repeated unordered pairs. Distinct pairs meeting at a vertex
and pairs joining different fibres are excluded.
For $p_v$ prescribed disjoint pairs above $v$, let $b_v\in\{0,1\}$
count the pairs to be left uncovered. The admissible choices are
\[
 r_v\in\{0,2,\ldots,n\},\qquad
 b_v\le p_v,\quad b_v=1\ \Longrightarrow\ n-r_v=2,\qquad
 2(p_v-b_v)\le r_v .
\]
These conditions suffice. Reserve the uncovered pair, if any, add
the other prescribed edges and complete the matching above $v$.
The labels to be tested are
\[
 (v,1)\quad\text{if }p_v>b_v,\qquad
 (v,0)\quad\text{if }b_v=1 .
\]
Thus the minimum cost is
\[
 \min\left\{\frac12\sum_v r_v:
   (r_v,b_v)_v\text{ admissible and satisfying }
   \eqref{eq:general-fibre-smith-parity}\right\}.
\]
There are at most $(n+2)^m$ tests, polynomial in $mn$ for fixed $m$.
For arbitrary $m$ the counts $(r_v,b_v)_v$ give a certificate of
$O(m\log n)$ bits. They determine $K$, the class sizes and the labels
without listing the edges. The budget problem therefore belongs to NP.

\subsection{The cost of prescribed simultaneous transfer}
\label{sec:hardness}

\begin{theorem}\label{thm:cost-np}
Given a connected graph $G$, a set of disjoint pairs in the fibres of
$G^{(4)}$ and a budget $b$, it is NP-complete to decide whether at
most $b$ matching edges inside the fibres give simultaneous PGST.
This holds even if each prescribed fibre contains two prescribed pairs.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:general-fibre-finite-test} verifies a proposed
matching in polynomial time.
We reduce from restricted exact cover by triples~\cite[Theorem~A.1]{Gon1985}.
Let $E$ be a set of $3k$ elements and $\mathcal S$ a family of triples
in which each element occurs three times. Thus $|\mathcal S|=3k$.
We may assume $k\equiv3\pmod5$. Indeed, adjoining a disjoint copy
of $\mathbb F_3^2$ with its rows, columns and lines of slope one
increases $k$ by three and preserves the answer. At most four copies
suffice.

Choose $N=5k+1$. Form the base graph $G$ from an edge $Z=\{z,z'\}$, vertices $d_i,h_i$
for $1\le i\le N$, the elements of $E$, and two vertices $u_S,v_S$
for each $S\in\mathcal S$. For each $i$ join $h_i$ to $d_i$, both ends of $Z$ and all elements. Join $u_S$ to $v_S$ and to each member of $S$. Thus the edges apart from $zz'$ are
\[
\begin{tikzpicture}[baseline=-.5ex, every node/.style={inner sep=2pt}]
\node (d) at (0,0) {$d_i$};
\node (h) at (1.4,0) {$h_i$};
\node (e) at (4.0,0) {$e$};
\node (u) at (6.0,0) {$u_S$};
\node (v) at (7.4,0) {$v_S$};
\node (z) at (1.4,.84) {$z,z'$};
\draw (d)--(h)--node[below,font=\scriptsize] {all $e\in E$} (e)
 --node[below,font=\scriptsize] {$e\in S$} (u)--(v);
\draw (h)--(z);
\end{tikzpicture}
\]
The graph is connected and has order $2+2N+9k$.
Prescribe two disjoint pairs above each $d_i$ and each $h_i$ and set
$b=2N+2k$.

\smallskip
\noindent\emph{Necessity.}
By Lemma~\ref{lem:general-fibre-support} each prescribed fibre is
partial or full. A partial one contains a prescribed unmatched pair, so its phase
is $-1$. A full one has local modes $1,-1$, so its phase is $\pm i$.
The positive Perron vector forces a common phase. Since $4N>b$,
all prescribed fibres are partial. At most $k$ other fibres are full.

Mark $e$ if its fibre is full, and mark all of $S$ if the fibre of
$v_S$ is full. Suppose $e$ is unmarked. Give the fibres the sums
\[
 w_e=1,\qquad w_{d_i}=-1,\qquad w_{v_S}=-1\quad(e\in S),
 \qquad w_x=0\quad\text{elsewhere}.
\]
Then $A(G)w=0$. In each fibre distribute its nonzero sum equally
among the unmatched vertices and give all other vertices value zero.
The resulting vector is annihilated by both the blow-up adjacency
matrix and the matching matrix. It is constant and nonzero on the
unmatched pair above $d_i$, contradicting phase $-1$.
Thus all $3k$ elements are marked. If $a$ element fibres and $c$ fibres of the form $v_S$ are full,
\[
 3k\le a+3c\le 3(a+c)\le 3k .
\]
Equality forces $k$ full fibres above $v_S$ with disjoint triples, as required.

\smallskip
\noindent\emph{Sufficiency.}
Given an exact cover, add one prescribed edge in each prescribed fibre
and a perfect matching above $v_S$ for every chosen $S$. This costs
$2N+2k$. We compute the support of the sums of the prescribed pairs.
Use the subscripts $1,0$ for matched and unmatched classes above
$d_i,h_i$. Write $D_1,D_0,H_1,H_0$ for the unions of these classes over $i$.
For each fixed vector of coefficients $(a_i)$ with $\sum_i a_i=0$
and $(a_i)\ne0$, take the four corresponding linear combinations of
class indicators. Their span is invariant since contributions at $Z$
and $E$ cancel. The restriction is the quotient of $K_{4,4}$ with one
edge in each part, with characteristic polynomial
\[
 (x^2-5x+2)(x^2+3x-2).
\]
For the averages, write $U_+,U_-$ for the vertices $u_S$ of chosen
and unchosen triples, and similarly $V_+,V_-$ for $v_S$.
Each element has one chosen and two unchosen incidences. Hence, in
the order $D_1,D_0,H_1,H_0,Z,E,U_+,U_-,V_+,V_-$, the partition is
equitable with quotient
\[
 K=\left(\begin{smallmatrix}
 1&0&2&2&0&0&0&0&0&0\\
 0&0&2&2&0&0&0&0&0&0\\
 2&2&1&0&8&12k&0&0&0&0\\
 2&2&0&0&8&12k&0&0&0&0\\
 0&0&2N&2N&4&0&0&0&0&0\\
 0&0&2N&2N&0&0&4&8&0&0\\
 0&0&0&0&0&12&0&0&4&0\\
 0&0&0&0&0&12&0&0&0&4\\
 0&0&0&0&0&0&4&0&1&0\\
 0&0&0&0&0&0&0&4&0&0
 \end{smallmatrix}\right).
\]
Each prescribed pair sum is a class indicator for one index $i$.
Splitting its coefficient vector as $e_i=N^{-1}\one+(e_i-N^{-1}\one)$
shows that the preceding restrictions exhaust its support.

Modulo $5$ we have $k=3$, $N=1$, and
\[
 \det(xI-K)\equiv
 g=x^{10}-2x^9+2x^8+x^6-x^5-2x^4+x^3+2.
\]
The table gives $r_j=x^{5^j}-x$ and its
inverse modulo $g$ in ascending powers of $x$ over $\mathbb F_5$.
The rows follow by successive fifth powers and multiplication.
\[
\begin{array}{c|c|c}
 j&r_j&r_j^{-1}\\ \hline
 3&(2,2,4,2,4,2,0,0,0,2)&(2,4,3,3,4,2,3,1,0,1)\\
 4&(1,0,0,4,0,3,1,2,1,3)&(0,4,3,0,0,4,1,4,2,4)\\
 5&(3,3,0,2,2,2,3,1,2,3)&(0,0,4,0,1,0,4,2,3,0)
\end{array}
\]
Every irreducible polynomial of degree at most five divides one of
these three $x^{5^j}-x$. Hence $g$ is irreducible, and so is
$\det(xI-K)$ over $\Q$.

The normalized traces of the roots in the three factors are
$5/2,-3/2,7/10$. In any integral relation
$q+\sum_\lambda m_\lambda\lambda=0$ on these roots, taking the
normalized trace and multiplying by ten gives
$\sum_\lambda m_\lambda\equiv0\pmod2$.
Kronecker's theorem now gives $e^{it_j}\to1$ and
$e^{it_j\lambda}\to-1$ for every symmetric mode. The antisymmetric
modes $0,-1$ have limit $1$. Thus all prescribed pairs transfer with
phase $-1$.
\end{proof}

Theorems~\ref{thm:general-fibre-finite-test} and~\ref{thm:cost-np}
prove Theorem~\ref{main:complexity}.

\subsection{Equal partial matchings over a base with integral support}
\begin{proposition}\label{prop:uniform-integral}
Suppose $r_v=r$ for all $v$, where $0<r<n$, and put $s=n-r$.
Let $v$ be nonisolated with $\Sigma_v^A(G)\subseteq\Z$.
There is PGST above $v$ precisely when
\[
 0\notin\Sigma_v^A(G),\qquad 2\in\{r,s\}.
\]
The pairs are the classes of size two. All these pairs over all such
vertices have simultaneous proper PGST with phase $-1$.
\end{proposition}
\begin{proof}
With $u=(\sqrt r,\sqrt s)^{\mathsf T}$ the quotient splits over the
base eigenspaces into blocks
\[
 B_\lambda=\operatorname{diag}(1,0)+\lambda uu^{\mathsf T},\qquad
 \det(xI-B_\lambda)=x^2-(1+n\lambda)x+s\lambda .
\]
For $\lambda\ne0$ in the support, both coordinates see both roots.
The values at $0,1$ are $s\lambda,-r\lambda$. The quadratic is
therefore irreducible, with odd trace. In particular PST is impossible
by Lemma~\ref{lem:periodic-perron-integrality} applied to the component.

A local symmetric eigenvalue $1$ for a matched pair would imply
$e^{it_j}\to\gamma=\pm i$ and
$\gamma^{1+n\lambda}=\gamma^2$, a contradiction. This excludes
$r\ge4$ for matched pairs and also the case of a supported zero
eigenvalue for them. For an unmatched pair the block $B_0$ would
give a common eigenvalue $0$ on the two signs.

Conversely, take any relation $q+\sum_\theta a_\theta\theta=0$
with integral coefficients on the union of the indicated quadratic
roots. Twice its normalized trace gives
$2q+\sum_\theta a_\theta(1+n\lambda_\theta)=0$, where $\lambda_\theta$
is the base root for $\theta$. Hence $\sum_\theta a_\theta$ is even.
Kronecker's theorem gives phase $1$ at frequency $1$ and phase $-1$
at every quadratic root. This proves the assertion.
\end{proof}
\subsection{Arbitrary complete multipartite graphs}\label{sec:multipartite}

Put $X=K_{N_1,\ldots,N_k}+M$, where $k\ge2$, $N_j\ge1$ and $M$
is a matching in the complement. We may join any two vertices of the
same part. For $k=1$ only matching partners transfer, all at $\pi/2$,
and either minimum cost for disjoint pairs is their number.

Write $(r,s)$ for the numbers of covered and uncovered vertices in
a part, $N=r+s$. Thus $r$ is even. Group the partial parts by $(r,s)$.
For a pure part put $L=N-\delta$, where $\delta=0$ for an empty part
and $\delta=1$ for a full part. Group pure parts by $L$ as follows.
\[
\begin{tikzpicture}[baseline=-.6ex,inner sep=2pt]
\node(a) at (0,.33) {empty part of order $L$};
\node(b) at (0,-.33) {full part of order $L+1$};
\node(c) at (4.7,0) {one pole $-L$};
\draw[->] (a.east)--(c.west);
\draw[->] (b.east)--(c.west);
\end{tikzpicture}
\]
Index the groups by $i$, and let $m_i$ be the number of parts in
group $i$. In a pure group write $W$ for the sum of their orders.
In particular $W$ at $L=1$ counts all universal vertices. Define
\[
\begin{array}{c|cc}
 i&f_i(x)&b_i(x)\\ \hline
 L&x+L&W\\
 (r,s)&x^2+(N-1)x-s&m_i(Nx-s)
\end{array}
\qquad
 h=\prod_i f_i-\sum_i b_i\prod_{j\ne i}f_j .
\]
Let $\Omega,F_i$ be the root sets of $h,f_i$, respectively. Put
$P_i=F_i$ for $m_i>1$ and $P_i=\varnothing$ otherwise.

We use $U$ for the two uncovered vertices of a part, $M$ for matching
partners and $C$ for a cross pair. The signs in the table give
the supports of $e_x+e_y$ and $e_x-e_y$.
\begin{equation}\label{eq:mp-signs}
\begin{array}{c|l|c|c}
 &\text{position of }x,y&S_+&S_-\\ \hline
 U&\text{uncovered},\ s=2&\Omega\cup P_i&\{0\}\\
 M&\text{partners},\ r=2&\Omega\cup P_i&\{-1\}\\
 M&\text{partners},\ r\ge4&\Omega\cup P_i\cup\{1\}&\{-1\}\\
 C&\text{two singleton parts}&\Omega&\{-1\}\\
 C&\text{uncovered in two parts }(N-1,1),\ N\ge3&\Omega&F_i
\end{array}
\end{equation}
In each row $C$ the two indicated parts must form the entire group.
A pair of universal vertices, in either row $M$ or $C$, requires
exactly two universal vertices.

\begin{proposition}\label{prop:mp-support}
Every PGST pair occurs in \eqref{eq:mp-signs}. The signed supports
there are exact. The polynomial $h$ has simple roots, is coprime to
every $f_i$, and has exactly one root in $(0,1)$ per partial group.
\end{proposition}

\begin{proof}
Swaps of partners and permutations of uncovered vertices give the
first three possibilities within a part. Applied in both directions,
the same argument leaves only a unique uncovered vertex in each of
two parts for a cross pair. Equality of degrees gives equal orders.
A third interchangeable part is excluded by
Lemma~\ref{lem:automorphism-periodicity}. Universal vertices can
be permuted arbitrarily.

On normalized class indicators delete absent coordinates and put
\[
 u=(\sqrt r,\sqrt s)^t,\qquad D=\operatorname{diag}(1,0)-uu^t.
\]
The quotient is the direct sum of the $D$'s plus the outer product
of the concatenated $u$'s. On a pure group $D=-L$ for every part,
so take the direction $(\sqrt{N_j})_{j\in i}/\sqrt W$ and its
orthogonal complement. For a partial group take normalized sums and
differences of its parts. Thus
\[
 Q\simeq H\oplus\bigoplus_i D_i^{\oplus(m_i-1)},\qquad
 H=\bigoplus_iD_i+ww^t,\qquad
 (D_i,w_i)=
 \begin{cases}
 (-L,\sqrt W)&\text{pure},\\
 (D,\sqrt{m_i}u)&\text{partial}.
 \end{cases}
\]
The determinant lemma gives
$\det(xI-H)/\prod_i f_i=1-\sum_i b_i/f_i$.
Each partial $f_i$ has a root in $(0,1)$ and is irreducible.
Distinct groups have coprime $f_i$'s. The residues in $\sum_i b_i/f_i$
are positive since each $w_i$ is cyclic for $D_i$. Thus the zeros of
$h$ interlace the poles strictly, with one zero above the last pole.
At $0$ each part contributes at least one to the sum, and at $1$
at least $1/2$, with equality only for a singleton. At $-1$ there
is a pole or every contribution exceeds one. This proves the root
count and excludes $0,-1$ and, except for $K_2$, $1$.

For $\lambda\in\Omega$ an eigenvector has blocks
$(\lambda I-D_i)^{-1}w_i$. In a partial group the block is
\[
 \frac{\sqrt{m_i}}{f_i(\lambda)}
       (\lambda\sqrt r,(\lambda-1)\sqrt s)^t .
\]
All coordinates are nonzero. An individual part sees the difference
space precisely when $m_i>1$. Both coordinates see both roots of a
partial $f_i$ since the off-diagonal entry of $D_i$ is nonzero.
For $U,M$ the remaining modes follow from the sum and difference
of the two coordinate vectors as in Lemma~\ref{lem:general-fibre-support}.
For $C$ the sum lies in the common block and the difference in the
single copy of $D_i$. In particular, the two roots of $f_i$ in the
last row have negative sign even though both endpoints are uncovered.
This gives the table.
\end{proof}

For a nonempty family take the unions $S_+,S_-$ in
\eqref{eq:mp-signs}. Reject intersecting distinct pairs, missing rows
and $S_+\cap S_-\ne\varnothing$. For example, a cross pair excludes
every within-part prescription in its two parts. Set
\[
 S=S_+\cup S_-,\qquad \epsilon_\lambda=[\lambda\in S_-],\qquad
 G_{\lambda\mu}=1+\mathrm{av}(\lambda\mu)\quad(\lambda,\mu\in S).
\]
For $B\subseteq S$ write $D(B)=\det G[B,B]$. Extend $\nu_2$ to
rationals by subtraction, with $\nu_2(0)=\infty$.

\begin{theorem}\label{thm:mp-general}
For arbitrary part orders and any number of partial groups the
following rules classify all simultaneous transfers.
\begin{enumerate}
\item Choose $B$ of size $\operatorname{rank}G$ with
$\nu_2(D(B))$ minimal. Put
\[
 B_\lambda=\{b\in B:\nu_2(D((B\setminus\{b\})\cup\{\lambda\}))
                    =\nu_2(D(B))\}\qquad(\lambda\in S\setminus B).
\]
There is simultaneous PGST if and only if
\begin{equation}\label{eq:mp-binary}
 \epsilon_\lambda=\sum_{b\in B_\lambda}\epsilon_b
       \quad\text{in }\mathbb F_2\qquad(\lambda\in S\setminus B).
\end{equation}
Equivalently, colour the roots in $S_-$ black. Every set
$\{\lambda\}\cup B_\lambda$ must contain an even number of black roots.
\item A partial part excludes PST throughout $X$. For two empty
parts use Theorems~\ref{thm:cross-part-pgst-all-sizes}
and~\ref{thm:general-pure-parts-same-part}. In all other pure cases,
simultaneous PST occurs if and only if
\begin{equation}\label{eq:mp-exact}
 S_-=\{c\},\qquad \Omega\subset\Z,\qquad
 \nu_2(\lambda-c)\ \text{is constant on }S_+ .
\end{equation}
The minimum time is $\pi/\gcd_{\lambda\in S_+}|\lambda-c|$.
\end{enumerate}
\end{theorem}

\begin{proof}
All pairs see the Perron root with positive sign, and hence have
the same transfer phase. A root required with both signs would
have two opposite limiting phases. For $w_\lambda=(1,\lambda)$ Kronecker's
theorem, with any one positive-sign root as reference, gives the condition
\[
 \sum_{\lambda\in S}a_\lambda w_\lambda=0,\quad a_\lambda\in\Z
 \quad\Longrightarrow\quad
 \sum_{\lambda\in S}a_\lambda\epsilon_\lambda\in2\Z .
\]
The $w_\lambda$ have Gram matrix $G$ for the sum of the usual product
on $\Q$ and the normalized trace product on a totally real splitting
field. Thus the vectors indexed by $B$ form a rational basis.
Write $w_\lambda=\sum_{b\in B}q_b w_b$. Replacing one vector gives
\[
 D((B\setminus\{b\})\cup\{\lambda\})=q_b^2D(B).
\]
Minimality implies $q_b\in\Z_{(2)}$, the rationals with odd
denominator, and $q_b\bmod2=[b\in B_\lambda]$. Clearing odd
denominators gives necessity. Conversely, substitute these
expansions into any relation and reduce its basis coefficients
modulo two. Equation~\eqref{eq:mp-binary} gives sufficiency.

For PST suppose first that a cross pair has order $N\ge3$ in each
part. The two negative-sign roots have irrational difference
$\sqrt{(N-1)^2+4}$. Their mean is $(1-N)/2$, while the mean of
$\Omega$ is $\tr H/\deg h\ge0$. At a perfect time all differences
lie in $(\pi/t)\Z$. The difference of the two means is nonzero
rational, forcing $t/\pi\in\Q$, a contradiction. Every other
pair has an integral eigenvalue $c=0$ or $-1$ in its support.
Except for two empty parts the graph contains a triangle.
Lemma~\ref{lem:periodic-perron-integrality} gives $\Omega\subset\Z$,
excluding every partial group. If $0,-1\in S_-$,
their phases agree, so $t\in2\pi\Z$, making all integral phases equal. For a single $c$
the equations $t(\lambda-c)\in\pi(2\Z+1)$ give precisely
\eqref{eq:mp-exact} and the minimum time, by dividing by the gcd.
\end{proof}

The test is polynomial in the bit length of the grouped data and
the requested rows. Compute $G$ by the product polynomials in
Theorem~\ref{thm:general-fibre-finite-test}. Starting with any basis,
make single exchanges decreasing $\nu_2(D(B))$ until none is possible.
Then every vector has coordinates in $\Z_{(2)}$, so every other basis
has change-of-basis determinant in $\Z_{(2)}$. Thus the minimum has
been reached. The determinants have polynomial bit length, bounding
the number of strict decreases. This uses neither a splitting field
construction nor a basis of integer relations.

\subsection{Consequences of the sign table}

The same rule describes the forbidden configurations for a fixed
matching, independently of the prescription. Take all roots occurring
in the table. For each minimal dependent set $J$ of the vectors
$w_\lambda$, mark
\[
 J_0=\mathop{\rm arg\,min}_{\lambda\in J}
       \nu_2(D(J\setminus\{\lambda\})).
\]
In addition to sign conflicts, exclude precisely the families with
$J\subseteq S$ and $|J_0\cap S_-|$ odd for some $J$.
Indeed, in the primitive integral relation on $J$ the odd coefficients
are exactly those on $J_0$, by the determinant replacement formula.
Conversely, if \eqref{eq:mp-binary} fails, take $\lambda$ and those
$b\in B$ with $q_b\ne0$. This is a minimal dependent set, with
$J_0=\{\lambda\}\cup B_\lambda$. Thus no enumeration of these
sets is needed for a given family.

A single admissible cross pair has PGST whenever $h$ is irreducible. Indeed,
the two signed blocks are irreducible with different means, so taking
normalized traces in a relation of coefficient sum zero gives sum
zero on each block.
For several pairs the following reductions are useful.

\begin{corollary}\label{cor:mp-reductions}
Suppose that the rows of \eqref{eq:mp-signs} are admissible.
\begin{enumerate}
\item If both $U$ and $M$ occur, all transfer phases must tend to
$-1$ and $e^{it_j}\to1$. Thus a row $M$ with $r\ge4$ is impossible.
If every irreducible factor of $h$ has root mean of $2$-adic
valuation $-1$, then all within-part classes of size two from
partial parts of even order transfer simultaneously with phase $-1$.
\item Suppose that a requested row $M$ has $r\ge4$. Set
$d=\deg h$, $T=\tr H$. Then PGST requires
\[
 4\mid d-T,\qquad
 \begin{cases}
 L\equiv3\pmod4&\text{for each pure pole in }S_+,\\
 N\equiv3\pmod4&\text{for each partial }F_i
                       \text{ in }S_+\text{ or }S_- .
 \end{cases}
\]
Here the pure poles are the local roots $-L$.
If $S_-=\{-1\}$, $S_+=\Omega\cup\{1\}\cup\{-L:L\in J\}$
and the roots of $h$ are linearly independent over $\Q$, then
$4\mid d-T$ and $L\equiv3\pmod4$ for $L\in J$ suffice.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $z=\lim e^{it_j}$ after passage to a subsequence. The rows
$U,M$ give $\gamma=-1,-z^{-1}$, respectively. For the assertion
on even orders, each extra partial quadratic has mean $(1-N)/2$.
In an integral relation on $1$ and the positive-sign roots take
twice the normalized trace and reduce in $\Z_{(2)}$ modulo two.
The sum of the root coefficients is even. Thus Kronecker's theorem
gives $z=1$ and phase $-1$ on all these roots.

For $r\ge4$ we have $\gamma=z=-z^{-1}=\pm i$.
Taking products over $\Omega$, over each pure pole and over each
local quadratic gives $z^T=z^d$, $z^{-L}=z$ and $z^{1-N}=z^2$,
respectively. For sufficiency, independence and $\sum_\Omega\lambda=T$
imply $T\ne0$. If $q+\sum a_\lambda\lambda=0$, then $Ta_\lambda=-q$
for each $\lambda$, so all such relations are integral multiples of
the trace relation. Take $z=i$ and apply Kronecker's theorem.
\end{proof}

\begin{example}\label{ex:mp-conflict}
The traces alone need not decide simultaneous PGST. Add one edge
in each part of $K_{19,19,3,3}$. Prescribe one added edge in a
$19$-part and the cross pair in the $3$-parts. Here
\[
\begin{aligned}
 h&=x^4-24x^3-130x^2+192x-51,\\
 F_{(2,17)}&=\{-9\pm7\sqrt2\},\qquad
 F_{(2,1)}=\{-1\pm\sqrt2\}.
\end{aligned}
\]
Each pair has PGST. We give the details since the two local
quadratics have the same field. Modulo five,
$x^{25}-x\equiv(x+1)(2x^2-1)\pmod h$ is coprime to $h$,
so $h$ is irreducible. Its roots are independent over $\Q$.
Indeed, send a coefficient of largest absolute value $A>0$ in
a putative relation to the Perron root and change sign if necessary.
The sum is at least $A(24-2\beta_1-2\beta_2)>0$, where
$\beta_1,\beta_2\in(0,1)$.

The polynomial stays irreducible over $\Q(\sqrt2)$. Otherwise the
roots of $h(x+6)$ split into two conjugate pairs with sums $a,-a$
and $a^2\in\Q$. Comparing coefficients in
$(x^2-ax+b)(x^2+ax+c)$ gives
\[
 y(y-346)^2+4\cdot7467y-3096^2=0,\qquad y=a^2.
\]
This monic cubic has no root modulo eleven.
Subtracting conjugate relations over $\Q(\sqrt2)$ now shows that in
a rational relation on $1,\sqrt2$ and $\Omega$ the coefficients on
$\Omega$ are equal. The coefficient of $\sqrt2$ is then zero,
and the trace $24$ is the sum of four roots. Hence we can take
$z=1$, phase $-1$ on $\Omega$, and either sign at $\sqrt2$.
The sign $-1$ gives the edge, and $+1$ gives the cross pair.

Together the two pairs would have phase $-z^{-1}$. The negative
cross modes force $e^{it_j\sqrt2}\to1$. The positive local modes
then give $z^8=-1$, whereas the roots of $h$ give $z^{28}=1$,
a contradiction. The products on each block alone would allow
$z=1$ and $\gamma=-1$.
\end{example}

\subsection{Minimum costs for arbitrary part orders}\label{sec:mp-cost}

Use the costs of Section~\ref{sec:matching-cost} with the given
multipartite graph in place of $K_{a,b}$. We consider a nonempty
set of disjoint prescribed pairs. A \emph{profile} records the
number $m_{N,r}$ of parts of order $N$ with $r$ covered vertices,
where $0\le r\le N$ is even. Its cost is
\[
 c(m)=\frac12\sum_{N,r}r\,m_{N,r}.
\]
We first give an exact formula for PST requiring at most two profiles,
independently of the number of orders.

\begin{theorem}\label{thm:mp-pst-cost}
If the empty matching works, then $\mu_{\rm PST}=0$. Otherwise
use the following two rows. All parts not declared full are empty.
\[
\begin{array}{c|l|l}
 c&\text{prescribed pairs}&\text{parts made full}\\ \hline
 -1&\text{within even parts or between singleton parts}
       &\text{all even parts}\\
 0&\text{within parts of order two}
       &\text{all parts of order }L+1
\end{array}
\]
Use the first row only for even $v=\sum_jN_j$ and the second only for odd $v$.
The second row requires that all odd parts have the same order
$L\ge5$ and that their number be odd. In the first row include all
within-part prescriptions in the matching. Retain a row only if it
passes \eqref{eq:mp-signs} and \eqref{eq:mp-exact}.
The least retained cost is $\mu_{\rm PST}$, with minimum of the empty
set equal to $\infty$.
\end{theorem}

\begin{proof}
A nonempty successful matching is pure by Theorem~\ref{thm:mp-general}.
Let $p,q$ count the distinct even and odd pole parameters $L$,
respectively, and let $v=\sum_jN_j$. An even $L$ comes only from
empty parts, so its $W$ is even. Over $\mathbb F_2$ we have
\[
 h(x)\equiv
 \begin{cases}
 x^p(x+1)^{q-1}(x+1+v)&q>0,\\
 x^p&q=0 .
 \end{cases}
\]
For $c=-1$ a large matched class contributes $1$ to $S_+$,
forcing all roots of $h$ to be odd. Otherwise a prescribed
universal pair gives $W=2$ at $L=1$, whence $h(-1)$ is even.
At least one integral root is odd, and \eqref{eq:mp-exact} makes
all of them odd. Thus $p=0$, and the displayed congruence forces $v$ even.
This gives the first row.

For $c=0$ a prescribed empty part of order two gives $p\ge1$.
All roots must be even. A full part supplies an odd pole parameter,
so $q=1$ and $v$ is odd. Every odd part is empty, of the same order
$L$, and every full part has order $L+1$. Consecutive pole parameters
are impossible since a root lies strictly between consecutive poles.
Thus no part of order $L+1$ may be empty, and the pole parameter
$2$ excludes $L=1,3$. This gives the second row. Conversely the
required edges extend to the indicated matchings and the two tests
give a common perfect time.
\end{proof}

Thus the only costs to consider, besides zero, are
\[
 \frac12\sum_{2\mid N_j}N_j \quad(v\text{ even}),\qquad
 \frac{L+1}{2}\#\{j:N_j=L+1\} \quad(v\text{ odd}).
\]
If neither the empty matching nor the required row works, the cost is infinite.

For a pure profile with $L_1<\cdots<L_d$, integrality may also be
checked directly. With $W_i$ the corresponding weights we have
\[
 h(x)=(x-\rho)\prod_{j<d}(x+t_j)
 \quad\Longleftrightarrow\quad
 W_i=(\rho+L_i)\frac{\prod_{j<d}(t_j-L_i)}
                         {\prod_{\ell\ne i}(L_\ell-L_i)}
 \quad(1\le i\le d).
\]
Indeed, evaluate at $-L_i$ and use monicity. By interlacing there is precisely one
$t_j\in(L_j,L_{j+1})$ and $\rho>0$. Integer bisection in these
intervals and in $[0,v]$ tests integrality by the sign of
$1-\sum_i W_i/(x+L_i)$, avoiding the poles.

\begin{example}\label{ex:mp-pst}
For $K_{1,1,8}$ prescribe the two singleton vertices. The empty
matching gives $h=x^2-x-16$. Filling the $8$-part gives
$h=(x+3)(x-5)$ and minimum cost four. The four matching edges
can join the pair at $\pi/2$.

The second row is needed. Take sixteen parts of order two and one
part of each of orders $17,18$. Prescribe a pair in a $2$-part.
Filling all even parts gives too many universal vertices. Leaving
all parts empty gives consecutive parameters $17,18$. Filling
only the $18$-part gives
\[
 (L_i,W_i)=(2,32),(17,35),\qquad
 h=(x+10)(x-58),\qquad S_+=\{-10,58,-2\}.
\]
The minimum cost is nine and the first perfect time is $\pi/2$.
\end{example}

For PGST first reserve the parts of each prescribed cross pair.
They must have the same odd order $N$ and both have $r=N-1$.
No other prescription may meet either part. No two cross pairs may
use the same order. Failure of any condition gives infinite cost.
The two reserved parts must form a group by themselves in the
\emph{whole} profile, including when $N=1$.

For each $N$ let $p_{N,1}\ge\cdots\ge p_{N,k_N}$ be the numbers
of prescribed pairs in the remaining parts of order $N$, including
zeros. Distribute these $k_N$ parts among even values of $r$.
Keep the reserved parts in $h$ and in the cost. For each remaining
type $(N,r)$ of positive multiplicity mark any subset of the
available rows $M,U$ of \eqref{eq:mp-signs}, possibly neither.
Use a single choice for all remaining parts of this type. Let
$a_{N,r},b_{N,r}$ indicate the marks $M,U$, respectively. The
capacity of each such part is
\begin{equation}\label{eq:mp-capacity}
 c_{N,r}=\tfrac r2 a_{N,r}+b_{N,r},\qquad
 a_{N,r}\le[r\ge2],\qquad b_{N,r}\le[N-r=2].
\end{equation}
List these capacities with their multiplicities in nonincreasing
order $c_{N,1}^{\downarrow},\ldots,c_{N,k_N}^{\downarrow}$.
Call the marking admissible if all reserved rows $C$ and all marked
rows together pass \eqref{eq:mp-signs} and
\eqref{eq:mp-binary}, with disjoint signs. Use the empty test
only for an empty prescription.

\begin{theorem}\label{thm:mp-pgst-cost}
For any prescribed family as above the minimum simultaneous cost is
\begin{equation}\label{eq:mp-cost}
 \boxed{\displaystyle
 \mu(\mathcal P)=\min\left\{\frac12\sum_{N,r}r\,m_{N,r}:
 \begin{array}{l}
 \text{the profile has an admissible marking},\\
 p_{N,j}\le c_{N,j}^{\downarrow}\quad\text{for all }N,j
 \end{array}\right\}.}
\end{equation}
Here the inequalities refer to the same marking, and $m_{N,r}$
includes reserved parts. An optimal
matching can be constructed from any minimizing choice.
For $v$ vertices the computation takes $\exp(O(v^{2/3}))$ bit
operations, and polynomial time in $v$ if the number of parts or
the largest part order is bounded.
\end{theorem}

\begin{proof}
In any realization the cross rows force precisely the reservations
above. Mark a row of a remaining type if it is used by at least
one prescribed pair of that type. Equal types have the same signed
supports, hence using the union of these marks for every copy
does not add a phase condition. The capacity is an upper bound
for the demand in each part. Sorting preserves these inequalities.

Conversely pair the $j$th demand with the $j$th capacity at order
$N$. Assign up to $a_{N,r}r/2$ prescribed pairs to matching edges.
If a pair remains, it is unique and $b_{N,r}=1$. Leave it uncovered.
Complete the matching to $r/2$ edges on that part. In the reserved
parts leave the indicated endpoints uncovered and match the rest.
The resulting supports are contained in the tested signed unions.
Theorem~\ref{thm:mp-general} gives the common sequence, proving
\eqref{eq:mp-cost}.

There are at most $C N$ choices of covered count and marks at order
$N$, for an absolute $C$. The reserved parts are fixed. Allowing
independent multiplicities for the marked types only increases
the count. Their generating function is bounded coefficientwise
by $\prod_{N\ge1}(1-x^N)^{-CN}$. At $x=e^{-t}$, $t>0$,
the logarithm of the number of choices
is at most
\[
 tv+C\sum_{j\ge1}\frac1j\sum_{N\ge1}Ne^{-tjN}
 \le tv+\frac{C}{t^2}\sum_{j\ge1}j^{-3},
\]
since $e^{-u}/(1-e^{-u})^2\le u^{-2}$. Take $t=v^{-1/3}$.
Enumerating the multiplicities order by order, with the prescribed
totals, has polynomial overhead per choice. Each choice has a
polynomial test. For bounded orders there are boundedly many
types and for bounded $k$ at most $(4(v+1))^k$ assignments.
\end{proof}

Proposition~\ref{prop:mp-slack} below refines this time bound.
Theorem~\ref{thm:mp-complexity} treats the general budget problem.

\begin{example}\label{ex:mp-cross-cost}
In $K_{3,3,4}$ prescribe one cross pair between the $3$-parts
and two disjoint pairs in the $4$-part. Add the three solid edges
in the diagram. The solid edge in the $4$-part and the two dotted pairs are the prescriptions.
The complete joins are suppressed.
\[
\begin{tikzpicture}[baseline=-.7ex,scale=.89]
\foreach \x/\n in {0/3,3.8/3,8/4}{
 \draw[rounded corners=6pt,gray] (\x-1.35,-.51) rectangle (\x+1.35,.51);
 \node at (\x,-.85) {$\n$};
}
\foreach \x in {-1,-.18,1,2.8,3.98,4.8,7,7.7,8.3,9}
 \fill (\x,0) circle (2.25pt);
\draw[very thick] (-1,0)--(-.18,0) (3.98,0)--(4.8,0) (7,0)--(7.7,0);
\draw[very thick,densely dotted] (1,0)--(2.8,0) (8.3,0)--(9,0);
\end{tikzpicture}
\]
We have $h=x^4-5x^3-19x^2+19x-4$ and $f=x^2+2x-1$
for the repeated partial group. Modulo five,
$x^{25}-x\equiv 2x^2(1-x)\pmod h$, coprime to $h$.
Thus $h$ is irreducible. In an integral relation on $1$ and the
roots of $h,f$, let $q$ be the coefficient of $1$ and $A,B$
the respective root coefficient sums. Normalized trace gives
\[
 4q+5A-4B=0,\qquad 4\mid A.
\]
We may therefore take phase $-1$ on $\Omega$ and $1$ on the roots
of $f$ and on the frequency $1$. All three pairs transfer together.
The cross pair forces two edges and the $4$-part needs at least one.
Thus $\mu=3$ and $\mu_{\rm PST}=\infty$.
\end{example}

\subsection{The balanced case}

We recover an explicit table when the parts have equal even order
$N\ge4$ and the partial parts have one type. In this case each group
consists of identical parts. Write $N_i=N$, $d=\deg h$ and $T=\tr H$.
For a row $M$ with $r_i\ge4$, Corollary~\ref{cor:mp-reductions} gives
\begin{equation}\label{eq:mp-trace}
 4\mid d-T=\#\{i:s_i>0\}-\sum_i(m_i-1)N_i,\qquad
 m_i>1\ \Longrightarrow\ (r_i=N_i\text{ and }4\mid N_i).
\end{equation}

\begin{theorem}\label{thm:mp-balanced}
Suppose every part has the same even order $N\ge4$. If all parts are full, the matching
partners have PST for $4\mid N$ and there is no PGST otherwise. If
all parts are pure but some are empty, there is no PGST.

Suppose now that all partial parts have the same counts $(r,s)$.
Let $b>0$ be their number, and let $e,f$ indicate the presence of
empty and full parts, respectively.
\begin{enumerate}
\item A class of size two has PGST exactly when $e=f$ or $b=1$.
If $e=f$, all such pairs transfer simultaneously with phase $-1$.
If $e\ne f$, a matched and an unmatched pair cannot transfer together.
\item Matching partners in a class of size at least four have PGST
exactly when
\[
 e=1,\qquad N\equiv2\pmod4,\qquad k-f\text{ is odd},\qquad m_i=1
\]
for their type $i$. The pairs in (2) transfer simultaneously.
A pair in (1) can join them exactly when it is matched and $b=1$.
\end{enumerate}
Every transfer in the presence of a partial part is proper.
\end{theorem}

\begin{proof}
For full parts apply Theorem~\ref{main:matching} to $K_k$.
A mixture of pure types fails \eqref{eq:mp-trace}, and an empty part
has no candidate pair.

Let $b>0$. We have
\[
 d=2+e+f,\qquad T=1+f+(k-1-e-f)N.
\]
The $d-2$ negative roots of $h$ lie strictly between $-N$ and $1-N$
by interlacing. The other roots are $\beta\in(0,1)$ and the Perron
root $\rho\in((k-1)N,(k-1)N+1)$, by the row sums and connectedness.
In particular $h$ has no rational root.

We claim that $h$ is irreducible. Only $d=4$ needs proof. In a
factorization into two integral quadratics the two negative roots
cannot occur together, since adding $N$ to each would give a product
in $(0,1)$ which is an integer. Thus $\beta$ is paired with a negative
root $\alpha$, and $\alpha+\beta=1-N$. Put $y=x(x+N-1)$. The secular
equation is
\[
 k-1=x(x-1)\sum_i\frac{m_i}{y-s_i}.
\]
The two roots have the same $y$, hence the same $x(x-1)$ and therefore
the same $Nx=y-x(x-1)$, a contradiction.

Write $g=x^2+(N-1)x-s$. For a class of size two the symmetric support
polynomial is $h$ if $b=1$, and $hg$ otherwise. For $b=1$ use
Corollary~\ref{cor:irreducible-positive-support}, since $T>0$.
If $d=3$ and $b>1$, the two sums of shifted roots are $T-3c$ and
$1-N-2c$. Cross multiplication gives a relation of coefficient sum
$3(1-N-2c)-2(T-3c)$, which is odd. Also, simultaneous transfer of
both kinds would force $e^{it_j}\to1$ and all three quotient phases
to tend to $-1$, contrary to their product.

For $d=2,4$ we show that in every integral relation
\[
 q+\sum_{h(\lambda)=0}a_\lambda\lambda+
       \sum_{g(\mu)=0}b_\mu\mu=0
\]
the sum of the root coefficients is even. Put $A=\sum a_\lambda$,
$B=\sum b_\mu$. Taking normalized traces gives
\[
 2q+(2T/d)A+(1-N)B=0.
\]
This suffices for $d=2$, since $T$ is odd. For $d=4$ the roots of
$h$ are linearly independent over $\Q$. Indeed, given a nonzero relation, send a root whose coefficient has
largest modulus $M$ to $\rho$ by a Galois automorphism. Change sign
so that the coefficient of $\rho$ is $M$. The left side is at least $M(T-2\beta)>0$.
Hence the $a_\lambda$ are constant on orbits of the subgroup fixing
both roots of $g$, by subtracting the conjugate relations. This normal
subgroup has index at most two in the Galois group of $hg$, so its
orbits on the four roots have size two or four. Thus $A$ is even,
and so is $B$ since $T$ is even. Kronecker's theorem now gives
$e^{it_j}\to1$ and all root phases tending to $-1$.

Finally, \eqref{eq:mp-trace} gives precisely the necessary conditions
in (2). Under these conditions $T\ge2$ and the independence argument
above applies also for $d=3$. All integral relations on $1$ and the
roots of $h$ are therefore multiples of $\sum\lambda-T=0$.
Since $4\mid d-T$, Kronecker's theorem gives the common limit $i$ on
these frequencies. The phase at $-1$ tends to $-i$, as required.
An unmatched pair requires phase $-1$. A matched pair in a class
of order two has symmetric support $h$ if $b=1$, so it can join this
sequence. If $b>1$, the two additional roots of $g$ would require
$\gamma^{1-N}=\gamma^2$, impossible for $\gamma=\pm i$ and even $N$.
\end{proof}

\begin{corollary}\label{cor:mp-four-cost}
In $K_{4,\ldots,4}$ with $k\ge2$ parts, prescribe $p>0$ disjoint
within-part pairs meeting $a$ parts. The minimum simultaneous costs are
\[
 \mu_{\rm PST}=2k,\qquad
 \mu_{\rm PGST}=
 \begin{cases}1&p=1,\\ \min\{k,a+2\}&p\ge2.\end{cases}
\]
Any cross-part prescription has infinite cost.
\end{corollary}

\begin{proof}
The only partial type is $(2,2)$. Full coverage costs $2k$ and is
necessary for PST. A single prescribed edge suffices for $p=1$.
For $p\ge2$, Theorem~\ref{thm:mp-balanced} leaves, apart from full
coverage, either all parts partial or all three types present. The
former costs $k$. In the latter case all prescribed parts are partial
and at least one further part is full, giving the bound $a+2$.
If $a+2\le k$, use precisely these parts and leave the others empty.
In each prescribed part take one prescribed pair as the matching
edge. A second pair is then the unmatched class.
\end{proof}

\subsection{Additional pairs in the remaining parts}\label{sec:mp-slack}

After the reservations preceding Theorem~\ref{thm:mp-pgst-cost}, put
\[
 \ell=\sum_{N\ge5}\sum_{j=1}^{k_N}
             \bigl(\lfloor N/2\rfloor-p_{N,j}\bigr).
\]
The orders at most four are omitted. For example, at order four
one matching edge may serve two pairs.

\begin{proposition}\label{prop:mp-slack}
The minimum cost and, when finite, an optimal matching can be found in
\[
 v^{O(1)}\exp\!\left(O\!\left(\min\{\ell,(v\ell)^{1/3}\}\right)\right)
\]
bit operations. In particular, $\ell=O(\log v)$ suffices for polynomial
time, with no bound on the orders or the number of parts.
\end{proposition}
\begin{proof}
Write $q=r/2$ and let $p$ be the demand in a remaining part.
A row $M$ with $q\ge2$ forces the common phase to be $\pm i$,
whereas a row $U$ forces it to be $-1$. Thus
\[
 N\ge5\quad\Longrightarrow\quad p\le q.
\]
Indeed, $p>q$ requires $s=2$, $p=q+1=N/2$ and both rows, with
$q\ge2$.

First choose each $q$ between $p$ and $\lfloor N/2\rfloor$ for
$N\ge5$. There are at most $2^\ell$ choices since $1+j\le2^j$.
If some prescribed pair uses $M$ with $q\ge2$, every within-part
request uses $M$. Otherwise a nonzero demand at $N\ge5$ uses
$M$ for $q=1$ and can only be a single $U$ for $q\ge2$, requiring
$s=2$. Thus two cases suffice. At orders at most four enumerate
the multiplicities of $(N,p,q,b)$ with the given totals for each $(N,p)$, where $b=0,1$ is the number
of requests using $U$. Require $b\le p$, $p-b\le q$, and $s=2$
if $b=1$. There are constantly many types. Test the resulting
rows, including the reservations, by Theorem~\ref{thm:mp-general}.

For $\ell\ge\sqrt v$ group the choices as in
Theorem~\ref{thm:mp-pgst-cost}. The deficits $j=\lfloor N/2\rfloor-q$
at orders $N\ge5$ sum to at most $\ell$. For $j>0$ there are at most
four markings per $(N,j)$. For $j=0$ the remaining multiplicity at
each order is fixed and one marking suffices for all its copies.
There are $O(\sqrt v)$ distinct orders. Apart from a polynomial
factor, the number of choices is bounded, for $a,b>0$, by
\[
 \begin{aligned}
  &\exp\bigl(O(\sqrt v)+av+b\ell\bigr)
       \prod_{N,j\ge1}(1-e^{-aN-bj})^{-4}\\
  &\qquad\le
  \exp\left(O(\sqrt v)+av+b\ell+
                \frac4{ab}\sum_{d\ge1}d^{-3}\right).
 \end{aligned}
\]
Expand the logarithm and use $(e^u-1)^{-1}\le1/u$.
Enumerate the positive deficits with the two running totals bounded
by $v,\ell$, then fill the zero deficits and test \eqref{eq:mp-cost}.
In the relaxed count each partial list extends by zero multiplicities, giving
polynomial overhead per list. Take $a=(\ell/v^2)^{1/3}$ and
$b=(v/\ell^2)^{1/3}$. For $\ell\le\sqrt v$ use the first bound.
\end{proof}

\subsection{Repeated partial parts and their phases}\label{sec:mp-phases}

We next construct complete multipartite graphs for which a repeated
partial type imposes one sign on a square root. The point is to
control all the roots in $\Omega$ at the same time.

Let $\mathcal C$ consist of $g\ge1$ distinct positive odd integers.
For each $c\in\mathcal C$ choose an odd $1\le a_c\le c^2$ and a
positive multiple $m_c$ of four. Put
\begin{equation}\label{eq:mp-scales}
 \begin{gathered}
 C=\max\mathcal C,\quad m=\sum_c m_c,\quad
 B=128C^4mg+1,\quad W=96B^2C^2mg,\\
 L_c=2Bc,\qquad N_c=L_c+1,\qquad p_c=(N_c-a_c)/2 .
 \end{gathered}
\end{equation}
Take $m_c$ parts of order $N_c$, each with $p_c$ prescribed
disjoint pairs, and $W/3$ parts of order three without requests.
All $N_c\equiv3\pmod4$ and $p_c\ge2$. By \eqref{eq:mp-signs} each
prescribed pair must be a matching edge. In this construction
we henceforth consider only matchings containing the prescribed edges.
In a part of order $N_c$ we may leave any odd number $s$ with
$1\le s\le a_c$ uncovered by matching $(a_c-s)/2$ further pairs.
The cost in that part is
\[
 p_c+\frac{a_c-s}{2}.
\]
Call $(c,s)$ repeated if it occurs in at least two parts. Put
\[
 \xi(c,s)=\frac{s}{c^2},\qquad
 \theta_\xi=\sqrt{B^2+\xi},\qquad
 \eta(c)=(-1)^{(c+1)/2}.
\]

\begin{lemma}\label{lem:mp-phases}
For simultaneous PGST it is necessary that
\begin{equation}\label{eq:mp-conflict}
 \xi(c,s)=\xi(c',s')\quad\Longrightarrow\quad\eta(c)=\eta(c')
 \qquad\text{for repeated }(c,s),(c',s').
\end{equation}
This holds for any matching on the parts of order three.
Conversely, \eqref{eq:mp-conflict} suffices if those parts are empty
and all copies of each order $N_c$ use the same $s_c$.
\end{lemma}

\begin{proof}
The signs of $1,-1$ give $z=\lim e^{it_j}=-z^{-1}$, where $z$ is
the common phase. For a repeated type both roots
$-Bc\pm c\theta_\xi$ have positive sign. Hence
\[
 z=\pm i,\qquad
 e^{it_jc\theta_\xi}\longrightarrow z^{Bc+1}=\eta(c),
\]
since $B\equiv1\pmod4$. Raise the two limits for equal $\xi$ to
the powers $c'$ and $c$, respectively. Both powers are odd.

For the converse fix $s_c$ and write $\xi_c=s_c/c^2$.
We first show that $1$ and the $\theta_\xi$ for distinct $\xi_c$
are linearly independent over $\Q$. The integer $B^2c^2+s_c$
lies strictly between $(Bc)^2$ and $(Bc+1)^2$. If two such integers
are $db^2,db'^2$ with $b,b'>0$ and the same squarefree part $d$, then
\[
 \sqrt d\,|c'b-cb'|
 \le\frac{c's_c}{2Bc}+\frac{cs_{c'}}{2Bc'}
 \le\frac{cc'}B<1.
\]
Thus $c'b=cb'$ and $\xi_c=\xi_{c'}$. The asserted independence
follows since $1$ and the distinct radicals belong to distinct
character spaces of the Galois group of $K=\Q(\theta_\xi:\xi=\xi_c)$.

We claim that $h$ is irreducible over $\Q$. Put $\delta=1/(4g)$ and
\[
 f_c(x)=x(x+L_c)-s_c,\quad
 \phi_c(x)=\frac{N_cx-s_c}{f_c(x)},\quad
 R(x)=\frac{h(x)}{(x+3)\prod_c f_c(x)}
     =1-\frac W{x+3}-\sum_c m_c\phi_c(x).
\]
The positive poles are less than $s_c/L_c<\delta$. By interlacing
and $R(0)=1-W/3-m<0$, there are $g$ roots in $(0,\delta)$.
The $g$ negative roots lie one each in $(-L_c,-L_c+\delta)$.
Indeed, for $L_c-\delta\le y\le L_c$,
\[
 \phi_j(-y)=\frac{N_j+s_j/y}{L_j-y+s_j/y}\qquad(j\in\mathcal C).
\]
For $j\ne c$ the denominator has absolute value at least $B$ and
$|\phi_j(-y)|\le4C$. For $j=c$ it is positive and
\[
 \phi_c(-L_c)\ge4B^2/C^2,\qquad
 \phi_c(-L_c+\delta)\le4BC/\delta.
\]
There is no pole on this interval. Since $4C\le4BC/\delta$, \eqref{eq:mp-scales} gives
\[
 \begin{aligned}
 R(-L_c)&\le1+W/B+4Cm-4B^2/C^2<0,\\
 R(-L_c+\delta)&\ge1+W/(2BC)-4BCm/\delta>0.
 \end{aligned}
\]
This accounts for all roots except the Perron root. For every nonempty
subset of these $2g$ roots its sum belongs to
$(j,j+2g\delta)=(j,j+1/2)$ for some $j\in\Z$. A proper factorization
of the monic integral polynomial $h$ would give a nonconstant monic
integral factor omitting the Perron root, which is impossible.

Now $d_0=\deg h=2g+1$ is coprime to $[K:\Q]$, a power of two.
Thus $h$ remains irreducible over $K$. Moreover,
\[
 T=\sum_{\lambda\in\Omega}\lambda
 =W-3+\sum_c(m_cN_c-L_c)\equiv1-2g\equiv d_0\pmod4 .
\]
Average an integral relation over the Galois group of a splitting
field of $h$ over $K$. This gives
\[
 q+\sum_{\lambda\in\Omega}a_\lambda\lambda+\sum_\xi b_\xi\theta_\xi=0
 \quad\Longrightarrow\quad
 q+\frac T{d_0}\sum_{\lambda\in\Omega}a_\lambda+
                 \sum_\xi b_\xi\theta_\xi=0 ,
\]
where $\xi$ runs over the distinct values. Hence $b_\xi=0$ for all
$\xi$ and $q+\sum a_\lambda\equiv0\pmod4$. By Kronecker's theorem
we can prescribe the limits
\[
 \begin{array}{c|ccc}
 \text{frequency}&1&\lambda\in\Omega&\theta_{\xi_c}\\ \hline
 \text{limit}&i&i&\eta(c)
 \end{array}
\]
simultaneously by \eqref{eq:mp-conflict}. At $-Bc\pm c\theta_{\xi_c}$
the limit is $i^{-Bc}\eta(c)=i$. The pole $-3$ is absent from the
requested supports. This proves the converse by \eqref{eq:mp-signs}.
\end{proof}

\subsection{The complexity of the minimum cost}\label{sec:mp-complexity}

Theorem~\ref{thm:cost-np} allows an arbitrary base graph. For a
complete multipartite graph of bounded part orders the cost is
polynomial by Theorem~\ref{thm:mp-pgst-cost}. We now allow the
orders to vary. The graph and the disjoint pairs are given explicitly.
Write $\widehat\mu=\mu(\mathcal P)$ if it is finite and
$\widehat\mu=\lfloor v/2\rfloor+1$ otherwise.

\begin{theorem}\label{thm:mp-complexity}
For complete multipartite graphs the following hold.
\begin{enumerate}
\item Given a budget $b$, deciding $\mu(\mathcal P)\le b$ is NP-complete.
\item Computing $\widehat\mu$ is
$\mathrm{FP}^{\mathrm{NP}[\log]}$-complete under polynomial-time
metric reductions.
\end{enumerate}
Both hardness assertions hold even when the cost is finite, all
pairs are within parts, all part orders are $3$ modulo four and
parts of the same order have the same number of requests.
\end{theorem}

\begin{proof}
A proposed matching is verified by Theorem~\ref{thm:mp-general}.
Binary search on $0,\ldots,\lfloor v/2\rfloor$, allowing failure,
uses $O(\log v)$ queries to an NP oracle. This proves both upper
bounds.

Let $G$ be a graph on $n\ge1$ vertices and let $\tau(G)$ denote its
minimum vertex cover size. We construct one instance from $G$.
In the notation of Lemma~\ref{lem:mp-phases}, the vertices of $G$
will give indices of sign $+1$ and the edges indices of sign $-1$.
In an optimal matching each edge will have to repeat a value $\xi$
belonging to one of its ends.

\smallskip\noindent
\emph{The indices.}
For the vertices $x$ take the first $n$ primes $q_x\ge7$. Put
\[
 \begin{array}{c|c|c|c}
 &c&\text{congruence}&a\\ \hline
 x&t_xq_x,\quad t_x\in\{3,5\}&c_x\equiv3\pmod4&t_x^2\\
 e=xy&t_eq_xq_y,\quad t_e\in\{1,3\}&c_e\equiv1\pmod4&
                         \max\{s_{e,x},s_{e,y}\}
 \end{array}
\]
where $s_{e,x}=(c_e/q_x)^2$ and $s_{e,y}=(c_e/q_y)^2$.
The congruences determine the $t$'s. We use subscripts $x,e$
also for the data indexed by $c_x,c_e$. Then
\[
 \xi(c_x,a_x)=\frac1{q_x^2}=\xi(c_e,s_{e,x})=:\xi_x .
\]
At $x$, decreasing $s$ from $a_x$ to $a_x-2$ costs one edge
per copy. The new value is different from every $\xi_y$, since
$a_x-2$ is $7$ or $23$.

For each odd $s$ between $1$ and $a_e$ other than $s_{e,x},s_{e,y}$,
adjoin one auxiliary index
\[
 c_{e,s}=u c_e,\qquad a_{e,s}=u^2s,\qquad u\equiv3\pmod4,\quad u>0 .
\]
Its sign is $+1$. At $a_{e,s}$ its value is $s/c_e^2$, different
from every $\xi_z$. Indeed equality would give $q_z\mid c_e$,
so $z=x$ or $y$ and $s$ would be an excluded value. The diagram
shows equal values with opposite signs. The middle column lists
the alternatives at $e$.
\[
\begin{tikzpicture}[baseline=-.6ex,inner sep=2pt]
 \node (x) at (-4,.67) {$x\quad (+,\xi_x)$};
 \node (y) at (-4,-.67) {$y\quad (+,\xi_y)$};
 \node (ex) at (0,.67) {$(-,\xi_x)$};
 \node (ey) at (0,-.67) {$(-,\xi_y)$};
 \node (es) at (0,0) {$(-,s/c_e^2)$};
 \node (aux) at (4,0) {$(+,s/c_e^2)\quad(e,s)$};
 \draw[thick,ink] (x)--(ex) (y)--(ey) (es)--(aux);
\end{tikzpicture}
\]
The original indices are distinct by prime factorization. Choose
each $u$ successively to keep all indices distinct. Each previous
index forbids at most one choice, so the first $g+1$ positive
integers congruent to three modulo four suffice, where $g$ is
the total number of indices. All $a_c$ are odd and at most $c^2$.

\smallskip\noindent
\emph{The multiplicities.}
There are $w_e=(a_e+1)/2$ possible uncovered counts at $e$. Put
\begin{equation}\label{eq:mp-multiplicities}
 \begin{gathered}
 m_e=4w_e,\qquad D=\sum_e m_e(w_e-1),\qquad
 R_0=4(n+D+1),\\
 m_x=R_0,\qquad S=nR_0+D,\qquad m_{e,s}=S+4 .
 \end{gathered}
\end{equation}
All multiplicities are multiples of four. Now use \eqref{eq:mp-scales}
and set $P_0=\sum_c m_cp_c$. The first $n$ primes at least seven
are polynomially bounded in $n$ by the prime number theorem and
can be listed by sieving. Hence $a_e$, $g$, the auxiliary indices
and all quantities in \eqref{eq:mp-multiplicities} and
\eqref{eq:mp-scales} are polynomially bounded. In particular the
actual number $W+\sum_c m_cN_c$ of vertices is polynomial in $n$.

\smallskip\noindent
\emph{From a cover to a matching.}
Let $U$ be a vertex cover. At each edge $e$ choose an end
$x(e)\in U$. In every copy of the indicated order use
\[
 \begin{array}{c|cccc}
 \text{index}&x\in U&x\notin U&e&(e,s)\\ \hline
 \text{uncovered count}&a_x-2&a_x&s_{e,x(e)}&a_{e,s}
 \end{array}
\]
and leave the parts of order three empty. The only values with
$\eta=-1$ are $\xi_{x(e)}$. None occurs with $\eta=1$.
Lemma~\ref{lem:mp-phases} gives simultaneous PGST. The excess
over $P_0$ is at most $R_0|U|+D$, since each copy at $e$ costs at
most $w_e-1$ extra. In particular the optimum is finite and at
most $P_0+S$.

\smallskip\noindent
\emph{From a matching to a cover.}
Consider any feasible matching of cost at most $P_0+S$. Each copy
with uncovered count below its maximum costs at least one extra.
Thus at each auxiliary index at least four copies use the maximum.
By \eqref{eq:mp-conflict} no corresponding $s$ can repeat at $e$.
Since $m_e>w_e$, some count repeats at $e$. It must be $s_{e,x}$
for an end $x$. Applying \eqref{eq:mp-conflict} again, at most
one copy at $x$ can use $a_x$. Consequently
\[
 U=\{x:\text{at most one copy at }x\text{ uses }a_x\}
\]
is a vertex cover, and every $x\in U$ costs at least $R_0-1$ extra.
This argument allows different counts at the same order and
arbitrary matchings in the parts of order three.

Combining the two directions gives
\begin{equation}\label{eq:mp-cover-gap}
 P_0+(R_0-1)\tau(G)\le\mu(\mathcal P)\le P_0+R_0\tau(G)+D .
\end{equation}
Since $D+n<R_0-1$, for $0\le k\le n$ we obtain
\[
 \tau(G)\le k\ \Longleftrightarrow\
 \mu(\mathcal P)\le P_0+R_0 k+D,\qquad
 \boxed{\displaystyle\tau(G)=
 \left\lfloor\frac{\mu(\mathcal P)-P_0}{R_0-1}\right\rfloor}.
\]
The first assertion follows from Vertex Cover~\cite{Karp}.
For the second, a metric reduction computes the instance and
recovers the answer in polynomial time from the input and the
single returned value. The clique number is complete for polynomial
time functions with logarithmically many NP queries under these
reductions~\cite[Theorems~2.2 and~3.2]{Krentel}. Use
$\tau(G)=n-\omega(\overline G)$ and the displayed formula.
\end{proof}

\begin{corollary}\label{cor:mp-active}
Both hardness assertions persist if every part is required to
contain at least two prescribed pairs and parts of order four are
allowed in addition to orders congruent to three modulo four.
On finite instances there is no fully polynomial-time approximation
scheme for the minimum cost unless $\mathrm P=\mathrm{NP}$.
\end{corollary}

\begin{proof}
Replace the $W/3$ empty parts of order three by $W/4$ parts of
order four with two requests each. The common phase $\pm i$
excludes $U$, so these parts must be full. The pure group still
has $L=3$ and weight $W$. Its additional positive-sign frequency $-3$
has limit $i$ when $e^{it_j}\to i$. Thus the proof works with
$P_0+W/2$ in place of $P_0$. Finally, relative error $1/v$ for
a feasible matching costs at most half an edge, since
$\mu(\mathcal P)\le v/2$. Integrality gives the exact optimum.
\end{proof}

Thus the general minimum cost is computable in polynomial time
if and only if $\mathrm P=\mathrm{NP}$. The same holds for producing
an optimal matching or reporting infeasibility. Indeed, once the
optimum is known, fix the edge indicators successively. Extension
of any fixed prefix to a feasible matching of that cost is in NP by
Theorem~\ref{thm:mp-general}.

This completes the proof of Theorem~\ref{main:multipartite}.

\section{Waiting times and the rank of the frequencies}
\label{sec:effective-times}

Let $X$ be a graph and $\mathcal P$ a nonempty family of pairs with
simultaneous PGST. For $0<\varepsilon<1$ put
\[
 p_{xy}(t)=|(e^{itA(X)})_{y,x}|^2,\qquad
 p(t)=\min_{\{x,y\}\in\mathcal P}p_{xy}(t),\qquad
 \tau_\varepsilon=\min\{t\ge0:p(t)\ge1-\varepsilon\}.
\]
Write $G_\varepsilon$ for the supremum of the lengths of intervals
in $[0,\infty)$ on which $p(t)<1-\varepsilon$.
Thus $\tau_\varepsilon\le G_\varepsilon$.

By strong cospectrality, for each pair we can choose a supported eigenvalue $\lambda_0$ and write
$E_j e_y=\sigma_j E_j e_x$, $\sigma_j\in\{\pm1\}$, and
$w_j=(E_j)_{x,x}>0$ on its support. Put
\[
 \omega_j=\lambda_j-\lambda_0,\qquad
 e^{i\theta_j}=\sigma_0\sigma_j,\quad \theta_j\in\{0,\pi\},
 \qquad \alpha_j=t\omega_j-\theta_j .
\]
In particular $\alpha_0=0$. We have
\begin{equation}\label{eq:fidelity-identity}
 p_{xy}(t)=\left|\sum_j w_je^{i\alpha_j}\right|^2,\qquad
 1-p_{xy}(t)=4\sum_{j<k}w_jw_k
       \sin^2\frac{\alpha_j-\alpha_k}{2}.
\end{equation}
Concatenate the lists for $j>0$ over all pairs, deleting repetitions,
and denote the resulting vectors by $\omega,\theta\in\R^s$. Set
\[
 d=\dim_\Q\sum_{j=1}^s\Q\omega_j,\qquad
 C_d=\pi\Big(\sum_{j=0}^{d-1}(4/3)^j\Big)^{1/2}.
\]
We also use $C_j$ for the same expression with $j$ in place of $d$.
Changing the reference eigenvalue preserves the span of all differences.
Let $D$ be the degree of a number field containing the frequencies,
and let $W\ge1$ bound all their conjugates in modulus. We can take
$W=2\Delta(X)$, where $\Delta(X)$ denotes the maximum degree.

\begin{theorem}\label{thm:effective-pgst-time}
With the above notation,
\begin{equation}\label{eq:effective-first-hit}
 \max_{\{x,y\}\in\mathcal P}
 \frac{\arccos\sqrt\varepsilon}{\sqrt{\min\{\deg_X(x),\deg_X(y)\}}}
 \le \tau_\varepsilon\le G_\varepsilon
 \le 2 C_d\left(\frac{C_d\sqrt{s}\, W}{\sqrt\varepsilon}\right)^{D-1}.
\end{equation}
For fixed $X$ and $\mathcal P$,
\begin{equation}\label{eq:effective-asymptotic}
 \lim_{\varepsilon\downarrow0}
 \frac{\log\tau_\varepsilon}{\log(1/\varepsilon)}
 =\lim_{\varepsilon\downarrow0}
 \frac{\log G_\varepsilon}{\log(1/\varepsilon)}
 =\frac{d-1}{2}.
\end{equation}
If $D=d$, then
$\tau_\varepsilon\asymp G_\varepsilon\asymp
\varepsilon^{-(d-1)/2}$.
\end{theorem}

\subsection{Approximation on the space of relations}
For quantitative forms of Kronecker's theorem see
\cite{Chen2000,Malajovich2001}. We give the lattice argument needed here.
Use Euclidean norms and put
\[
 N=\{z\in\Z^s:z\cdot\omega=0\},\qquad
 V=N^\perp,\qquad \Lambda=V\cap\Z^s.
\]
Let $P$ be orthogonal projection onto $V$. Then $\dim V=d$,
$\Lambda^*=P\Z^s$ and
\begin{equation}\label{eq:effective-compatibility}
 z\in N\implies z\cdot\theta\in2\pi\Z,
 \qquad \theta\in V+2\pi\Z^s .
\end{equation}
Indeed, the implication follows by taking the transfer limit.
Both $N$ and $\Lambda$ are primitive in $\Z^s$. Extending an integral
basis of $N$ to one of $\Z^s$ extends $z\mapsto z\cdot\theta/(2\pi)$
to an integral linear form, proving the last assertion.
The same extension for $\Lambda$ gives the dual lattice formula.

\begin{lemma}\label{lem:effective-compatible-phases}
Let $0<\delta\le1$ and $H>0$. If
\begin{equation}\label{eq:effective-norm-gap}
 H|u\cdot\omega|\ge C_d\qquad
 (u\in\Lambda^*,\ 0<|u|<C_d/\delta),
\end{equation}
each closed interval of length $2H$ contains a $t$ with
$\operatorname{dist}(t\omega-\theta,2\pi\Z^s)\le\delta$.
\end{lemma}

\begin{proof}
For a lattice $L$ of rank $d$ in its real span, its covering radius
$\mu(L)$ and the shortest nonzero dual length $\lambda_1(L^*)$ satisfy
\[
 2\pi\mu(L)\lambda_1(L^*)\le C_d .
\]
Indeed, a shortest nonzero $v\in L^*$ is primitive. The layers of $L$
normal to $v$ have spacing $1/|v|$ and are translates of
$L_0=L\cap v^\perp$. Each nonzero dual vector of $L_0$ lifts to a
vector of $L^*$ whose component along $v$ has length at most $|v|/2$,
by adding a multiple of $v$. Hence for $d>1$,
\[
 \lambda_1(L_0^*)\ge\tfrac{\sqrt3}{2}|v|,\qquad
 \mu(L)^2\le(2|v|)^{-2}+\mu(L_0)^2.
\]
Induction from $d=1$ proves the inequality.

On $V$ take $E=(\delta^2 I+H^2\omega\omega^T)^{1/2}$ and
$L=E^{-1}(2\pi\Lambda)$. Since $L^*=E\Lambda^*/(2\pi)$ and
\[
 |Eu|^2=\delta^2|u|^2+H^2|u\cdot\omega|^2\ge C_d^2
 \quad(0\ne u\in\Lambda^*),
\]
we have $\mu(L)\le1$. Write $B$ for the unit ball in $V$.
The image of the unit ball in $V\oplus\R$ under
$(x,h)\mapsto\delta x+Hh\omega$ is $EB$. Consequently
\[
 V=2\pi\Lambda+EB\subseteq
 2\pi\Lambda+\delta B+[-H,H]\omega .
\]
Apply this inclusion to the representative in $V$ of
$\theta-t_0\omega$ modulo $2\pi\Z^s$, where $t_0$ is the midpoint
of the interval.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main:time} and~\ref{thm:effective-pgst-time}]
Set $\delta=\sqrt\varepsilon$. For $u=Pz\ne0$ in the range
of \eqref{eq:effective-norm-gap}, $u\cdot\omega=z\cdot\omega$ is
a nonzero algebraic integer. All conjugate vectors $\omega'$ lie
in $V$ because they satisfy every relation in $N$, so $|z\cdot\omega'|=|u\cdot\omega'|
\le C_d\sqrt{s}\,W/\delta$. The norm gives
\[
 |u\cdot\omega|\ge (C_d\sqrt{s}\,W/\delta)^{1-D}.
\]
Lemma~\ref{lem:effective-compatible-phases} now gives a time in every
interval of the stated length at which all relative angles have
absolute value at most $\delta$ modulo $2\pi$. By
\eqref{eq:fidelity-identity}, $p(t)\ge\cos^2\delta>1-\varepsilon$.
For the other bound put $f=p_{xy}$. The equation
$\psi'=iA(X)\psi$, $\psi(0)=e_x$, gives
\[
 |f'|\le2|\psi_y|\left|\sum_{z\sim y}\psi_z\right|
 \le 2\sqrt{\deg_X(y)f(1-f)} .
\]
Integrate the resulting inequality for $\arcsin\sqrt f$ from zero
and use $p_{xy}=p_{yx}$.

If $d=1$, the walk in relative phases is periodic, so
\eqref{eq:effective-asymptotic} follows. Let $d>1$ and choose
$d$ independent entries $\beta_1,\ldots,\beta_d$ of $\omega$.
There is no common perfect transfer time. Hence
$\tau_\varepsilon\to\infty$ by compactness. For $\eta>0$ put
$\kappa=d-1+\eta$. Schmidt's subspace theorem \cite{Schmidt} gives
\begin{equation}\label{eq:schmidt-bound}
 |h\cdot\beta|\gg_\eta |h|^{-\kappa}
 \qquad (0\ne h\in\Z^d).
\end{equation}
Indeed, complete $h\cdot\beta$ to independent forms by coordinate
forms. The exceptional vectors lie in finitely many proper rational
subspaces. On each integral basis of such a subspace the restricted
coefficients are still rationally independent, so induction on dimension
gives \eqref{eq:schmidt-bound}. If $D=d$, the norm gives the same
inequality with $\eta=0$.

The values of $u\mapsto u\cdot\omega$ on a basis of $\Lambda^*$
form another rational basis of $\sum_j\Q\omega_j$. Thus
\eqref{eq:schmidt-bound} holds for $u\in\Lambda^*\setminus\{0\}$
with $u\cdot\omega$ in place of $h\cdot\beta$, by clearing fixed
denominators. The lemma yields $G_\varepsilon\ll_\eta\delta^{-\kappa}$.

Conversely, at $t=\tau_\varepsilon$, the terms with $j=0$ in
\eqref{eq:fidelity-identity} give $t\beta=\pi q+O(\delta)$
for some $q\in\Z^d$ with $|q|\ll t$. There exists $0\ne h\in\Z^d$
with $h\cdot q=0$ and $|h|\ll t^{1/(d-1)}$. Indeed, the
$(M+1)^d$ vectors in $\{0,\ldots,M\}^d$ give $O(Mt)$ different
products with $q$. Take $M$ a sufficiently large multiple of
$t^{1/(d-1)}$ and subtract two vectors. Therefore
\[
 t|h|^{-\kappa}\ll_\eta t|h\cdot\beta|
 \ll\delta|h|,\qquad
 \delta^{-(d-1)/(1+\eta)}\ll_\eta
 \tau_\varepsilon\le G_\varepsilon\ll_\eta\delta^{-(d-1+\eta)}.
\]
Let $\eta\downarrow0$, or take $\eta=0$ if $D=d$.
\end{proof}

For a twin pair in Section~\ref{sec:general-partial-fibres}, take
the antisymmetric eigenvalue as reference. If the base is $G$, the
fibre order is $n$ and the quotient has order $m$, one may use
\[
 s\le m+1,\qquad D\le m!,\qquad W=n\Delta(G)+2.
\]
Indeed, the only possible additional symmetric eigenvalue is $1$,
and the absolute values of the quotient roots are at most
$n\Delta(G)+1$.

\subsection{The ranks for complete bipartite graphs}

\begin{corollary}\label{cor:effective-bipartite-explicit}
Let $X=K_{a,b}+M$. For a nonempty family with simultaneous PGST, one may
take $D\le24$ and $W=2(\sqrt{ab}+1)$ in
\eqref{eq:effective-first-hit}. For simultaneous PST all differences are integral multiples of $\pi/t$, giving rank one.
In all other cases it is given by the following table. Here $k$ counts
the distinct quadratic fields of the two factors.
\[
\begin{array}{lc}
\hline
\text{Quotient or signed support} & d\\ \hline
\text{Two pure parts, or a reducible cubic} &2\\
\text{Irreducible cubic} &3\\
\text{Two irreducible quadratics, including cross-part transfer} &1+k\\
\text{Irreducible quartic with }s_As_B=r_Ar_B&3\\
\text{Irreducible quartic with }s_As_B\ne r_Ar_B&4\\ \hline
\end{array}
\]
\end{corollary}

\begin{proof}
The quotient has order at most four. All other eigenvalues are in
$\{-1,0,1\}$, and $\|A(X)\|\le\sqrt{ab}+1$.
For within-part pairs, shift the quotient roots by the antisymmetric
eigenvalue $c$. In the proper cases their sum is a nonzero rational
number. Hence the frequency span contains $1$ and all quotient roots,
also for a simultaneous family. This proves the quadratic cases.
For cross-part transfer the two block means are distinct rational
numbers, so differences again span $1$ and both square roots.

For an irreducible cubic or quartic the trace puts every relation in
the subspace of coefficient sum zero. A transitive cubic group
contains a $3$-cycle, which acts irreducibly on this rational plane.
In degree four a Sylow $2$-subgroup is transitive, by orbit-stabilizer
applied to a Sylow subgroup containing one of a point stabilizer.
It contains a $4$-cycle or is the regular Klein four group.
For a $4$-cycle the sum-zero space splits into the alternating line
and the irreducible plane spanned by opposite coordinate differences.
The plane cannot consist of relations, since the roots are distinct.
For the Klein group the same space splits into the three distinct sign
lines spanned by permutations of $(1,1,-1,-1)$.
The kernel is an invariant subspace. In each decomposition the
summands are pairwise nonisomorphic and simple, so a nonzero kernel
must contain one of the indicated lines. Thus a relation occurs
exactly when the roots split into pairs with
equal sums, and at most one such partition exists. As the total is $2$,
this is equivalent to $p(y+1/2)$ being even for the quartic
\eqref{eq:general-partial-polynomial}. Its linear coefficient is
$s_As_B-r_Ar_B$.
\end{proof}

\begin{example}\label{ex:linear-wait}
Fix $0<\varepsilon<1$. The sizes of the parts can give different
orders of growth even at fixed accuracy.
\begin{enumerate}
\item Leave the first part empty and exactly two vertices uncovered
in the second part of even order $b$. For this pair, uniformly in $a$,
\[
 \lim_{b\to\infty}\tau_\varepsilon/b=\arccos\sqrt\varepsilon .
\]
Indeed, the middle root $\lambda$ satisfies
$a(b\lambda-2)=\lambda^2(\lambda-1)$, so
$\lambda=2/b+O(b^{-3})$. The squared projection of the normalized
pair sum onto its eigenspace is
\[
 \left(1+\frac{\lambda^2}{2a}
       +\frac{(b-2)\lambda^2}{2(1-\lambda)^2}\right)^{-1}
 =1-O(b^{-1}).
\]
The pair difference has eigenvalue zero. Thus
$p_{xy}(t)=\sin^2(t\lambda/2)+O(b^{-1})$ uniformly in $t$.
\item For the cross-part pair with $a=b$ odd,
\[
 \lim_{a\to\infty}\tau_\varepsilon/a^2=\arccos\sqrt\varepsilon .
\]
The two small roots in \eqref{eq:cross-part-signed-polynomials} are
$\lambda_\pm=1/(a\pm1)+O(a^{-3})$. In each block the squared
projection of the second coordinate onto the small eigenvalue is
$(1+(\lambda_\pm\mp1)^2/(a-1))^{-1}=1-O(a^{-1})$. Hence
$p_{xy}(t)=\sin^2(t(\lambda_--\lambda_+)/2)+O(a^{-1})$.
\end{enumerate}
In both cases the rescaled probability converges locally uniformly to
$\sin^2 t$, which crosses $1-\varepsilon$ strictly at its first hit.
\end{example}

\subsection{Bounds uniform in the part orders}\label{sec:uniform}
The constants obtained from Schmidt's theorem depend on $X$.
For two-sided bounds retaining the spectral weights, choose a reference
of largest weight for each pair. Concatenate the lists with repetitions.
Here $s$ denotes the resulting length. Put $B=\operatorname{diag}
(w_j^{-1/2})_{j>0}$ over all lists and define
\[
 \mathcal B_a(R)=\max_{\substack{k\in\Z^s,\ |Bk|\le R\\
                 k\cdot\theta\equiv\pi\pmod{2\pi}}}
                 \frac1{|k\cdot\omega|},\qquad
 \mathcal B_g(R)=\max_{\substack{k\in\Z^s,\ |Bk|\le R\\ k\cdot\omega\ne0}}
                 \frac1{|k\cdot\omega|}.
\]
Empty maxima are zero. Compatibility excludes a zero denominator
in $\mathcal B_a$.

\begin{theorem}\label{thm:uniform}
Let $R_-=(s(s+1)\varepsilon)^{-1/2}$ and
$R_+=C_s/\sqrt{\varepsilon}$. Then
\[
\begin{aligned}
 \tfrac{\pi}{2}\mathcal B_a(R_-)&\le\tau_\varepsilon
             \le C_s\mathcal B_a(R_+),\\
 \pi\mathcal B_g(R_-)&\le G_\varepsilon
             \le 2C_s\mathcal B_g(R_+).
\end{aligned}
\]
For $K_{a,b}+M$ we may keep one pair per orbit of the permutations
preserving the two parts and the matching. Then $s\le16$.
Thus, up to absolute factors in time and a constant rescaling of
accuracy, the two finite maxima give the joint dependence on the
part orders and the accuracy.
\end{theorem}

\begin{proof}
Let $\alpha_j$ be the relative angles reduced to $[-\pi,\pi]$.
At a successful time, the terms involving the reference in
\eqref{eq:fidelity-identity} and $w_0\ge 1/(s+1)$ give
\[
 |\alpha_j|\le\frac{\pi\sqrt\varepsilon}{2\sqrt{w_0w_j}},
 \qquad |k\cdot\alpha|\le
 \frac{\pi}2\sqrt{s(s+1)\varepsilon}\,|Bk|.
\]
For $|Bk|\le R_-$ this is at most $\pi/2$. An odd target therefore
requires $t|k\cdot\omega|\ge\pi/2$. For any nonzero $k\cdot\omega$
the times when $k\cdot(t\omega-\theta)$ is at distance more than
$\pi/2$ from $2\pi\Z$ contain open intervals of length
$\pi/|k\cdot\omega|$. This proves the lower bounds.

For the first upper bound we refine the covering argument in
Lemma~\ref{lem:effective-compatible-phases}. For a full lattice
$L$ in $\R^s$ we claim that
\begin{equation}\label{eq:translated-ball}
 \left[
   u\cdot x\in\Z\quad\text{for all }u\in L^*,\
   |u|<C_s/(2\pi)
 \right]\quad\Longrightarrow\quad
 \operatorname{dist}(x,L)\le1 .
\end{equation}
Put $c_s=C_s/(2\pi)$. If the shortest dual length is at least
$c_s$, use the covering bound. Otherwise let $v$ be a shortest
nonzero dual vector. Subtracting a lattice vector, we may take
$x\perp v$ since $v$ is primitive and $v\cdot x$ is integral.
This finishes the case $s=1$. For $s>1$ every vector in
$(L\cap v^\perp)^*$ of length less than $c_{s-1}$ lifts to one
in $L^*$ of length at most
\[
 (c_{s-1}^2+|v|^2/4)^{1/2}<c_s .
\]
Indeed lift an integral functional and subtract a nearest multiple
of $v$. The scalar product with $x$ is unchanged. Induction in
$v^\perp$ proves \eqref{eq:translated-ball}.

Put $\delta=\sqrt{\varepsilon}$ and
$E=(\delta^2 B^2+H^2\omega\omega^{\mathsf T})^{1/2}$.
Take $L=E^{-1}(2\pi\Z^s)$, $x=E^{-1}\theta$ and
$H=C_s\mathcal B_a(R_+)$. For $u=Ek/(2\pi)\in L^*$,
\[
 (2\pi|u|)^2=\delta^2|Bk|^2+H^2|k\cdot\omega|^2 .
\]
If $2\pi|u|<C_s$, the definition of $H$ excludes an odd target.
Thus $u\cdot x\in\Z$. By \eqref{eq:translated-ball} and the
ellipsoid argument of Lemma~\ref{lem:effective-compatible-phases},
\[
 \theta\equiv t\omega+\delta By\pmod{2\pi\Z^s},\qquad
 |t|\le H,\quad |y|\le1 .
\]
For each pair the real part of the sum in \eqref{eq:fidelity-identity}
is at least $1-\frac12\sum_{j>0}w_j\alpha_j^2\ge1-\varepsilon/2$.
Hence $p(t)>1-\varepsilon$ and we may take $|t|$ by symmetry.
For a gap use $H=C_s\mathcal B_g(R_+)$ and replace $\theta$ by
$\theta-t_0\omega$ for an arbitrary midpoint $t_0$. Every short
dual vector now has $k\cdot\omega=0$, so compatibility gives the
same conclusion.

In the bipartite case there are at most four within-part orbits,
one per class, each with at most four differences. Indeed a partial
part excludes a local extra mode by Lemma~\ref{lem:bigcell}, and
a pure two-class quotient has order two. A cross-part pair occurs
alone. Equal probabilities within each orbit prove the last assertion.
\end{proof}

All terms of the maxima can be obtained from the small quotients.
If $Q$ is the normalized quotient, $i$ is the class of $x$, and
$P_Q(z)=\det(zI-Q)$, a simple quotient root $\lambda$ contributes
to $w_\lambda$ the amount
\[
 \frac{\det(\lambda I-Q_{\widehat i})}{|C_i|P'_Q(\lambda)}
\]
by the diagonal resolvent formula. Here $Q_{\widehat i}$ deletes
row and column $i$. Add the weights of any coincident local modes.
Since $|k|\le|Bk|$, at most $O(\varepsilon^{-8})$ integer vectors
are examined in the bipartite case, uniformly in $a,b$. This counts
vectors only. For a purely algebraic cutoff one can increase $C_s$
in the upper bounds and in $R_+$ by replacing $\pi$ by $4$.
\section{The first arrival}\label{sec:arrival}
A probability may touch the prescribed level without crossing it.
We use a squarefree Laurent polynomial to detect such a contact.
Compare \cite[Proposition~5]{COW}.

\begin{theorem}\label{thm:first-arrival}
Let $\mathcal P$ be a nonempty family with simultaneous PGST.
Let $0<\varepsilon<1$ be algebraic. For each rational $\eta>0$ one
can compute $l,u\in\Q$ such that
\[
 0<l<\tau_\varepsilon<u,\qquad u-l<\eta .
\]
\end{theorem}

\begin{proof}
Choose a $\Z$-basis $\beta_1,\ldots,\beta_d$ of the group generated
by the differences in Section~\ref{sec:effective-times}. Use Hermite
normal form on their rational coordinates after clearing denominators. Put $z(t)=(e^{i\beta_jt})_j$.
Let $K\subset\R$ be the number field generated by $\varepsilon$ and
the eigenvalues. By \eqref{eq:fidelity-identity},
\[
 p_{xy}(t)-(1-\varepsilon)=F_{xy}(z(t)),\qquad
 F_{xy}\in A:=K[Z_1^{\pm1},\ldots,Z_d^{\pm1}].
\]
For the involution $Z^\mu\mapsto Z^{-\mu}$ we have
$F_{xy}^*=F_{xy}$ and $F_{xy}(\one)=\varepsilon-1$.

For $t>0$ we claim that
\begin{equation}\label{eq:trdeg}
 \operatorname{trdeg}_K K(z(t))\ge d-1 .
\end{equation}
This is clear for $d=1$. For $d=2$, independence gives $z_j(t)\ne1$ for some $j$.
If both coordinates were algebraic, writing the other as
$z_j(t)^{\beta_k/\beta_j}$ with logarithm $i\beta_jt$ would contradict
Gelfond--Schneider. For $d\ge3$ apply Schanuel's theorem
\cite[Theorem~1.1]{Schanuel} to the $\Q$-linearly independent
$i\beta_jt$. Since $K/\Q$ is algebraic, we obtain
\[
 d\le\operatorname{trdeg}_{\Q}\Q(i\beta_1t,\ldots,i\beta_dt,z(t))
 \le 1+\operatorname{trdeg}_K K(z(t)).
\]
Sutherland~\cite{Sutherland} independently verified the Lean proof.
By \eqref{eq:trdeg} the evaluation kernel in the UFD $A$ has height
at most one. Thus coprime elements cannot vanish together at $z(t)$.

Put $F=\prod_{\{x,y\}\in\mathcal P}F_{xy}$. For $P=F$ or $F_{xy}$ set
\[
 \mathcal D=\sum_j\beta_j Z_j\partial_{Z_j},\qquad
 R_P=\frac{P}{\gcd(P,\mathcal D P)},\qquad R_P(\one)=1 ,
\]
where we normalize by a scalar. If $h$ is irreducible in $A$, then
$h\nmid\mathcal D h$. Indeed, in $\mathcal D h=hq$ comparison of
the extreme exponents in each variable gives $q\in K$. The weights
$\beta\cdot\mu$ are distinct, so $h$ would be a monomial.
For $P=h^mB$ with $m>0$ and $h\nmid B$ we obtain
\[
 \mathcal DP=h^{m-1}(mB\mathcal Dh+h\mathcal DB),\qquad
 h\nmid (mB\mathcal Dh+h\mathcal DB) .
\]
Thus $R_P$ is the squarefree part of $P$ and $\gcd(R_P,\mathcal D R_P)=1$.
As $P^*=P$, we have $R_P^*=aZ^\nu R_P$ with $a=1$ by evaluation
at $\one$. Hence
\[
 g_P(t)=e^{it\beta\cdot\nu/2}R_P(z(t))\in\R,\qquad
 g_P(t)=0\ \Longrightarrow\
 g'_P(t)=i e^{it\beta\cdot\nu/2}(\mathcal D R_P)(z(t))\ne0 .
\]

Choose rational $T$ above the upper bound in \eqref{eq:effective-first-hit}.
By Lindemann--Weierstrass, $g_P$ has no positive rational zero.
Also $g_P(0)=1$. Bisect $[0,T]$, enclosing $g_F,g'_F$ by midpoint
values and derivative bounds from the finite sums. Since
\[
 \min_{[0,T]}\max\{|g_F|,|g'_F|\}>0 ,
\]
sufficient subdivision and precision certify either $g_F\ne0$ or
$g'_F\ne0$ on each interval. In the latter case the endpoint signs
count the zeros.

Let $[a,b]$ isolate a zero $t_*$ of $g_F$. Every zero of $g_{F_{xy}}$
is simple and is a zero of $g_F$. Hence
\[
 p_{xy}(t_*)=1-\varepsilon
 \quad\Longleftrightarrow\quad
 g_{F_{xy}}(a)g_{F_{xy}}(b)<0 .
\]
Otherwise $F_{xy}(z(a))$ gives the sign at $t_*$. Since $p(0)=0$,
the first zero at which all pairs meet the level is $\tau_\varepsilon$.
Refine its interval until $a>0$ and $b-a<\eta$.
\end{proof}

\begin{remark}\label{rem:grid}
Choose rational $0<\xi<\min(\varepsilon,1-\varepsilon)$ and
$0<h<\xi/(4\sqrt{\Delta(X)})$. For $v_j\in\Q$ with $|v_j-p(jh)|<\xi/4$
put $j_\pm=\min\{j\ge0:v_j\ge1-\varepsilon\pm\xi/2\}$. Then
\[
 \tau_{\varepsilon+\xi}-h\le (j_--1)h
 \le\tau_\varepsilon\le j_+h\le\tau_{\varepsilon-\xi}+h .
\]
Indeed, $\sqrt{\Delta(X)}$ is a Lipschitz constant for $p$ by the proof
of Theorem~\ref{thm:effective-pgst-time}. Round $\tau_\varepsilon$ and
$\tau_{\varepsilon-\xi}$ up to mesh points to get the second and
fourth inequalities. The others follow from $v_{j_\pm}$.

The interval need not shrink to a point. In $K_2\mathbin{\square}K_{2,8}$
take $(0,v),(1,v)$ with $v$ in the part of order two. The return
amplitude at $v$ is $(1+\cos4t)/2$. Hence, for $x=\sin^2t$,
\[
 p=x(1-2x)^4,\qquad \frac{dp}{dx}=(1-2x)^3(1-10x).
\]
There is PST at $\pi/2$. The first contact with $128/3125$ occurs at
$\arcsin(1/\sqrt{10})$, whereas $p(t)>128/3125$ requires $t>\pi/4$.
\end{remark}

\begin{example}\label{ex:arrival44}
Add one edge in each part of $K_{4,4}$. For the two edges and
the two uncovered pairs together, we have
\begin{equation}\label{eq:arrival44}
 6.08230054024287<\tau_{1/10}<6.08230054024288 .
\end{equation}
Denote the endpoints by $l,r$. On taking sums and differences of
corresponding classes in the two parts, the quotient splits into
\[
 Q_+=\begin{pmatrix}3&2\\2&2\end{pmatrix},\qquad
 Q_-=\begin{pmatrix}-1&-2\\-2&-2\end{pmatrix}.
\]
Put $D=\sqrt{17}$, $q=\cos(2t)$, $C=\cos(Dt/2)$ and $S=D^{-1}\sin(Dt/2)$.
For $Q=Q_\pm$ we have
\[
 e^{itQ}=e^{it\tr(Q)/2}\bigl(CI+iS(2Q-\tr(Q)I)\bigr).
\]
Thus the probabilities for a matching edge and an uncovered pair are, respectively,
\[
 4p_M=|qe^{3it/2}(C+iS)-1|^2,\qquad
 4p_U=|qe^{it/2}(C-iS)-1|^2 .
\]
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{scope}[x=1.24cm,y=3.2cm]
\draw[->] (0,0)--(6.65,0) node[right] {$t$};
\draw[->] (0,0)--(0,1.08);
\foreach \x in {0,1,...,6} \draw (\x,0)--++(0,-.025) node[below] {$\x$};
\foreach \y in {0.5,0.9,1} \draw (0,\y)--++(-.05,0) node[left] {$\y$};
\draw[gray,densely dotted] (0,.9)--(6.45,.9);
\draw[blue!60!black,thick] plot coordinates {
 (0.00000000,0.00000000) (0.02433460,0.00059229) (0.04866920,0.00237048) (0.07300380,0.00533811)
 (0.09733840,0.00949959) (0.12167300,0.01485812) (0.14600760,0.02141285) (0.17034221,0.02915564)
 (0.19467681,0.03806742) (0.21901141,0.04811446) (0.24334601,0.05924491) (0.26768061,0.07138552)
 (0.29201521,0.08443922) (0.31634981,0.09828330) (0.34068441,0.11276878) (0.36501901,0.12772087)
 (0.38935361,0.14294064) (0.41368821,0.15820811) (0.43802281,0.17328648) (0.46235741,0.18792768)
 (0.48669202,0.20187895) (0.51102662,0.21489029) (0.53536122,0.22672267) (0.55969582,0.23715645)
 (0.58403042,0.24600007) (0.60836502,0.25309835) (0.63269962,0.25834022) (0.65703422,0.26166563)
 (0.68136882,0.26307110) (0.70570342,0.26261389) (0.73003802,0.26041430) (0.75437262,0.25665618)
 (0.77870722,0.25158529) (0.80304183,0.24550562) (0.82737643,0.23877363) (0.85171103,0.23179051)
 (0.87604563,0.22499262) (0.90038023,0.21884038) (0.92471483,0.21380590) (0.94904943,0.21035963)
 (0.97338403,0.20895662) (0.99771863,0.21002253) (1.02205323,0.21394009) (1.04638783,0.22103632)
 (1.07072243,0.23157089) (1.09505703,0.24572618) (1.11939163,0.26359917) (1.14372624,0.28519566)
 (1.16806084,0.31042689) (1.19239544,0.33910877) (1.21673004,0.37096379) (1.24106464,0.40562560)
 (1.26539924,0.44264614) (1.28973384,0.48150505) (1.31406844,0.52162135) (1.33840304,0.56236672)
 (1.36273764,0.60308035) (1.38707224,0.64308458) (1.41140684,0.68170123) (1.43574144,0.71826782)
 (1.46007605,0.75215345) (1.48441065,0.78277374) (1.50874525,0.80960451) (1.53307985,0.83219375)
 (1.55741445,0.85017154) (1.58174905,0.86325782) (1.60608365,0.87126761) (1.63041825,0.87411375)
 (1.65475285,0.87180708) (1.67908745,0.86445410) (1.70342205,0.85225233) (1.72775665,0.83548345)
 (1.75209125,0.81450460) (1.77642586,0.78973814) (1.80076046,0.76166019) (1.82509506,0.73078834)
 (1.84942966,0.69766895) (1.87376426,0.66286443) (1.89809886,0.62694087) (1.92243346,0.59045634)
 (1.94676806,0.55395015) (1.97110266,0.51793343) (1.99543726,0.48288111) (2.01977186,0.44922547)
 (2.04410646,0.41735132) (2.06844106,0.38759291) (2.09277567,0.36023232) (2.11711027,0.33549945)
 (2.14144487,0.31357324) (2.16577947,0.29458405) (2.19011407,0.27861696) (2.21444867,0.26571562)
 (2.23878327,0.25588660) (2.26311787,0.24910378) (2.28745247,0.24531268) (2.31178707,0.24443445)
 (2.33612167,0.24636942) (2.36045627,0.25100000) (2.38479087,0.25819287) (2.40912548,0.26780042)
 (2.43346008,0.27966154) (2.45779468,0.29360165) (2.48212928,0.30943222) (2.50646388,0.32694992)
 (2.53079848,0.34593545) (2.55513308,0.36615242) (2.57946768,0.38734632) (2.60380228,0.40924396)
 (2.62813688,0.43155337) (2.65247148,0.45396455) (2.67680608,0.47615104) (2.70114068,0.49777255)
 (2.72547529,0.51847854) (2.74980989,0.53791298) (2.77414449,0.55571999) (2.79847909,0.57155049)
 (2.82281369,0.58506955) (2.84714829,0.59596425) (2.87148289,0.60395193) (2.89581749,0.60878839)
 (2.92015209,0.61027586) (2.94448669,0.60827038) (2.96882129,0.60268829) (2.99315589,0.59351154)
 (3.01749049,0.58079160) (3.04182510,0.56465157) (3.06615970,0.54528664) (3.09049430,0.52296236)
 (3.11482890,0.49801104) (3.13916350,0.47082606) (3.16349810,0.44185425) (3.18783270,0.41158647)
 (3.21216730,0.38054668) (3.23650190,0.34927966) (3.26083650,0.31833784) (3.28517110,0.28826749)
 (3.30950570,0.25959481) (3.33384030,0.23281224) (3.35817490,0.20836544) (3.38250951,0.18664141)
 (3.40684411,0.16795803) (3.43117871,0.15255547) (3.45551331,0.14058968) (3.47984791,0.13212830)
 (3.50418251,0.12714893) (3.52851711,0.12554011) (3.55285171,0.12710479) (3.57718631,0.13156627)
 (3.60152091,0.13857651) (3.62585551,0.14772645) (3.65019011,0.15855804) (3.67452471,0.17057774)
 (3.69885932,0.18327092) (3.72319392,0.19611680) (3.74752852,0.20860340) (3.77186312,0.22024214)
 (3.79619772,0.23058159) (3.82053232,0.23921987) (3.84486692,0.24581551) (3.86920152,0.25009626)
 (3.89353612,0.25186580) (3.91787072,0.25100796) (3.94220532,0.24748851) (3.96653992,0.24135451)
 (3.99087452,0.23273115) (4.01520913,0.22181641) (4.03954373,0.20887359) (4.06387833,0.19422211)
 (4.08821293,0.17822687) (4.11254753,0.16128655) (4.13688213,0.14382123) (4.16121673,0.12625979)
 (4.18555133,0.10902745) (4.20988593,0.09253390) (4.23422053,0.07716228) (4.25855513,0.06325946)
 (4.28288973,0.05112781) (4.30722433,0.04101867) (4.33155894,0.03312767) (4.35589354,0.02759197)
 (4.38022814,0.02448942) (4.40456274,0.02383959) (4.42889734,0.02560648) (4.45323194,0.02970278)
 (4.47756654,0.03599544) (4.50190114,0.04431226) (4.52623574,0.05444918) (4.55057034,0.06617803)
 (4.57490494,0.07925436) (4.59923954,0.09342513) (4.62357414,0.10843587) (4.64790875,0.12403726)
 (4.67224335,0.13999069) (4.69657795,0.15607290) (4.72091255,0.17207943) (4.74524715,0.18782692)
 (4.76958175,0.20315432) (4.79391635,0.21792293) (4.81825095,0.23201554) (4.84258555,0.24533483)
 (4.86692015,0.25780105) (4.89125475,0.26934938) (4.91558935,0.27992714) (4.93992395,0.28949097)
 (4.96425856,0.29800438) (4.98859316,0.30543570) (5.01292776,0.31175664) (5.03726236,0.31694164)
 (5.06159696,0.32096799) (5.08593156,0.32381687) (5.11026616,0.32547512) (5.13460076,0.32593783)
 (5.15893536,0.32521155) (5.18326996,0.32331791) (5.20760456,0.32029760) (5.23193916,0.31621430)
 (5.25627376,0.31115842) (5.28060837,0.30525038) (5.30494297,0.29864319) (5.32927757,0.29152406)
 (5.35361217,0.28411490) (5.37794677,0.27667144) (5.40228137,0.26948102) (5.42661597,0.26285882)
 (5.45095057,0.25714261) (5.47528517,0.25268612) (5.49961977,0.24985104) (5.52395437,0.24899793)
 (5.54828897,0.25047623) (5.57262357,0.25461373) (5.59695817,0.26170568) (5.62129278,0.27200409)
 (5.64562738,0.28570740) (5.66996198,0.30295105) (5.69429658,0.32379922) (5.71863118,0.34823814)
 (5.74296578,0.37617115) (5.76730038,0.40741597) (5.79163498,0.44170413) (5.81596958,0.47868283)
 (5.84030418,0.51791928) (5.86463878,0.55890734) (5.88897338,0.60107656) (5.91330798,0.64380316)
 (5.93764259,0.68642300) (5.96197719,0.72824589) (5.98631179,0.76857111) (6.01064639,0.80670357)
 (6.03498099,0.84197016) (6.05931559,0.87373591) (6.08365019,0.90141940) (6.10798479,0.92450698)
 (6.13231939,0.94256542) (6.15665399,0.95525260) (6.18098859,0.96232589) (6.20532319,0.96364799)
 (6.22965779,0.95919016) (6.25399240,0.94903254) (6.27832700,0.93336178) (6.30266160,0.91246594)
 (6.32699620,0.88672686) (6.35133080,0.85661024) (6.37566540,0.82265377) (6.40000000,0.78545367)
};
\draw[black,thick,dashed] plot coordinates {
 (0.00000000,0.00000000) (0.02433460,0.00000140) (0.04866920,0.00002230) (0.07300380,0.00011198)
 (0.09733840,0.00034993) (0.12167300,0.00084198) (0.14600760,0.00171512) (0.17034221,0.00311118)
 (0.19467681,0.00517972) (0.21901141,0.00807034) (0.24334601,0.01192471) (0.26768061,0.01686878)
 (0.29201521,0.02300537) (0.31634981,0.03040750) (0.34068441,0.03911280) (0.36501901,0.04911912)
 (0.38935361,0.06038169) (0.41368821,0.07281187) (0.43802281,0.08627760) (0.46235741,0.10060560)
 (0.48669202,0.11558514) (0.51102662,0.13097348) (0.53536122,0.14650256) (0.55969582,0.16188689)
 (0.58403042,0.17683219) (0.60836502,0.19104470) (0.63269962,0.20424052) (0.65703422,0.21615490)
 (0.68136882,0.22655099) (0.70570342,0.23522773) (0.73003802,0.24202666) (0.75437262,0.24683729)
 (0.77870722,0.24960089) (0.80304183,0.25031255) (0.82737643,0.24902136) (0.85171103,0.24582883)
 (0.87604563,0.24088544) (0.90038023,0.23438555) (0.92471483,0.22656085) (0.94904943,0.21767255)
 (0.97338403,0.20800260) (0.99771863,0.19784425) (1.02205323,0.18749240) (1.04638783,0.17723394)
 (1.07072243,0.16733850) (1.09505703,0.15804999) (1.11939163,0.14957916) (1.14372624,0.14209752)
 (1.16806084,0.13573272) (1.19239544,0.13056571) (1.21673004,0.12662956) (1.24106464,0.12391021)
 (1.26539924,0.12234883) (1.28973384,0.12184596) (1.31406844,0.12226701) (1.33840304,0.12344901)
 (1.36273764,0.12520839) (1.38707224,0.12734931) (1.41140684,0.12967235) (1.43574144,0.13198320)
 (1.46007605,0.13410092) (1.48441065,0.13586559) (1.50874525,0.13714486) (1.53307985,0.13783942)
 (1.55741445,0.13788687) (1.58174905,0.13726413) (1.60608365,0.13598813) (1.63041825,0.13411482)
 (1.65475285,0.13173659) (1.67908745,0.12897814) (1.70342205,0.12599105) (1.72775665,0.12294721)
 (1.75209125,0.12003149) (1.77642586,0.11743376) (1.80076046,0.11534085) (1.82509506,0.11392853)
 (1.84942966,0.11335400) (1.87376426,0.11374912) (1.89809886,0.11521470) (1.92243346,0.11781604)
 (1.94676806,0.12157992) (1.97110266,0.12649323) (1.99543726,0.13250315) (2.01977186,0.13951905)
 (2.04410646,0.14741590) (2.06844106,0.15603911) (2.09277567,0.16521067) (2.11711027,0.17473620)
 (2.14144487,0.18441277) (2.16577947,0.19403709) (2.19011407,0.20341380) (2.21444867,0.21236345)
 (2.23878327,0.22072991) (2.26311787,0.22838689) (2.28745247,0.23524328) (2.31178707,0.24124709)
 (2.33612167,0.24638787) (2.36045627,0.25069738) (2.38479087,0.25424863) (2.40912548,0.25715311)
 (2.43346008,0.25955657) (2.45779468,0.26163318) (2.48212928,0.26357852) (2.50646388,0.26560165)
 (2.53079848,0.26791636) (2.55513308,0.27073220) (2.57946768,0.27424543) (2.60380228,0.27863032)
 (2.62813688,0.28403117) (2.65247148,0.29055533) (2.67680608,0.29826742) (2.70114068,0.30718515)
 (2.72547529,0.31727680) (2.74980989,0.32846044) (2.77414449,0.34060509) (2.79847909,0.35353366)
 (2.82281369,0.36702754) (2.84714829,0.38083293) (2.87148289,0.39466836) (2.89581749,0.40823343)
 (2.92015209,0.42121821) (2.94448669,0.43331322) (2.96882129,0.44421934) (2.99315589,0.45365761)
 (3.01749049,0.46137828) (3.04182510,0.46716900) (3.06615970,0.47086176) (3.09049430,0.47233832)
 (3.11482890,0.47153401) (3.13916350,0.46843977) (3.16349810,0.46310232) (3.18783270,0.45562245)
 (3.21216730,0.44615166) (3.23650190,0.43488709) (3.26083650,0.42206511) (3.28517110,0.40795374)
 (3.30950570,0.39284416) (3.33384030,0.37704174) (3.35817490,0.36085682) (3.38250951,0.34459572)
 (3.40684411,0.32855208) (3.43117871,0.31299910) (3.45551331,0.29818281) (3.47984791,0.28431659)
 (3.50418251,0.27157718) (3.52851711,0.26010228) (3.55285171,0.24998976) (3.57718631,0.24129849)
 (3.60152091,0.23405066) (3.62585551,0.22823560) (3.65019011,0.22381469) (3.67452471,0.22072724)
 (3.69885932,0.21889709) (3.72319392,0.21823954) (3.74752852,0.21866828) (3.77186312,0.22010218)
 (3.79619772,0.22247130) (3.82053232,0.22572226) (3.84486692,0.22982229) (3.86920152,0.23476218)
 (3.89353612,0.24055759) (3.91787072,0.24724905) (3.94220532,0.25490019) (3.96653992,0.26359470)
 (3.99087452,0.27343178) (4.01520913,0.28452041) (4.03954373,0.29697269) (4.06387833,0.31089648)
 (4.08821293,0.32638757) (4.11254753,0.34352187) (4.13688213,0.36234780) (4.16121673,0.38287933)
 (4.18555133,0.40508990) (4.20988593,0.42890754) (4.23422053,0.45421146) (4.25855513,0.48083019)
 (4.28288973,0.50854162) (4.30722433,0.53707469) (4.33155894,0.56611308) (4.35589354,0.59530051)
 (4.38022814,0.62424776) (4.40456274,0.65254104) (4.42889734,0.67975159) (4.45323194,0.70544602)
 (4.47756654,0.72919731) (4.50190114,0.75059586) (4.52623574,0.76926044) (4.55057034,0.78484844)
 (4.57490494,0.79706530) (4.59923954,0.80567268) (4.62357414,0.81049512) (4.64790875,0.81142492)
 (4.67224335,0.80842521) (4.69657795,0.80153095) (4.72091255,0.79084800) (4.74524715,0.77655012)
 (4.76958175,0.75887422) (4.79391635,0.73811385) (4.81825095,0.71461128) (4.84258555,0.68874847)
 (4.86692015,0.66093708) (4.89125475,0.63160812) (4.91558935,0.60120138) (4.93992395,0.57015509)
 (4.96425856,0.53889618) (4.98859316,0.50783136) (5.01292776,0.47733937) (5.03726236,0.44776464)
 (5.06159696,0.41941238) (5.08593156,0.39254542) (5.11026616,0.36738269) (5.13460076,0.34409935)
 (5.15893536,0.32282847) (5.18326996,0.30366414) (5.20760456,0.28666578) (5.23193916,0.27186336)
 (5.25627376,0.25926336) (5.28060837,0.24885502) (5.30494297,0.24061670) (5.32927757,0.23452187)
 (5.35361217,0.23054471) (5.37794677,0.22866471) (5.40228137,0.22887033) (5.42661597,0.23116140)
 (5.45095057,0.23555020) (5.47528517,0.24206109) (5.49961977,0.25072876) (5.52395437,0.26159521)
 (5.54828897,0.27470544) (5.57262357,0.29010219) (5.59695817,0.30781988) (5.62129278,0.32787808)
 (5.64562738,0.35027473) (5.66996198,0.37497952) (5.69429658,0.40192770) (5.71863118,0.43101465)
 (5.74296578,0.46209146) (5.76730038,0.49496186) (5.79163498,0.52938058) (5.81596958,0.56505342)
 (5.84030418,0.60163905) (5.86463878,0.63875259) (5.88897338,0.67597088) (5.91330798,0.71283941)
 (5.93764259,0.74888070) (5.96197719,0.78360386) (5.98631179,0.81651507) (6.01064639,0.84712875)
 (6.03498099,0.87497888) (6.05931559,0.89963030) (6.08365019,0.92068945) (6.10798479,0.93781435)
 (6.13231939,0.95072337) (6.15665399,0.95920253) (6.18098859,0.96311111) (6.20532319,0.96238536)
 (6.22965779,0.95704013) (6.25399240,0.94716850) (6.27832700,0.93293930) (6.30266160,0.91459259)
 (6.32699620,0.89243341) (6.35133080,0.86682385) (6.37566540,0.83817381) (6.40000000,0.80693065)
};
\draw[gray] (6.08230054,0)--(6.08230054,.9);
\fill (6.08230054,.9) circle (1.35pt);
\end{scope}
\begin{scope}[shift={(9.6cm,0)},x=38cm,y=26cm]
\draw[->] (0,0)--(.111,0) node[right] {$t$};
\draw[->] (0,0)--(0,.130);
\foreach \x/\u in {0/6.04,.04/6.08,.08/6.12}
 \draw (\x,0)--++(0,-.003) node[below] {$\u$};
\foreach \y/\v in {.01/0.85,.06/0.90,.11/0.95}
 \draw (0,\y)--++(-.002,0) node[left] {$\v$};
\draw[gray,densely dotted] (0,.06)--(.103,.06);
\draw[blue!60!black,thick] plot coordinates {
 (0.00000000,0.00882843) (0.00166667,0.01107197) (0.00333333,0.01329828) (0.00500000,0.01550718)
 (0.00666667,0.01769848) (0.00833333,0.01987199) (0.01000000,0.02202752) (0.01166667,0.02416489)
 (0.01333333,0.02628391) (0.01500000,0.02838440) (0.01666667,0.03046618) (0.01833333,0.03252906)
 (0.02000000,0.03457288) (0.02166667,0.03659744) (0.02333333,0.03860258) (0.02500000,0.04058813)
 (0.02666667,0.04255390) (0.02833333,0.04449973) (0.03000000,0.04642545) (0.03166667,0.04833089)
 (0.03333333,0.05021589) (0.03500000,0.05208028) (0.03666667,0.05392389) (0.03833333,0.05574658)
 (0.04000000,0.05754817) (0.04166667,0.05932850) (0.04333333,0.06108744) (0.04500000,0.06282481)
 (0.04666667,0.06454047) (0.04833333,0.06623426) (0.05000000,0.06790604) (0.05166667,0.06955566)
 (0.05333333,0.07118298) (0.05500000,0.07278785) (0.05666667,0.07437012) (0.05833333,0.07592967)
 (0.06000000,0.07746635) (0.06166667,0.07898003) (0.06333333,0.08047057) (0.06500000,0.08193784)
 (0.06666667,0.08338171) (0.06833333,0.08480206) (0.07000000,0.08619875) (0.07166667,0.08757167)
 (0.07333333,0.08892069) (0.07500000,0.09024569) (0.07666667,0.09154655) (0.07833333,0.09282317)
 (0.08000000,0.09407542) (0.08166667,0.09530319) (0.08333333,0.09650637) (0.08500000,0.09768487)
 (0.08666667,0.09883856) (0.08833333,0.09996735) (0.09000000,0.10107114) (0.09166667,0.10214983)
 (0.09333333,0.10320332) (0.09500000,0.10423152) (0.09666667,0.10523434) (0.09833333,0.10621169)
 (0.10000000,0.10716347)
};
\draw[black,thick,dashed] plot coordinates {
 (0.00000000,0.04033870) (0.00166667,0.04208779) (0.00333333,0.04382133) (0.00500000,0.04553919)
 (0.00666667,0.04724124) (0.00833333,0.04892735) (0.01000000,0.05059740) (0.01166667,0.05225126)
 (0.01333333,0.05388881) (0.01500000,0.05550992) (0.01666667,0.05711447) (0.01833333,0.05870234)
 (0.02000000,0.06027341) (0.02166667,0.06182756) (0.02333333,0.06336467) (0.02500000,0.06488463)
 (0.02666667,0.06638732) (0.02833333,0.06787263) (0.03000000,0.06934044) (0.03166667,0.07079064)
 (0.03333333,0.07222312) (0.03500000,0.07363777) (0.03666667,0.07503448) (0.03833333,0.07641315)
 (0.04000000,0.07777367) (0.04166667,0.07911593) (0.04333333,0.08043984) (0.04500000,0.08174529)
 (0.04666667,0.08303217) (0.04833333,0.08430040) (0.05000000,0.08554988) (0.05166667,0.08678050)
 (0.05333333,0.08799217) (0.05500000,0.08918480) (0.05666667,0.09035830) (0.05833333,0.09151257)
 (0.06000000,0.09264753) (0.06166667,0.09376309) (0.06333333,0.09485916) (0.06500000,0.09593565)
 (0.06666667,0.09699250) (0.06833333,0.09802960) (0.07000000,0.09904688) (0.07166667,0.10004427)
 (0.07333333,0.10102167) (0.07500000,0.10197903) (0.07666667,0.10291626) (0.07833333,0.10383330)
 (0.08000000,0.10473006) (0.08166667,0.10560648) (0.08333333,0.10646249) (0.08500000,0.10729802)
 (0.08666667,0.10811302) (0.08833333,0.10890741) (0.09000000,0.10968113) (0.09166667,0.11043413)
 (0.09333333,0.11116634) (0.09500000,0.11187771) (0.09666667,0.11256818) (0.09833333,0.11323770)
 (0.10000000,0.11388621)
};
\draw[gray] (.04230054,0)--(.04230054,.07962161);
\fill[blue!60!black] (.04230054,.06) circle (1.5pt);
\draw[fill=white] (.04230054,.07962161) circle (1.5pt);
\node[anchor=south east,inner sep=1.7pt] at (.04230054,.081) {$\tau_{1/10}$};
\end{scope}
\end{tikzpicture}
\caption{At $\tau_{1/10}$ the two matching edges (solid) reach $0.9$.
The two uncovered pairs (dashed) are already above $0.9$.}\label{fig:hit}
\end{figure}

If $p_U\ge0.9$, then $|q|\ge2\sqrt{0.9}-1>\cos(0.46)$.
Thus for $0\le t\le r$ we need only consider
$|t-j\pi/2|\le0.23$, $0\le j\le4$. Put $a=\Re(qe^{it/2}(C-iS))$.
For $j=0$ we have $a\ge0$. For $1\le j\le3$,
\[
 a^2\le\cos^2(t/2)+\tfrac1{17}\sin^2(t/2)
 \le(9+8\sin 0.23)/17<0.64 .
\]
Hence $4p_U\le2-2a<3.6$ in these four intervals.

On $[2\pi-0.23,r]$ put $w=\pi-t/2$ and $v=4\pi-Dt/2$.
Then $0<w\le0.115$, $0<v<0.09$, and
\[
\begin{aligned}
 4p_M&=1+q^2(1-\tfrac{16}{17}\sin^2 v)
      +2q(\cos(3w)\cos v-D^{-1}\sin(3w)\sin v),\\
 p_U-p_M&=q\sin(2w)(\sin w\cos v+D^{-1}\cos w\sin v)>0 .
\end{aligned}
\]
Both brackets in $4p_M$ are positive since $3w+v<\pi/2$. As $w,v$
decrease, $q=\cos(4w)$ and these two brackets increase. Hence $p_M$ is strictly
increasing. At the endpoints we obtain
\[
\begin{aligned}
 -5.754&<10^{15}(p_M(l)-0.9)<-5.753,\\
  4.815&<10^{15}(p_M(r)-0.9)< 4.816 .
\end{aligned}
\]
To verify these inequalities, first note that
$0<D-4.123105625617660549821409<10^{-24}$ by squaring.
In $\pi=16\arctan(1/5)-4\arctan(1/239)$ take $17$ terms of each
series with the next term as error bound. For $4w,3w,v<1/2$ the
Taylor error through degree $20$ is at most $2^{-21}/21!$.
This proves \eqref{eq:arrival44}.
\end{example}

\appendix

\section{Laplacian state transfer in blow-ups of paths}
\label{sec:pa-paths}

Let $u_0,u_1$ be the two copies of $u$ in $G^{(2)}$.
We use the following form of the arithmetic criterion for Laplacian
pretty good state transfer. It is the criterion in
\cite[Theorem~3(4)]{MPK2025}, obtained from the general twin-vertex
criterion in \cite[Theorem~13]{KMP2023}. We include its short derivation
to fix the time scaling.

\begin{proposition}\label{prop:pa-parity}
Let $u$ be a vertex of a graph $G$, and let $d_u$ be its degree.
There is Laplacian pretty good state transfer between $u_0$ and $u_1$
in $G^{(2)}$ if and only if, for every family of integers
$(c_\lambda)_{\lambda\in\Sigma_u^L(G)}$,
\begin{equation}\label{eq:pa-parity}
 \sum_{\lambda\in\Sigma_u^L(G)}c_\lambda(\lambda-d_u)=0
 \quad\Longrightarrow\quad
 \sum_{\lambda\in\Sigma_u^L(G)}c_\lambda\in2\mathbb Z.
\end{equation}
If $d_u>0$ and there is Laplacian perfect state transfer between the
two copies, then $\Sigma_u^L(G)\subseteq\mathbb Z$.
\end{proposition}

\begin{proof}
The decomposition \eqref{eq:laplacian-decomposition}, together with
$L(G^{(2)})\one=0$, shows that every transfer phase is $1$ and that
LPGST is equivalent to
\begin{equation}\label{eq:pa-phases}
e^{2it_j\lambda}\to1\quad(\lambda\in\Sigma_u^L(G)),
\qquad e^{2it_jd_u}\to-1.
\end{equation}
Since $0$ belongs to the support, these conditions are equivalent to
$e^{2it_j(\lambda-d_u)}\to-1$ for every supported $\lambda$.
Proposition~\ref{prop:twin-parity}, or Kronecker's theorem directly,
gives \eqref{eq:pa-parity}. For LPST with $d_u>0$,
$2td_u=(2r+1)\pi$ and $2t\lambda\in2\pi\mathbb Z$.
Thus every supported $\lambda$ is rational and hence integral.
\end{proof}

\begin{remark}\label{rem:pa-time}
The almost-periodicity condition in \eqref{eq:pa-phases} concerns
the original graph at times $2t_r$. In the perfect-transfer case,
periodicity is required at time $2t$. This corrects the time scaling in
\cite[Theorems~3(3) and~4(3)]{MPK2025}.
Also, if $d_u\in\Sigma_u^L(G)$, taking $c_{d_u}=1$ and all other
coefficients zero violates \eqref{eq:pa-parity}. Thus the strong
cospectrality obstruction is already contained in this criterion.
\end{remark}

We label the vertices of the path $P_m$ consecutively by
$1,\ldots,m$. Its Laplacian eigenvalues are
\begin{equation}\label{eq:pa-path-spectrum}
 \lambda_j=2-2\cos\frac{j\pi}{m},\qquad 0\le j\le m-1.
\end{equation}
An eigenvector for $\lambda_j$ has $u$-coordinate proportional to
$\cos((2u-1)j\pi/(2m))$. Consequently,
\begin{equation}\label{eq:pa-path-support}
 \lambda_j\in\Sigma_u^L(P_m)
 \quad\Longleftrightarrow\quad
 (2u-1)j\not\equiv m\pmod{2m}.
\end{equation}
In particular, both endpoints have full eigenvalue support.

\begin{theorem}\label{thm:pa-paths}
Let $m\ge2$. There is Laplacian pretty good state transfer in
$P_m^{(2)}$ between distinct vertices if and only if $m=2^a$ for
some $a\ge1$. In that case the transfer pairs are precisely the
two copies of each endpoint of $P_m$. There is Laplacian perfect
state transfer if and only if $m=2$. Its minimum transfer time is
$\pi/2$.
\end{theorem}

\begin{proof}
Copies of different original vertices have transition amplitude
\[
 \frac12\bigl(e^{2itL(P_m)}\bigr)_{u,v},\qquad u\ne v,
\]
whose absolute value is at most $1/2$. It therefore suffices to
consider the two copies of one vertex.

First let $u$ be an endpoint, so that $d_u=1$. Suppose an odd prime
$p$ divides $m$. The sum of the $p$th roots of unity gives
\[
 \sum_{r=1}^{(p-1)/2}\cos\frac{2r\pi}{p}=-\frac12,
 \qquad
 \sum_{r=1}^{(p-1)/2}\lambda_{2mr/p}=p.
\]
Take
\[
 c_0=\frac{p+1}{2},\qquad c_{2mr/p}=1
 \quad\left(1\le r\le\frac{p-1}{2}\right),
\]
with all other coefficients zero. Then
\[
 \sum_{j=0}^{m-1}c_j(\lambda_j-1)
 =-\frac{p+1}{2}+p-\frac{p-1}{2}=0,
 \qquad \sum_{j=0}^{m-1}c_j=p.
\]
This violates Proposition~\ref{prop:pa-parity}. Hence $m$ must be a
power of two.

Conversely, let $m=2^a$ and put $\zeta=e^{i\pi/m}$. The minimal
polynomial of $\zeta$ is $x^m+1$, so
$1,\zeta,\ldots,\zeta^{m-1}$ are linearly independent over
$\mathbb Q$. Suppose
\[
 \sum_{j=0}^{m-1}c_j(\lambda_j-1)=0,
 \qquad C=\sum_{j=0}^{m-1}c_j.
\]
Using $\zeta^{-j}=-\zeta^{m-j}$ for $1\le j<m$, we obtain
\[
 C=\sum_{j=0}^{m-1}c_j(\zeta^j+\zeta^{-j})
 =2c_0+\sum_{j=1}^{m-1}(c_j-c_{m-j})\zeta^j.
\]
Linear independence implies $C=2c_0$. Proposition~\ref{prop:pa-parity}
therefore gives pretty good state transfer at each endpoint pair.

It remains to exclude internal vertices. Let $1<u<m$, so $d_u=2$.
If $m$ is even, then $\lambda_{m/2}=2$, and
\[
 \cos\frac{(2u-1)\pi}{4}\ne0.
\]
Thus $d_u\in\Sigma_u^L(P_m)$, and
Remark~\ref{rem:pa-time} applies. If $m$ is odd, every even index
$j\in\{2,4,\ldots,m-1\}$ belongs to the support in
\eqref{eq:pa-path-support}, since $(2u-1)j$ is even whereas $m$ is
odd. Moreover,
\[
 \sum_{r=1}^{(m-1)/2}\lambda_{2r}=m.
\]
Set $c_0=1$ and $c_{2r}=2$ for $1\le r\le(m-1)/2$, with all other
coefficients zero. Then
\[
 \sum_jc_j(\lambda_j-2)=-2+2\bigl(m-(m-1)\bigr)=0,
 \qquad \sum_jc_j=m.
\]
Again Proposition~\ref{prop:pa-parity} excludes pretty good state
transfer.

Finally, for $m\ge4$ the endpoint support contains the eigenvalue
$0<\lambda_1<1$. It cannot be an integer, so perfect state transfer
is impossible by Proposition~\ref{prop:pa-parity}. For $m=2$,
$P_2^{(2)}=C_4$, and \eqref{eq:pa-phases} gives perfect state transfer
at $\pi/2$. The equation $e^{2it}=-1$ shows that this is the minimum
positive transfer time.
\end{proof}

\begin{remark}\label{rem:pa-correction}
Theorem~\ref{thm:pa-paths} corrects Theorem~8 in the arXiv version of \cite{MPK2025}.
For even $m\ge4$, the proposed endpoint obstruction in that proof
uses $c_1=c_{m-1}=1$ and $c_{m/2}=-1$. The corresponding expression is
\[
 (\lambda_1-1)+(\lambda_{m-1}-1)-(\lambda_{m/2}-1)=1,
\]
not zero. The support formula \eqref{eq:pa-path-support} also corrects
\cite[equation~(6)]{MPK2025}.
\end{remark}

\section{Double-star arithmetic}
\label{sec:ds-double-stars}

Let $S_{k,l}$ be obtained from an edge by attaching $k$ leaves to
one endpoint $v$ and $l$ leaves to the other, where $k,l\ge1$.
We give a short arithmetic reformulation of
\cite[Theorem~9]{MPK2025}. On the subspace constant on each leaf set,
the Laplacian quotient is
\[
Q=\begin{pmatrix}
1&-\sqrt{k}&0&0\\
-\sqrt{k}&k+1&-1&0\\
0&-1&l+1&-\sqrt l\\
0&0&-\sqrt l&1
\end{pmatrix}.
\]
Its characteristic polynomial is $xp_{k,l}(x)$, where
\begin{equation}\label{eq:ds-cubic}
p_{k,l}(x)=x^3-(k+l+4)x^2+(kl+2k+2l+5)x-(k+l+2).
\end{equation}
The remaining eigenvectors have eigenvalue $1$ and are supported on
the leaf sets. Each centre supports all quotient eigenvalues, and
so does a leaf in a leaf set of size one. This follows successively
from the four quotient eigenvector equations and $p_{k,l}(1)=kl>0$.

\begin{lemma}\label{lem:ds-irreducible}
The polynomial $p_{k,l}$ is irreducible over $\mathbb Q$ exactly
when $k\ne l$.
\end{lemma}

\begin{proof}
For $k=l$,
\[
p_{k,k}(x)=(x-k-1)(x^2-(k+3)x+2).
\]
For $k<l$, direct substitution gives
\[
\begin{array}{c|rrrrrr}
x&0&1&k+1&k+2&l+2&l+3\\ \hline
p_{k,l}(x)&-(k+l+2)&kl&k(l-k)&-l&-k&(l+4)(l-k)+4.
\end{array}
\]
Thus the three roots lie in $(0,1)$, $(k+1,k+2)$ and $(l+2,l+3)$.
There is no integer root, proving irreducibility of the monic cubic.
\end{proof}

\begin{lemma}\label{lem:cubic-relations}
If $\alpha,\beta,\gamma$ are the real roots of an irreducible cubic
over $\mathbb Q$ and $a\alpha+b\beta+c\gamma\in\mathbb Q$ for
$a,b,c\in\mathbb Q$, then $a=b=c$.
\end{lemma}

\begin{proof}
The Galois group contains a $3$-cycle. Applying it twice and subtracting
the three equalities gives a homogeneous system for
$\alpha-\gamma,\beta-\gamma$ with determinant
\[
a^2+b^2+c^2-ab-bc-ca
=\tfrac12\bigl((a-b)^2+(b-c)^2+(c-a)^2\bigr).
\]
Unequal coefficients would force all three roots to coincide.
\end{proof}

\begin{proposition}\label{thm:ds-classification}
The two copies of the centre of degree $k+1$ in $S_{k,l}^{(2)}$
have LPGST exactly when
\[
k\ne l,\qquad \nu_2(k+1)=\nu_2(l+3).
\]
For a leaf adjacent to the centre of degree $l+1$, its two copies
have LPGST exactly when $l=1$ and $k$ is odd. Interchange $k,l$ for
the other centre and leaf set. Every occurrence is proper LPGST.
\end{proposition}

\begin{proof}
For $k=l$, the centre degree $k+1$ belongs to its support, excluding
LPGST by Proposition~\ref{prop:pa-parity}. For $k\ne l$, let
$\lambda_1,\lambda_2,\lambda_3$ be the cubic roots, $d=k+1$,
$T=k+l+4$, and $g=\gcd(d,T)$. A relation in that proposition is
\[
-c_0d+\sum_{i=1}^3c_i(\lambda_i-d)=0.
\]
Putting $C=c_0+c_1+c_2+c_3$, Lemma~\ref{lem:cubic-relations}
gives $c_1=c_2=c_3=a$ and $dC=aT$. Hence all possibilities are
\[
a=(d/g)q,\qquad C=(T/g)q,\qquad q\in\mathbb Z.
\]
Every $C$ is even exactly when $\nu_2(T)>\nu_2(d)$, equivalently
$\nu_2(k+1)=\nu_2(l+3)$.

If $l\ge2$, the leaf has its degree $1$ in its support, excluding
transfer. For $l=1,k>1$, the same calculation uses $d=1,T=k+5$,
so the condition is that $k$ be odd. The case $k=l=1$ is the
endpoint case of $P_4$, covered by Theorem~\ref{thm:pa-paths}.
Each successful case has nonintegral support, so
Proposition~\ref{prop:pa-parity} excludes LPST.
\end{proof}

\section{Weakly Hadamard diagonalizable blow-ups}
\label{sec:whd}

The first question in \cite[Section~11]{MPK2025} asks when a blow-up of
a weakly Hadamard diagonalizable graph admits LPST. We give an explicit
criterion, including all transfer pairs and their minimum times, and
express it in terms of the zero sets of the diagonalizing columns.
The spectral criterion is a specialization of
\cite[Theorem~4]{MPK2025}. The integrality and neighbour-count identities
used below are established in \cite{MMP2025}. We include their elementary
proofs to make the dependence on the chosen eigenbasis precise.

A matrix $H\in\{0,1,-1\}^{m\times m}$ is a \emph{weak
Hadamard matrix} if $H^{\mathsf T}H$ is tridiagonal. A graph $G$ is
\emph{weakly Hadamard diagonalizable}, abbreviated WHD, if
\begin{equation}\label{whd:diagonalization}
 L(G)H=H\Lambda,
 \qquad H=[h_1,\ldots,h_m],
 \qquad \Lambda=\operatorname{diag}(\lambda_1,\ldots,\lambda_m)
\end{equation}
for a nonsingular weak Hadamard matrix $H$. The columns need not be
pairwise orthogonal.

\begin{lemma}\label{whd:integrality-support}
Suppose \eqref{whd:diagonalization} holds. Then each $\lambda_j$ is an
integer. For $v\in V(G)$, put
\[
 I_v(H)=\{j:h_j(v)\ne0\}.
\]
Then
\begin{equation}\label{whd:row-support}
 \Sigma_v^L(G)=\{\lambda_j:j\in I_v(H)\}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $r$ with $h_j(r)=\pm1$. Since $L(G)$ has integer entries,
\[
 \lambda_j=\frac{(L(G)h_j)_r}{h_j(r)}\in\mathbb Z.
\]
For a fixed eigenvalue $\lambda$, the columns $h_j$ with
$\lambda_j=\lambda$ form a basis of its eigenspace. The vector $e_v$ is
orthogonal to that eigenspace if and only if every such column has zero
$v$-coordinate. This is equivalent to $E_\lambda e_v=0$ and proves
\eqref{whd:row-support}.
\end{proof}

The blow-up operation also preserves WHD diagonalizability. The following
construction separates the constant and zero-sum subspaces of each fibre.

\begin{proposition}\label{whd:closure}
If $G$ is WHD, then $G^{(n)}$ is WHD for every positive integer $n$.
For $n\ge2$, let
\[
 C_n=[e_1-e_2,\ e_2-e_3,\ldots,e_{n-1}-e_n]
 \in\{0,1,-1\}^{n\times(n-1)}.
\]
In the vertex-first order, a weak Hadamard diagonalizer of $G^{(n)}$ is
\begin{equation}\label{whd:lifted-matrix}
 H_n=\left[\,H\otimes\one_n\ \middle|\ I_m\otimes C_n\,\right].
\end{equation}
Its corresponding diagonal matrix is
\begin{equation}\label{whd:lifted-spectrum}
 \operatorname{diag}\bigl(
 n\lambda_1,\ldots,n\lambda_m,
 nd_1I_{n-1},\ldots,nd_mI_{n-1}\bigr),
\end{equation}
where $d_v=\deg_G(v)$.
\end{proposition}

\begin{proof}
The assertion for $n=1$ is immediate. Suppose $n\ge2$. The first block
in \eqref{whd:lifted-matrix} spans the vectors constant on each fibre.
The second spans their orthogonal complement. Both blocks have full
column rank, so $H_n$ is nonsingular. Since $\one_n^{\mathsf T}C_n=0$,
\[
 H_n^{\mathsf T}H_n
 =\operatorname{diag}\bigl(
 nH^{\mathsf T}H,\ I_m\otimes(C_n^{\mathsf T}C_n)\bigr).
\]
The matrix $C_n^{\mathsf T}C_n$ is tridiagonal, with diagonal entries
$2$ and adjacent off-diagonal entries $-1$. Thus the displayed block
diagonal matrix is tridiagonal. Finally,
\[
 L(G^{(n)})(h_j\otimes\one_n)
 =n\lambda_j(h_j\otimes\one_n),
\]
whereas
\[
 L(G^{(n)})(e_v\otimes c)
 =nd_v(e_v\otimes c)
 \qquad(\one_n^{\mathsf T}c=0).
\]
These identities give \eqref{whd:lifted-spectrum}.
\end{proof}

We state the transfer criterion for all Laplacian integral graphs. Lemma~\ref{whd:integrality-support} then supplies the WHD case
without any orthogonality assumption on $H$.

\begin{theorem}\label{whd:transfer-criterion}
Let $G$ be a Laplacian integral graph and let $n\ge2$. The following hold.
\begin{enumerate}
\item If $n\ge3$, then $G^{(n)}$ has no LPGST between distinct vertices.
\item In $G^{(2)}$, transfer between distinct vertices can occur only
between the two copies of one nonisolated vertex. For $d_v>0$, these
copies admit LPST if and only if
\begin{equation}\label{whd:valuation-criterion}
 \nu_2(\lambda)>\nu_2(d_v)
 \quad\text{for every }
 \lambda\in\Sigma_v^L(G)\setminus\{0\}.
\end{equation}
Equivalently, with
\begin{equation}\label{whd:local-gcd}
 g_v=\gcd\bigl(\{d_v\}\cup\Sigma_v^L(G)\bigr),
\end{equation}
the integer $d_v/g_v$ is odd and every $\lambda/g_v$, for
$\lambda\in\Sigma_v^L(G)$, is even. When these conditions hold, the
transfer phase is $1$ and the positive transfer times are exactly
\begin{equation}\label{whd:transfer-times}
 t=\frac{(2k+1)\pi}{2g_v},\qquad k\in\mathbb Z_{\ge0}.
\end{equation}
\item For every $n\ge2$, LPGST in $G^{(n)}$ is equivalent to LPST.
\end{enumerate}
If $G$ is WHD with diagonalizer $H$, the support in these statements
is given explicitly by \eqref{whd:row-support}.
\end{theorem}

\begin{proof}
By \eqref{eq:laplacian-decomposition}, an entry between distinct
copies of $v$ has absolute value at most $2/n$, and an entry between
copies of distinct base vertices has absolute value at most $1/n$.
This proves (1) and excludes different-fibre pairs in (2).
Copies of an isolated vertex are themselves isolated and do not
admit transfer to another vertex.

Suppose $d_v>0$. Since the Laplacian annihilates the all-ones vector,
any transfer phase is $1$. On the constant and zero-sum subspaces of
the two-element fibre, \eqref{eq:laplacian-decomposition} shows that
LPST between its two vertices at time $t$ is equivalent to
\begin{equation}\label{whd:exact-phases}
 e^{2it\lambda}=1
 \quad(\lambda\in\Sigma_v^L(G)),
 \qquad e^{2itd_v}=-1.
\end{equation}
The second equation gives $2td_v=(2r+1)\pi$ for an integer $r$.
The first then yields
\[
 \frac{(2r+1)\lambda}{d_v}\in2\mathbb Z
 \quad(\lambda\in\Sigma_v^L(G)).
\]
As these quantities are integers, their $2$-adic valuations give
\eqref{whd:valuation-criterion}. Conversely, that condition says
exactly that $d_v/g_v$ is odd and every $\lambda/g_v$ is even.
Consequently every time in \eqref{whd:transfer-times} satisfies
\eqref{whd:exact-phases}.

To prove that these are all the times, choose integers $a$ and
$b_\lambda$ such that
\[
 g_v=ad_v+
 \sum_{\lambda\in\Sigma_v^L(G)}b_\lambda\lambda.
\]
After division by $g_v$, reduction modulo $2$ shows that $a$ is odd.
At any transfer time, \eqref{whd:exact-phases} therefore gives
$2tg_v\in\pi(2\mathbb Z+1)$. This proves (2), including the
minimum-time assertion.

Finally, the spectrum of $L(G^{(n)})$ is contained in
\[
 n\operatorname{Spec}(L(G))\ \cup\ \{nd_v:v\in V(G)\}
 \subseteq n\mathbb Z.
\]
Hence $e^{itL(G^{(n)})}$ is periodic with period $2\pi/n$.
Reducing a PGST time sequence modulo this period and taking a
convergent subsequence gives an exact transfer time by continuity.
The limiting time is not congruent to zero, because the two vertices
are distinct. The converse implication is immediate, proving (3).
\end{proof}

The next formulation answers the WHD question using the signs and zero
sets of a diagonalizing matrix. Its conditions are independent of which
weak Hadamard eigenbasis is chosen, by Theorem~\ref{whd:transfer-criterion}.

\begin{corollary}\label{whd:zero-set-criterion}
Let $G$ be WHD with diagonalizer $H$, let $d_v>0$, and put
$s=\nu_2(d_v)$. For $j\in I_v(H)$, define
\begin{align*}
 o_{vj}&=\#\{w\sim v:h_j(w)=-h_j(v)\},\\
 z_{vj}&=\#\{w\sim v:h_j(w)=0\}.
\end{align*}
The two copies of $v$ in $G^{(2)}$ admit LPST if and only if
\begin{equation}\label{whd:neighbour-congruence}
 2o_{vj}+z_{vj}\equiv0\pmod{2^{s+1}}
 \quad\text{for every }j\in I_v(H).
\end{equation}
In particular, if $d_v$ is odd, this condition is equivalent to every
$z_{vj}$ being even. In that case $\pi/2$ is a transfer time.
\end{corollary}

\begin{proof}
For $j\in I_v(H)$, multiply the $v$-coordinate of
$L(G)h_j=\lambda_jh_j$ by $h_j(v)\in\{1,-1\}$. Separating the
neighbours according to whether their coordinates have the same sign,
the opposite sign, or are zero gives
\begin{equation}\label{whd:neighbour-eigenvalue}
 \lambda_j
 =d_v-\sum_{w\sim v}h_j(v)h_j(w)
 =2o_{vj}+z_{vj}.
\end{equation}
This is the neighbour-count identity from \cite{MMP2025}.
Equations~\eqref{whd:row-support} and
\eqref{whd:valuation-criterion} now give
\eqref{whd:neighbour-congruence}. A zero eigenvalue satisfies that
congruence automatically. If $d_v$ is odd, $s=0$, so the condition is
exactly $z_{vj}\equiv0\pmod2$. All supported eigenvalues are then
even, and \eqref{whd:exact-phases} holds at $t=\pi/2$.
\end{proof}

\begin{remark}\label{whd:hadamard-corollary}
For an ordinary Hadamard diagonalizer there are no zero coordinates,
so every $z_{vj}=0$. Corollary~\ref{whd:zero-set-criterion} therefore
recovers \cite[Corollary~5]{MPK2025} at every vertex of odd degree.
The criterion for WHD graphs requires the additional zero-set condition.
The next examples also show that odd degree alone is neither sufficient
nor necessary for transfer in a double blow-up.
\end{remark}

\begin{example}\label{whd:k33}
The graph $K_{3,3}$ is WHD and $3$-regular, but none of its nontrivial
blow-ups admits LPST. To see its WHD diagonalization, label the parts
by $\{1,2,3\}$ and $\{4,5,6\}$, put
$z=(1,1,1,-1,-1,-1)^{\mathsf T}$, and take
\[
 H=[\one_6,z,e_1-e_2,e_2-e_3,e_4-e_5,e_5-e_6].
\]
These columns have Laplacian eigenvalues $0,6,3,3,3,3$, respectively,
and
\[
 H^{\mathsf T}H
 =\operatorname{diag}(6,6)
 \oplus\begin{pmatrix}2&-1\\-1&2\end{pmatrix}
 \oplus\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
\]
Every vertex has support $\{0,3,6\}$ and degree $3$, so
\eqref{whd:valuation-criterion} fails. Theorem~\ref{whd:transfer-criterion}
also excludes LPGST.
\end{example}

\begin{example}\label{whd:split-family}
Let $m\ge2$ and let $G=K_m\vee O_m$, where $O_m$ is the empty graph
on $m$ vertices and $\vee$ adds every edge between the two displayed
graphs. This is a nonregular WHD graph whose double blow-up admits
LPST precisely at the fibres above the $m$ clique vertices.

Indeed, using the clique vertices first, the columns
\[
 \one_{2m},\qquad
 \begin{pmatrix}\one_m\\-\one_m\end{pmatrix},\qquad
 \begin{pmatrix}C_m\\0\end{pmatrix},\qquad
 \begin{pmatrix}0\\C_m\end{pmatrix}
\]
form a weak Hadamard diagonalizer. Their eigenvalues are respectively
$0$, $2m$, $2m$ with multiplicity $m-1$, and $m$ with multiplicity
$m-1$. Its Gram matrix is
\[
 \operatorname{diag}(2m,2m)
 \oplus C_m^{\mathsf T}C_m\oplus C_m^{\mathsf T}C_m,
\]
which is tridiagonal. At a clique vertex the degree is $2m-1$ and the
support is $\{0,2m\}$, so the minimum transfer time is $\pi/2$.
At an independent-set vertex the degree is $m$ and the support is
$\{0,m,2m\}$, so transfer is impossible. For $m=2$, this is the
diamond graph $K_4-e$. For $m=1$, the graph is $K_2$, and both fibres
admit LPST at $\pi/2$.
\end{example}

\begin{corollary}\label{whd:hamming}
Let $r\ge1$, $q\ge2$, and let
$\mathsf H(r,q)=K_q\mathbin{\square}\cdots\mathbin{\square}K_q$
be the Cartesian product of $r$ copies of $K_q$. For $n\ge2$, the
graph $\mathsf H(r,q)^{(n)}$ admits LPST if and only if
\begin{equation}\label{whd:hamming-condition}
 n=2,\qquad q\text{ is even},\qquad \nu_2(r)<\nu_2(q).
\end{equation}
When these conditions hold, every clone pair has minimum transfer
time
\begin{equation}\label{whd:hamming-time}
 \tau=\frac{\pi}{2\gcd(r,q)}.
\end{equation}
The same criterion characterizes LPGST.

If $q=2^a$, $a\ge1$, then $\mathsf H(r,q)$ is Hadamard diagonalizable,
and \eqref{whd:hamming-condition} reduces to $n=2$ and $2^a\nmid r$.
In this case
\[
 \tau=\frac{\pi}{2^{\nu_2(r)+1}}.
\]
\end{corollary}

\begin{proof}
The Laplacian eigenvalues of $K_q$ are $0$ and $q$, and each vertex
supports both. The Cartesian-product decomposition
\[
 L(\mathsf H(r,q))
 =\sum_{j=1}^{r}I_q^{\otimes(j-1)}\otimes L(K_q)
                    \otimes I_q^{\otimes(r-j)}
\]
shows that each vertex has degree $r(q-1)$ and support
\[
 \{0,q,2q,\ldots,rq\}.
\]
For example, the tensor products of the two local spectral projections
show that every listed eigenvalue is supported at every vertex.
Thus the graph is Laplacian integral for every $q$, and
Theorem~\ref{whd:transfer-criterion} gives the condition
\[
 \nu_2(q)>\nu_2(r(q-1)).
\]
This is impossible for odd $q$ and is equivalent to
$\nu_2(q)>\nu_2(r)$ for even $q$. Moreover,
\[
 \gcd(r(q-1),q,2q,\ldots,rq)=\gcd(r,q),
\]
which gives \eqref{whd:hamming-time}.

If $q=2^a$, the Sylvester Hadamard matrix of order $q$ diagonalizes
$L(K_q)$. Its $r$th tensor power is a Hadamard matrix diagonalizing
$L(\mathsf H(r,q))$. Under \eqref{whd:hamming-condition},
$\gcd(r,2^a)=2^{\nu_2(r)}$, proving the last assertion.
\end{proof}

\begin{example}\label{whd:even-degree}
The graph $K_4\square K_4=\mathsf H(2,4)$ is Hadamard diagonalizable
and has even degree $6$. Its local Laplacian support is $\{0,4,8\}$.
Since $\nu_2(6)=1<\nu_2(4)$, every clone pair in its double blow-up
has LPST with minimum time $\pi/4$. Together with
Example~\ref{whd:k33}, this shows why a degree-parity condition alone
cannot characterize the WHD case.
\end{example}

\section*{Acknowledgments}
The work was supported by the Beijing Natural Science Foundation
(Grant Nos.~1262017, 1252011).

\end{document}